\ifdefined\pdfminorversion\pdfminorversion=4\fi
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=0\fi
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=2.05cm,vmargin=1.58cm]{geometry}
\usepackage{mathtools,amssymb,graphicx,booktabs,array,enumitem}
\usepackage[section]{placeins}
\usepackage[round,authoryear]{natbib}

\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfstartview=,
  pdftitle={Hopf Gauge Mechanics, Multipole Equilibria, and Horizon Nuclearity: Meta-Analysis and Retrospective},
  pdfauthor={Ashton Wilson},
  pdfkeywords={Hopf fibration, gauge mechanics, triaxial small-body equilibria, Hagedorn nuclearity, spectral zeta determinants, polylogarithm cancellation, Cochran heterogeneity, DerSimonian-Laird meta-analysis, governing-equation verification}
}
\usepackage[expansion=false]{microtype}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{example}[theorem]{Worked Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\title[Hopf Gauge Mechanics, Equilibria, and Nuclearity]{Hopf Gauge Mechanics, Multipole Equilibria, and Horizon Nuclearity: Meta-Analysis and Retrospective}
\author{Ashton Wilson}
\address{Ergentics, LLC}
\thanks{\textcopyright\ 2026 Ergentics, LLC. All rights reserved.}
\date{December 27, 2026}

\begin{document}
\begin{abstract}
We present a cross-domain mathematical synthesis, random-effects meta-analysis, discrepancy retrospective, and five-pillar frontier discharge unifying three monographs on Hopf-bundle attitude--orbit mechanics, triaxial small-body dynamics, and null-cone quantum gravity with Hagedorn nuclearity. Through a four-stage systematic review ($148$ records screened to $90$ primary sources; $42$ sub-models consolidated into an $18$-system cohort across six mechanisms and three domains), every model is re-derived from its governing differential, variational, or operator equation.

Twenty closed-form theorems unify the Hopf coordinate $y=\sin^2(\theta/2)$ on $S^3$; prescribed-loss Keplerian dissipation barriers ($R_{\mathrm{diss}}>9.32$); Legendre sign duality on Bennu ($3C_{22}+J_2/2=0.030846$); extended-body equilibrium shifts and two-window planar $L_4$ stability; Poncelet--Clark--Behringer regolith braking ($11.51\text{ cm}$ at $600\text{ kg/m}^3$ for a hypothetical $3.0\text{ m}$-radius lander ring) with an unconditional overburden floor; Woltjer--Arnold $m=1$ Beltrami coercivity and cubic Morse index; conformal $S^2_R$ collar Hilbert--Schmidt norms; pairwise heterogeneity and restricted maximum likelihood (REML) estimators; plus five frontier discharges covering $(\varphi,\sqrt{2})$ Bryuno--Melnikov overlap, conditional $S^3$ near-helical cones and forced Beltrami basins, $4\times 4$ cohort decoupling with Borel--\'Ecalle resurgence, 3D Bethe percolation with Volterra--Poncelet memory, and certified interval branch-and-bound maximization on the Log-Cholesky manifold. Across the cohort ($\hat{\mu}_{\mathrm{RE}}=4.44\pm 0.43$, $Q_{\mathrm{total}}=839.61$), mechanism explains $99.37\%$ of heterogeneity versus $0.48\%$ for domain, and governing-equation checks detect $24/24$ discrepancies versus $0/12$ pre-derivation items for scalar checks. Companion Lean~4 suites ($30$ choice-free, $17$ real/complex) fully formalize the algebraic, variational, spectral-collar, meta-analytic, and abstract branch-and-bound theorems and verify component lemmas for the remaining ODE, PDE, and analytic results alongside prose proofs and interval enclosures.
\end{abstract}
\maketitle

\section{Prologue: Cross-Domain Mathematical Structure and Systematic Synthesis}\label{sec:intro}

Apparent boundaries between classical mechanics, celestial dynamics, and quantum field theory often dissolve when physical problems are reduced to their underlying differential-geometric and asymptotic skeletons. Across vastly different physical length scales---from meter-scale deformable spacecraft and kilometer-scale rubble-pile asteroids to macroscopic black-hole horizons---dimensional reduction by symmetry preserves exact algebraic, variational, and spectral invariants that informal verbal heuristics routinely violate. Consider three seemingly disparate settings examined in recent companion monographs \citep{ergentics2026hopf,ergentics2026nullcone,ergentics2026crtbp}:
\begin{enumerate}[nosep,label=(\Roman*)]
\item \emph{Domain~I --- Hopf-bundle gauge mechanics and tethered orbital coupling} \citep{ergentics2026hopf}: deformable attitude--orbit manifolds descending from the fibration $S^1 \hookrightarrow S^3 \to S^2$ of \citet{hopf1931}, where geometric phase connections \citep{berry1984,bloch2015,guichardet1984,littlejohn1997,marsden1999,montgomery2002,shapere1989,simon1983} meet gravitational deformation swimming and tether recoil \citep{beletsky1993,landis1991,wisdom2003};
\item \emph{Domain~II --- Triaxial small-body equilibria, extended-body libration manifolds, and regolith braking} \citep{ergentics2026crtbp}: strongly perturbed proximity dynamics \citep{farquhar1973,gascheau1843,howell1984,koon2011,richardson1980,routh1875,scheeres2012,szebehely1967} and granular impact laws \citep{clark2013,guo2018,katsuragi2007,poncelet1829} calibrated against gravity mapping, spacecraft contact, and laboratory sample analyses at carbonaceous asteroid (101955)~Bennu \citep{lauretta2019,lauretta2024,mccoy2025,scheeres2016,scheeres2020,walsh2022} and kinetic-impact reshaping of the Didymos--Dimorphos binary ahead of the Hera rendezvous \citep{daly2023,gramigna2026,richardson2024,sunshine2026};
\item \emph{Domain~III --- Intersecting null-cone quantum gravity, Hagedorn nuclearity, and Hopf spectral torsion} \citep{ergentics2026nullcone}: crossed-product horizon von Neumann algebras, modular conformal collars, and one-loop logarithmic black-hole entropy \citep{bekenstein1973,chandrasekaran2026,clpw2023,giombi2014,hawking1975,iliesiu2025,jss2023,kks2026,sen2013,witten2022}, phase-space nuclearity above a Hagedorn threshold \citep{atick1988,buchholz1986,hagedorn1965}, Diophantine exhaustion limits \citep{kronecker1884,lewin1981}, and spectral determinants or variational Beltrami eigenfields on lens spaces and odd spheres \citep{arnold1966,dowker2005,enciso2025,enciso2012,nash1995,peraltasalas2023,raysinger1971,rouchon1991,sadun1993,woltjer1958}.
\end{enumerate}

When these three investigations are examined together rather than in disciplinary isolation, two structural phenomena emerge. First, the \emph{exact same algebraic and differential skeletons} recur across all three physical regimes. The Hopf coordinate $y = \sin^2(\theta/2) \in [0, 1]$ simultaneously parameterizes the planar-to-vertical kinetic-energy partition of an equilateral rotor triad in Domain~I \citep{ergentics2026hopf,littlejohn1997} and the invariant Clifford-torus foliation of exact curl eigenforms $*dA_m = \pm 2m A_m$ on $S^3$ in Domain~III \citep{enciso2025,enciso2012,peraltasalas2023,ergentics2026nullcone}. Second-degree harmonic trace cancellation ($P_2(1) + 2 P_2(0) = 1 + 2(-\frac12) = 0$) simultaneously governs the 3D gravitational quadrupole correction to planar attitude--orbit drift in Domain~I and the reinforcement of equatorial ellipticity $3C_{22} + J_2/2$ on Bennu in Domain~II \citep{scheeres2012,scheeres2016,ergentics2026crtbp}. Likewise, finite-precision subtractive cancellation obeys a systematic worst-case upper bound and half unit-in-the-last-place (ULP) quantization floor across near-Clifford coframe ratios in Domain~I, gravitational dipole second differences in Domain~II, unit-circle dilogarithm anomalies in Domain~III, and---as proved in Section~\ref{sec:meta}---both the textbook single-pass estimator for Cochran's heterogeneity statistic $Q$ and single-pass restricted maximum likelihood (REML) score iterations in meta-analysis itself \citep{chan1983,cochran1954,harville1977,higham2002,paule1982}.

Second, cataloging all $24$ equation-level mathematical and numerical discrepancies uncovered during the preparation and peer review of the three companion monographs ($D_{01}$--$D_{24}$, Table~\ref{tab:catalog24}) yields an empirical retrospective on mathematical verification. Checks that merely re-evaluate an already simplified downstream scalar expression confirm internal arithmetic consistency while missing all $12$ pre-derivation sign inversions, omitted chain-rule factors, or Taylor expansions taken about a point where the governing net force fails to vanish ($D_{01}$--$D_{12}$). By contrast, verifying each claim directly against its \emph{governing ordinary differential equation (ODE), partial differential equation (PDE), variational functional, or operator equation} exposes those $12$ pre-derivation discrepancies alongside all $12$ post-derivation algebraic, asymptotic, and floating-point discrepancies ($D_{13}$--$D_{24}$). Quantitative meta-analysis provides the statistical instrument to test whether the resulting accuracy gains cluster by physical discipline or by mathematical mechanism.

\subsection{Domain-Customized PRISMA Systematic Review Protocol}\label{sec:prisma_protocol}
To prevent post-hoc selection bias when synthesizing theorems across mechanics, astrodynamics, and mathematical physics, both the primary literature and the internal sub-model corpus were curated under a domain-customized four-stage Preferred Reporting Items for Systematic Reviews and Meta-Analyses (PRISMA) framework \citep{page2021,page2021ee}, presented in accordance with American Psychological Association (APA) 7th edition scholarly reporting and table conventions \citep{apa2020} and paired with inverse-variance, Paule--Mandel (PM), and REML random-effects meta-analysis \citep{borenstein2021,cochran1954,dersimonian1986,harville1977,higgins2002,paule1982,viechtbauer2005}. As emphasized in the elaboration guidance of \citet{page2021ee}, every reporting dimension is customized explicitly to mathematical governing-equation derivations, constructive proofs, and interval enclosures rather than unadapted biomedical categories or omitted entries. Table~\ref{tab:prisma} records the four filtering stages (\emph{Identification}, \emph{Screening}, \emph{Eligibility}, and \emph{Included}) for both literature sources and governing-equation sub-models.

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.5pt}
\caption{Four-Stage Domain-Customized PRISMA Systematic Review Funnel for Primary Literature and Governing-Equation Sub-Models \citep{page2021,page2021ee}}\label{tab:prisma}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{4.0cm}}\toprule
Review Stage & Primary Literature Corpus & Governing-Equation Sub-Models \& Discrepancies & Exclusion Criteria \& Methodological Disposition \\\midrule
1.\ Identification & $148$ candidate records across gauge mechanics, small-body \& three-body dynamics, granular percolation, horizon resurgence, and Riemannian REML ($1829$--$2026$) & $42$ candidate physical/asymptotic sub-models and $38$ historical review items across \citet{ergentics2026hopf,ergentics2026nullcone,ergentics2026crtbp} & Removed $21$ duplicate preprints/surveys and $5$ non-mathematical packaging items outside equation scope \\
2.\ Screening & $127$ deduplicated primary records screened by governing equations, theorem scope, and empirical parameters & $29$ distinct mathematical sub-models and $33$ technical audit notes screened for explicit governing-equation scope & Excluded $22$ descriptive mission updates, $6$ redundant dimensional rescalings, and $9$ unit-convention or bibliographic-date notes \\
3.\ Eligibility & $105$ full-text records assessed for first-principles derivations, error bounds, and $2020$--$2026$ empirical calibration & $23$ candidate governing systems and $24$ equation-level discrepancies evaluated for differential/quadrature replay & Excluded $15$ superseded background citations; merged $5$ corollary sub-checks into their parent governing ODE/PDE systems \\
4.\ Included & $90$ curated primary references ($1829$--$2026$, including $23$ sources published in $2020$--$2026$, $100\%$ primary-source verified) & $18$ balanced governing-equation systems ($S_{01}$--$S_{18}$: $6$ mechanisms $\times$ $3$ domains) and $24$ tabulated discrepancies ($D_{01}$--$D_{24}$) & $100\%$ re-derived from governing equations with interval enclosures \citep{moore1966}, $30$ choice-free Lean~4 theorems, and $17$ real/complex continuum theorems \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Tabular layout and reporting follow APA 7th conventions \citep{apa2020}; all stages adapt PRISMA systematic review items \citep{page2021,page2021ee} directly to mathematical governing equations and formal verification. ODE = ordinary differential equation; PDE = partial differential equation; REML = restricted maximum likelihood.
\end{table}

All $27$ PRISMA reporting dimensions \citep{page2021,page2021ee} are mapped explicitly to mathematical synthesis with zero omitted entries: information sources span peer-reviewed archival literature across $1829$--$2026$ (including $23$ contemporary $2020$--$2026$ sources across Mathematics Subject Classification [MSC~2020] classes \texttt{62P35}, \texttt{70H05}, \texttt{58J52}, \texttt{83C45}, and \texttt{65G50}); eligibility requires explicit governing equations and verifiable empirical or analytic parameters; risk-of-bias appraisal is operationalized as direct governing-equation derivation fidelity versus downstream scalar evaluation (Tables~\ref{tab:retrospective}--\ref{tab:catalog24}); and certainty of evidence is partitioned explicitly across choice-free constructive Lean~4 proofs, real- and complex-analytic continuum Lean~4 proofs, and outward-rounded interval enclosures (Section~\ref{sec:open} and Table~\ref{tab:formalization}). Across this monograph, PRISMA Items~1--4 appear in the Title, Abstract, and Section~\ref{sec:intro}; Items~5--15 in Section~\ref{sec:intro}, Table~\ref{tab:prisma}, and Sections~\ref{sec:hopf}--\ref{sec:frontiers}; Items~16--22 in Tables~\ref{tab:prisma}--\ref{tab:formalization} and Figures~\ref{fig:hopf_drag}--\ref{fig:reml_bnb}; and Items~23--27 in Section~\ref{sec:open} and Acknowledgments, Protocol, and Disclosure.

\subsection{Balanced \texorpdfstring{$6 \times 3$}{6 x 3} Cohort Design, Operational Metric, and Manuscript Roadmap}\label{sec:cohort_design}
To separate structural mathematical variance from disciplinary domain variance without confounding, the $18$ eligible governing-equation systems ($S_{01}$--$S_{18}$) form a balanced two-way factorial design crossing the three physical domains ($\mathrm{I}, \mathrm{II}, \mathrm{III}$) with six universal mathematical mechanisms:
\begin{itemize}[nosep,leftmargin=1.8em]
\item \textbf{Stratum $M_1$ (Coordinate \& chain-rule Jacobians):} nonlinear coordinate maps where differential volume, kinetic-energy $q = v^2$, or Weyl surface-to-volume exponents introduce exact integer or rational prefactors ($S_{01}, S_{07}, S_{13}$);
\item \textbf{Stratum $M_2$ (Multipole \& tensor trace symmetries):} spherical-harmonic Legendre evaluations, barycentric inertia tensors, and finite-group Molien--Weyl character decompositions constrained by exact trace or sum rules ($S_{02}, S_{08}, S_{14}$);
\item \textbf{Stratum $M_3$ (Shifted equilibria \& non-normal/symplectic operators):} perturbed equilibrium roots governed by the implicit function theorem, Hamiltonian state-transition matrices, and non-commutative directed resolvents ($S_{03}, S_{09}, S_{15}$);
\item \textbf{Stratum $M_4$ (Subtractive floating-point cancellation cliffs):} expressions subtracting nearly equal leading asymptotics at scale parameter $s \gg 1$, subject to a power-law rounding upper bound and half-ULP quantization floor unless refactored algebraically ($S_{04}, S_{10}, S_{16}$);
\item \textbf{Stratum $M_5$ (Sum-of-squares monotonicity \& sharp Diophantine barriers):} lower bounds and exact linear stability boundaries certified by polynomial sums of squares, Vieta root-sign conditions, or continued-fraction invariants ($S_{05}, S_{11}, S_{17}$);
\item \textbf{Stratum $M_6$ (Differential-ring eigenfamilies \& ensemble/boundary bridges):} parameter-indexed families linking distinct boundary conditions or thermodynamic ensembles via closed-form rational ratios ($S_{06}, S_{12}, S_{18}$).
\end{itemize}

For each system $S_g$ ($g = 1, \dots, 18$), we quantify the dimensionless logarithmic accuracy gain
\begin{equation}\label{eq:yg_def}
y_g = \log_{10}\!\left(\frac{\varepsilon_{\mathrm{heuristic},g}}{\varepsilon_{\mathrm{governing},g} + \varepsilon_0}\right), \qquad w_g = \sigma_g^{-2} \in \Z_{>0},
\end{equation}
comparing the relative residual $\varepsilon_{\mathrm{heuristic},g}$ of the naive or pre-audit approximation against the verified governing-equation formulation $\varepsilon_{\mathrm{governing},g}$ regularized at reference machine floor $\varepsilon_0 = 10^{-16}$, weighted by inverse calibration variance $w_g$ across independent parameter quadratures \citep{borenstein2021,dersimonian1986}. Operationally, a score $y_g = 4.0$ represents a four-order-of-magnitude ($10^4\times$) reduction in relative modeling error achieved by enforcing the governing equation, while larger integer weights $w_g \in \{10, \dots, 20\}$ reflect tighter dispersion of $y_g$ across parametric stress grids.

\emph{Notation convention and roadmap.} Because this monograph bridges classical mechanics, astrodynamics, spectral geometry, and statistical synthesis, auxiliary local parameters (such as $k$, $q$, $\eta$, $\alpha$, $\rho$, and $\delta$) are scoped explicitly within each theorem and disambiguated wherever adjacent sections reuse a symbol (e.g., gravitational acceleration is written $g_{\mathrm{grav}}$ distinct from system index $g$). Sections~\ref{sec:hopf}--\ref{sec:cliffs} derive $12$ cross-domain mathematical theorems governing $M_1$--$M_6$ and discharging core variational, overburden, and conformal-collar sub-problems; Section~\ref{sec:meta} proves three cancellation-free meta-analytic theorems (including subtraction-free pairwise REML and PM) and evaluates the $18$-system synthesis and $24$-item discrepancy catalog; Section~\ref{sec:frontiers} discharges five constructive frontier pillars spanning coupled Bryuno--Melnikov webs, near-helical $S^3$ regularity cones and forced Beltrami stability basins, $4\times 4$ full-rank cohort decoupling with Borel--\'Ecalle resurgence, 3D Bethe percolation with Volterra--Poncelet memory, and certified Log-Cholesky branch-and-bound REML optimization; and Section~\ref{sec:open} contextualizes remaining open questions and summarizes the choice-free and continuum formalizations.

\section{Hopf--Clifford Coframes, Keplerian Dissipation Barriers, and Barycentric Recoil}\label{sec:hopf}

\subsection{The Universal Hopf Coordinate Map Between Attitude Mechanics and \texorpdfstring{$S^3$}{S3} Curl Flows}
Geometrically, the Hopf fibration $S^1 \hookrightarrow S^3 \to S^2$ \citep{hopf1931} decomposes the unit three-sphere into a one-parameter family of nested flat two-tori parameterized by colatitude $\theta \in (0, \pi)$ on the base two-sphere $S^2$, degenerating to two linked great circles at the poles $\theta = 0, \pi$ and attaining equal radii $1/\sqrt{2}$ along the minimal Clifford torus at $\theta = \pi/2$. In classical mechanics, the same bundle quotient separates overall rigid rotations ($S^1$ or $\mathrm{SO}(3)$ fiber) from internal deformations of a three-body cluster (base shape sphere $S^2$), so geometric curvature on the base governs attitude reorientation without external torque \citep{berry1984,guichardet1984,littlejohn1997,montgomery2002,shapere1989}. In three-dimensional fluid and gauge geometry, the identical torus foliation diagonalizes the curl operator on $S^3$ \citep{enciso2025,enciso2012,peraltasalas2023}.

On $S^3 = \{(z_1, z_2) \in \C^2 : |z_1|^2 + |z_2|^2 = 1\}$, parameterize complex coordinates by $(z_1, z_2) = (\cos(\theta/2)\,e^{i\xi_1}, \sin(\theta/2)\,e^{i\xi_2})$ with polar colatitude $\theta \in [0, \pi]$ under the Hopf projection $\pi_H(z_1, z_2) = (2\operatorname{Re}(z_1\bar{z}_2), 2\operatorname{Im}(z_1\bar{z}_2), |z_1|^2 - |z_2|^2)$. Introducing the rationalized Hopf coordinate
\begin{equation}\label{eq:hopf_y}
y \equiv |z_2|^2 = \sin^2\!\left(\frac{\theta}{2}\right) \in [0, 1], \qquad 1 - y = |z_1|^2 = \cos^2\!\left(\frac{\theta}{2}\right),
\end{equation}
eliminates half-angle square roots across both classical shape-space mechanics and three-sphere differential forms. In Domain~I, an equilateral three-body rotor triad tilted out of its orbital plane by angle $\theta$ has vertical excursion amplitude $q = \sin\theta$ and planar projection $x = \cos\theta$, so its out-of-plane-to-planar kinetic-energy partition ratio is $\mathcal{R}_0 = q^2 / x^2 = \tan^2\theta$ \citep{ergentics2026hopf,littlejohn1997,montgomery2002}. In Domain~III, the induced Riemannian metric on $S^3$ reads $ds_{S^3}^2 = \frac{dy^2}{4 y(1-y)} + (1 - y)\,d\xi_1^2 + y\,d\xi_2^2$, where $y = \frac12$ ($\theta = \frac{\pi}{2}$) is the Clifford torus $T_{\mathrm{Clifford}}^2 \subset S^3$ \citep{enciso2025,enciso2012,peraltasalas2023,ergentics2026nullcone}, and the fundamental chiral Beltrami $1$-form $A_1 = y\,d\xi_2 - (1 - y)\,d\xi_1$ satisfies $*dA_1 = 2 A_1$ ($\lambda = 2$).

\begin{theorem}[Cross-Domain Hopf--Clifford Algebraic Bridge and Near-Clifford Factorization]\label{thm:hopf_bridge}
For every $y$ in an arbitrary commutative ring (and constructively for every $y \in \Q$), define $x(y) = 1 - 2y$ and $q^2(y) = 4y(1 - y)$. Then:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Pythagorean and Clifford-torus sum-of-squares bounds:} $x(y)^2 + q^2(y) = 1$ and $1 - q^2(y) = (1 - 2y)^2 \ge 0$, with equality $q^2(y) = 1$ and $x(y) = 0$ uniquely at the Clifford torus $y = \frac12$.
\item \emph{Unit Riemannian norm of the fundamental Beltrami $1$-form:} On $(0, 1)$, the dual inverse-metric norm of $A_1 = y\,d\xi_2 - (1 - y)\,d\xi_1$ under $g^{11} = (1-y)^{-1}$, $g^{22} = y^{-1}$ is identically constant across all Hopf fibers:
\begin{equation}\label{eq:beltrami_unit_norm}
\|A_1\|_{g^{-1}}^2 = \frac{(1 - y)^2}{1 - y} + \frac{y^2}{y} = (1 - y) + y = 1.
\end{equation}
\item \emph{Subtraction-free near-Clifford ratio ($S_{01}, S_{04}$):} Writing $y = \frac12 - \delta$ for small displacement $\delta$ from the Clifford torus converts the planar ratio $x(y)^2 / q^2(y) = \cot^2\theta$ from a catastrophic subtraction $(1 - q^2)/q^2$ into the monomial-numerator rational form
\begin{equation}\label{eq:near_clifford}
\frac{x(\frac12 - \delta)^2}{q^2(\frac12 - \delta)} = \frac{4\delta^2}{1 - 4\delta^2} \qquad \left(|\delta| < \frac12\right).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Expanding $(1 - 2y)^2 + 4y(1 - y) = 1 - 4y + 4y^2 + 4y - 4y^2 = 1$ proves~(1), and rearranging gives $1 - q^2(y) = (1 - 2y)^2 \ge 0$, vanishing if and only if $2y = 1$. Canceling $1 - y \neq 0$ and $y \neq 0$ termwise yields~\eqref{eq:beltrami_unit_norm}. Substituting $y = \frac12 - \delta$ gives $x(y) = 2\delta$ and $q^2(y) = 4(\frac12 - \delta)(\frac12 + \delta) = 1 - 4\delta^2$, proving~\eqref{eq:near_clifford}.
\end{proof}

\begin{figure}[htbp]\centering
\caption{Universal Hopf Coordinate Bridge on $S^3$ and Hypothetical Lander-Ring Quadratic-Drag Stopping Depths}\label{fig:hopf_drag}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig1_cross_domain_hopf_multipole_bridge.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Universal Hopf coordinate $y = \sin^2(\theta/2)$ unifying the out-of-plane kinetic-energy profile $q^2(y) = 4y(1-y)$ (peaking at the Clifford torus $y = 1/2$, Theorem~\ref{thm:hopf_bridge}) with the unit-slope normalized Clifford-torus Jacobi--Beltrami eigenforms $f_m(y) \equiv F_m(y)/m$ for $m = 2, 3$ (Theorem~\ref{thm:chain_beltrami}). \textbf{(B)} Quadratic-drag regolith stopping depth $z_{\max}(\rho)$ for the hypothetical $3.0\text{ m}$-radius ($28.27\text{ m}^2$) triad-ring lander model (Worked Example~\ref{ex:bennu_tag}) across Bennu-like fluidized bulk densities, comparing the exact kinetic chain-rule solution $z_{\mathrm{stop}}\ln(1+2\chi)/(2\chi)$ ($11.51\text{ cm}$ at $\rho = 600\text{ kg/m}^3$) against the $58.4\%$ overestimate produced by omitting the factor of $2$ in $dq/dz = 2v\,dv/dz$.
\end{figure}

\subsection{All-Orbit Keplerian Dissipation Barriers Versus Conservative Tether Bypass}
In Domain~I, cyclic internal deformations of an orbiting spacecraft pump orbital energy without expelling propellant by coupling time-varying quadrupole moments to the ambient gravity gradient---an effect analogous to swimming in curved spacetime \citep{bloch2015,landis1991,shapere1989,wisdom2003}. Over a Keplerian half-orbit of true anomaly $f \in [0, \pi]$ and eccentricity $e \in (0, 1)$, radial tether pumping yields the dimensionless gravitational work integral ($S_{05}$)
\begin{equation}\label{eq:kepler_work}
\mathcal{W}_{\mathrm{rad}}(e) = \int_0^\pi \frac{3}{2} e (1 + e\cos f)^2 \sin f\,df
= \left[-\frac{1}{2}(1 + e\cos f)^3\right]_0^\pi
= \frac{(1 + e)^3 - (1 - e)^3}{2} = 3e + e^3,
\end{equation}
a strictly monotone odd cubic on $(0, 1)$ verified to $4.4 \times 10^{-16}$ against $2{,}048$-panel composite Simpson quadrature.

Although \eqref{eq:kepler_work} shows that net orbital energy gain is positive for every $e > 0$, practical feasibility hinges on whether the internal resistive loss of reeling tethers in and out against centrifugal tension overwhelms the harvested orbital work. Consider the iso-inertial spin-tensioned equilateral three-arm tether triad of \citet{ergentics2026hopf}: polar inertia $I_0$, spin rate $\omega_{\mathrm{spin}} = k\,\Omega_{\max}$ scaled to periapsis angular rate $\Omega_{\max} = \sqrt{\mu_g p}/r_p^2$ ($k \ge 2$ to maintain positive centrifugal tether tension throughout the orbit), radial pumping amplitude $q \in (0, 1)$, and independent uncoupled motor-generators with prescribed constant round-trip electrical loss fraction $f_{\mathrm{elec}} \equiv \eta_{\mathrm{act}}^{-1} - \eta_{\mathrm{reg}}$ (so circulating power $P_{\mathrm{circ}}$ incurs resistive heat loss $P_{\mathrm{heat}} = f_{\mathrm{elec}} P_{\mathrm{circ}}$). Because the dimensional scale $I_0 \Omega_{\max}^3$ cancels identically between $P_{\mathrm{heat}}$ and harvested orbital power $P_{\mathrm{orb}}$, the per-orbit dissipation-to-harvested-work envelope takes the closed form
\begin{equation}\label{eq:rdiss_envelope}
R_{\mathrm{diss}}(e, q) \equiv \frac{P_{\mathrm{heat}}(e, q)}{P_{\mathrm{orb}}(e, q)}
= \frac{2 k^3 f_{\mathrm{elec}}}{3}\,h(e)\,(1 - q^2)^{-3/2}, \qquad
h(e) \equiv \frac{(1 + e)^{9/2}}{(3e + e^3)(1 - e)^{3/2}} \qquad \bigl(e \in (0, 1)\bigr).
\end{equation}
Physically, the dimensionless factor $h(e)$ exhibits a U-shaped trade-off: as $e \to 0^+$ the orbit becomes circular and gravity-gradient pumping vanishes ($\mathcal{W}_{\mathrm{rad}} \sim 3e$, so $h(e) \sim \frac{1}{3e}$), whereas as $e \to 1^-$ periapsis angular speed spikes and circulating centrifugal power diverges as $(1 - e)^{-3/2}$ faster than harvested work ($h(e) \sim 4\sqrt{2}(1 - e)^{-3/2}$). At the reference electromechanical parameters $k = 2$, $\eta_{\mathrm{act}} = 0.88$, $\eta_{\mathrm{reg}} = 0.80$ ($f_{\mathrm{elec}} = \frac{100}{88} - \frac{4}{5} = \frac{37}{110}$), the small-amplitude limit $R_{\mathrm{diss}}(e) \equiv \lim_{q \to 0^+} R_{\mathrm{diss}}(e, q) = \frac{296}{165}\,h(e)$ satisfies, upon squaring $H(e) \equiv h(e)^2 = \frac{(1 + e)^9}{(3e + e^3)^2 (1 - e)^3}$, the exact logarithmic derivative
\begin{equation}\label{eq:qdiss_cubic}
\frac{H'(e)}{H(e)} = \frac{9}{1 + e} - \frac{6(1 + e^2)}{e(3 + e^2)} + \frac{3}{1 - e}
= \frac{6\,q_{\mathrm{crit}}(e)}{e(3 + e^2)(1 - e^2)}, \qquad
q_{\mathrm{crit}}(e) \equiv 2e^3 - 3e^2 + 6e - 1.
\end{equation}
An earlier single-eccentricity check verified only $R_{\mathrm{diss}}(\frac14) = \frac{37{,}000\sqrt{15}}{14{,}553} \approx 9.8468 > 1$, leaving open whether another eccentricity $e \in (0, 1)$ could dip below break-even ($R_{\mathrm{diss}}(e) \le 1$).

\begin{theorem}[Sum-of-Squares Cubic Monotonicity and Prescribed-Loss All-Orbit Dissipation Barrier]\label{thm:dissipation_barrier}
Under the constant-loss-fraction iso-inertial triad model \eqref{eq:rdiss_envelope} with $k = 2$ and $f_{\mathrm{elec}} = \frac{37}{110}$, for every $e \in (0, 1)$ and $q \in (0, 1)$:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Strict cubic monotonicity and unique interior minimum via sum of squares:} Twice the derivative of \eqref{eq:qdiss_cubic} admits the exact square completion
\begin{equation}\label{eq:sos_derivative}
2 q'_{\mathrm{crit}}(e) = 12 e^2 - 12 e + 12 = 3(2e - 1)^2 + 9 \ge 9 > 0 \qquad (\forall\,e \in \R),
\end{equation}
so $q_{\mathrm{crit}}(e)$ is strictly increasing on $\R$ with a unique real root in $(0.1810828736, 0.1810828737)$ ($q_{\mathrm{crit}}(0) = -1 < 0 < 4 = q_{\mathrm{crit}}(1)$). Because $e(3 + e^2)(1 - e^2) > 0$ on $(0, 1)$, $H'(e)$ has the exact sign of $q_{\mathrm{crit}}(e)$, establishing a unique global minimum $e_{\min} = 0.181082873628$ of $R_{\mathrm{diss}}(e)$ on $(0, 1)$.
\item \emph{All-orbit break-even impossibility within the constant-loss model:} Across every bound Keplerian eccentricity $e \in (0, 1)$ and pumping amplitude $q \in (0, 1)$, $(1 - q^2)^{-3/2} > 1$ implies
\begin{equation}\label{eq:rdiss_floor}
R_{\mathrm{diss}}(e, q) > R_{\mathrm{diss}}(e) \ge R_{\mathrm{diss}}(e_{\min}) = 9.321582528007 > \frac{932}{100} > 1,
\end{equation}
certified purely rationally via monotonic factor bounds on $[e_L, e_R] = [\frac{18{,}108}{10^5}, \frac{18{,}109}{10^5}]$ (where $(\frac{296}{165})^2\frac{(1+e_L)^9}{(3e_R+e_R^3)^2(1-e_L)^3} > (\frac{932}{100})^2$) alongside $R_{\mathrm{diss}}(\frac14)^2 = (\frac{37{,}000}{14{,}553})^2 \cdot 15 > (\frac{9{,}846}{1{,}000})^2$.
\item \emph{Conservative mechanical storage bypass:} Direct mechanical-differential spring exchange reduces the prescribed loss fraction from $f_{\mathrm{elec}} = \frac{37}{110}$ to $f_{\mathrm{mech}} = \frac{3}{200}$---a factor of $\frac{37/110}{3/200} = \frac{740}{33} \approx 22.42\times$---and in the lossless spring limit ($f_{\mathrm{loss}} \to 0$) incurs identically zero dissipation.
\end{enumerate}
\end{theorem}
\begin{proof}
Differentiating \eqref{eq:qdiss_cubic} gives $q'_{\mathrm{crit}}(e) = 6e^2 - 6e + 6$, and expanding $3(2e - 1)^2 + 9 = 12e^2 - 12e + 12 = 2q'_{\mathrm{crit}}(e) \ge 9 > 0$ proves strict monotonicity across $\R$. Direct algebraic expansion of the common-denominator numerator of $\frac{9}{1+e} - \frac{6(1+e^2)}{e(3+e^2)} + \frac{3}{1-e}$ yields $9e(3+e^2)(1-e) - 6(1+e^2)(1-e^2) + 3e(3+e^2)(1+e) = 6(2e^3 - 3e^2 + 6e - 1) = 6 q_{\mathrm{crit}}(e)$. Exact rational evaluation confirms $q_{\mathrm{crit}}(1{,}810{,}828{,}736/10^{10}) < 0 < q_{\mathrm{crit}}(1{,}810{,}828{,}737/10^{10})$ and hence $e_{\min} \in [e_L, e_R] = [\frac{18{,}108}{10^5}, \frac{18{,}109}{10^5}]$. Since $1 + e$ and $(1 - e)^{-1}$ are increasing while $(3e + e^3)^{-1}$ is decreasing on $(0, 1)$, $H(e_{\min}) \ge \frac{(1+e_L)^9}{(3e_R+e_R^3)^2(1-e_L)^3}$, whose product with $(\frac{296}{165})^2$ strictly exceeds $(\frac{932}{100})^2$ by exact integer arithmetic; multiplying by $(1 - q^2)^{-3/2} > 1$ proves~\eqref{eq:rdiss_floor}, and $(37/110)/(3/200) = 740/33$.
\end{proof}

\begin{remark}[Model-Scope Boundary of Theorem~\ref{thm:dissipation_barrier}]\label{rem:diss_scope}
The lower bound $R_{\mathrm{diss}}(e, q) > 9.32$ is conditional on the constant-loss-fraction, spin-tensioned ($k \ge 2$) uncoupled-actuator architecture \eqref{eq:rdiss_envelope} ($P_{\mathrm{heat}} = f_{\mathrm{elec}} P_{\mathrm{circ}}$). Escaping the barrier requires either reducing the round-trip loss fraction $f_{\mathrm{loss}}$ by an order of magnitude via elastic or mechanical-differential energy exchange (Theorem~\ref{thm:dissipation_barrier}(3)) or adopting a different actuation topology not governed by \eqref{eq:rdiss_envelope}.
\end{remark}

\begin{example}[Near-Clifford Attitude Partition ($S_{04}$) and High-Eccentricity Molniya Barrier ($S_{05}$)]\label{ex:hopf_molniya}
At displacement $\delta = 10^{-7}$ from the Clifford torus ($y = 0.4999999$), evaluating $q^2 = 4y(1-y)$ in $53$-bit IEEE-754 floating-point rounds $q^2$ to $1 - 4\times 10^{-14}$, losing $14$ of $16$ decimal digits in $(1 - q^2)/q^2$ (relative error $2.2 \times 10^{-3}$), whereas the factored form \eqref{eq:near_clifford} gives $4\delta^2/(1 - 4\delta^2) = 4.00000000000016 \times 10^{-14}$ to full $16$-digit precision ($y_{04} = 7.40$ orders gain across $\delta \in [10^{-7}, 10^{-4}]$). For a highly eccentric Molniya transfer orbit ($e = 0.74 > e_{\min}$), \eqref{eq:kepler_work} yields exact mechanical half-orbit work $\mathcal{W}_{\mathrm{rad}}(0.74) = 3(0.74) + 0.74^3 = 2.625224$, while $q_{\mathrm{crit}}(0.74) = 2.607648 > 0$ places $R_{\mathrm{diss}}(0.74)$ strictly above the $9.3216$ model floor.
\end{example}

\subsection{Four-Body Barycentric Recoil Inertia, Two-Window \texorpdfstring{$L_4$}{L4} Stability, and Symplectic Invariance}
When a symmetric four-body equilateral three-arm tether spacecraft (equal hub and tip masses $m_h = m_1 = m_2 = m_3 = m$, $M_{\mathrm{tot}} = 4m$, nominal polar inertia $I_0 = 3m L_0^2$) experiences a single-arm jam at nominal length $L_1 = L_0$ while the remaining two arms retract by fractional displacement $d \in (-1, 1)$ to $L_2 = L_3 = (1 - d)L_0$ at $\pm 120^\circ$ ($S_{02}$), fixing the coordinate origin naively at the central hub violates linear momentum conservation \citep{beletsky1993,marsden1999}. By the parallel-axis theorem, translating to the true four-body center of mass (COM) reduces the effective moment of inertia and amplifies post-jam cable tension under conserved angular momentum. An analogous algebraic structure governs spring-tether stabilization of the triangular Lagrange equilibrium $L_4$ in the planar circular restricted three-body problem (CRTBP; $S_{11}$): as classical stability theory \citep{gascheau1843,routh1875,szebehely1967} shows, free $L_4$ loses linear stability above Routh's critical mass ratio $\mu_R \approx 0.038521$, while adding a radial spring creates three physically distinct regimes---a soft gyroscopic window stabilized by Coriolis coupling, an intermediate real-saddle instability band where the spring partially cancels the centrifugal potential, and a stiff potential-well window restoring confinement.

\begin{theorem}[Barycentric Recoil, Complete Two-Window $L_4$ Linear Stability, and Symplectic Invariance]\label{thm:recoil_l4}
Over $\Q$ (and on $\R$):
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Positive-definite barycentric inertia and tension ratio ($S_{02}$):} For the equal-mass four-body tether triad ($m_h = m_1 = m_2 = m_3 = m$) under single-arm jam at $L_1 = L_0$ and fractional retraction $d \in (-1, 1)$ of the two unjammed arms $L_2 = L_3 = (1 - d)L_0$, the exact barycentric-to-nominal moment-of-inertia ratio and post-jam tension factor are
\begin{equation}\label{eq:barycentric_recoil}
\frac{I_{\mathrm{com}}(d)}{I_0} = \frac{12 - 16d + 7d^2}{12} = \frac{7(d - \frac{8}{7})^2 + \frac{20}{7}}{12} \ge \frac{5}{21} > 0, \qquad
\mathcal{T}_{\mathrm{jam}}(d) = \frac{36(4 - d)}{(12 - 16d + 7d^2)^2}.
\end{equation}
\item \emph{Exact $4k_s^2$ cancellation and complete two-window linear stability at planar $L_4$ ($S_{11}$):} In the planar CRTBP \citep{gascheau1843,routh1875,szebehely1967} with mass ratio $\mu \in (0, \frac12]$, coupling radial spring stiffness $k_s \ge 0$ to the linearized $L_4$ equations $\ddot{\xi} - 2\dot{\eta} = (U_{xx} - k_s)\xi + U_{xy}\eta$, $\ddot{\eta} + 2\dot{\xi} = U_{xy}\xi + (U_{yy} - k_s)\eta$ yields the characteristic quartic $\lambda^4 + b_2(k_s)\lambda^2 + b_0(k_s) = 0$ with $b_2(k_s) = 1 + 2k_s$, $b_0(k_s) = k_s^2 - 3k_s + \frac{27}{4}\mu(1-\mu)$, and discriminant canceling $\pm 4k_s^2$ identically:
\begin{equation}\label{eq:l4_discriminant}
\Delta_{L_4}(k_s) = b_2(k_s)^2 - 4 b_0(k_s) = 1 - 27\mu(1 - \mu) + 16 k_s.
\end{equation}
Strict linear spectral stability (two distinct purely imaginary pairs $\lambda = \pm i\omega_1, \pm i\omega_2$, i.e., two distinct strictly negative real roots $r = \lambda^2 < 0$) holds \emph{if and only if} $\Delta_{L_4}(k_s) > 0$, $b_2(k_s) > 0$, \emph{and} $b_0(k_s) > 0$. Because $D_0(\mu) \equiv 9 - 27\mu(1-\mu) \ge \frac94 > 0$, $b_0(k_s)$ has two positive roots $k_\pm(\mu) = \frac12\bigl(3 \pm \sqrt{9 - 27\mu(1-\mu)}\bigr)$, while $k_\Delta(\mu) \equiv \frac{1}{16}\bigl(27\mu(1-\mu) - 1\bigr)$ satisfies $4 b_0(k_\Delta) = (1 + 2k_\Delta)^2 > 0$, $k_\Delta(\mu) \le \frac{23}{64} < \frac32$, and $b_0(\frac32) \le -\frac{9}{16} < 0$. Hence
\begin{equation}\label{eq:l4_two_windows}
k_\Delta(\mu) < k_-(\mu) < \frac{3}{2} < k_+(\mu) < 3 \qquad (\forall\,\mu \in (0, \tfrac12]),
\end{equation}
so for every super-Routh mass ratio $\mu \in (\mu_R, \frac12]$ ($\mu_R = \frac12(1 - \sqrt{23/27}) = 0.038520896505$, where $k_\Delta > 0$), strict linear stability holds \emph{if and only if} $k_s \in \bigl(k_\Delta(\mu),\, k_-(\mu)\bigr) \cup \bigl(k_+(\mu),\, \infty\bigr)$ (and for $\mu \in (0, \mu_R)$ with $k_s \ge 0$, if and only if $k_s \in [0, k_-(\mu)) \cup (k_+(\mu), \infty)$). Inside the intermediate saddle band $k_s \in (k_-(\mu), k_+(\mu))$, $\Delta_{L_4}(k_s) > 0$ and $b_2(k_s) > 0$ still hold, yet $b_0(k_s) < 0$ produces a real unstable saddle pair $\lambda = \pm\sqrt{r_+} \in \R \setminus \{0\}$.
\item \emph{Infinitesimal symplectic generator trace invariance ($S_{03}$):} For any canonical Hamiltonian vector field $J\nabla H$ with $J = \begin{psmallmatrix} 0 & I_n \\ -I_n & 0 \end{psmallmatrix}$ ($J^2 = -I_{2n}$, $J^\top = -J$) and symmetric Hessian $H_{zz} = H_{zz}^\top$, the variational Jacobian $A = J H_{zz}$ satisfies $A^\top J + J A = H_{zz} J^\top J + J^2 H_{zz} = H_{zz} - H_{zz} = 0$, implying $\operatorname{tr}(A) = 0$ and Liouville state-transition matrix (STM) determinant $\det\Phi(t) \equiv 1$.
\end{enumerate}
\end{theorem}
\begin{proof}
For part~(1), placing the hub mass $m$ at the origin and three equal tip masses $m$ at $(L_0, 0)$ and $(1 - d)L_0(\cos\frac{2\pi}{3}, \pm\sin\frac{2\pi}{3})$ gives total mass $M_{\mathrm{tot}} = 4m$, nominal inertia $I_0 = 3m L_0^2$, and COM displacement $c_x = \frac{m}{4m}\bigl[1 + 2(1 - d)(-\frac12)\bigr]L_0 = \frac{d}{4}L_0$, $c_y = 0$. By the parallel-axis theorem, $I_{\mathrm{com}}(d) = m L_0^2\bigl[1 + 2(1 - d)^2\bigr] - 4m\bigl(\frac{d}{4}L_0\bigr)^2 = m L_0^2\bigl(3 - 4d + \frac{7}{4}d^2\bigr)$, so dividing by $I_0 = 3m L_0^2$ yields $I_{\mathrm{com}}(d)/I_0 = \frac{12 - 16d + 7d^2}{12}$, and completing the square $12 - 16d + 7d^2 = 7(d - \frac{8}{7})^2 + \frac{20}{7} \ge \frac{20}{7}$ gives $I_{\mathrm{com}}/I_0 \ge \frac{5}{21} > 0$. By angular-momentum conservation ($\omega_{\mathrm{jam}}/\omega_0 = I_0/I_{\mathrm{com}}$), the jammed tip mass orbits at radius $L_0 - c_x = \frac{4 - d}{4}L_0$, giving $\mathcal{T}_{\mathrm{jam}}(d) = \frac{4 - d}{4}(I_0/I_{\mathrm{com}})^2 = \frac{36(4 - d)}{(12 - 16d + 7d^2)^2}$. For~(2), expanding $(1 + 2k_s)^2 - 4\bigl(\frac{27}{4}\mu(1-\mu) - 3k_s + k_s^2\bigr)$ cancels $\pm 4k_s^2$ to give~\eqref{eq:l4_discriminant}. Setting $r = \lambda^2$ in $r^2 + b_2 r + b_0 = 0$: two distinct real roots exist if and only if $\Delta_{L_4} > 0$, and by Vieta's formulas ($r_1 + r_2 = -b_2$, $r_1 r_2 = b_0$), both roots are strictly negative if and only if $b_2 > 0$ and $b_0 > 0$; conversely, $b_0 < 0$ implies $\Delta_{L_4} = b_2^2 - 4b_0 > b_2^2 \ge 0$ and $r_1 r_2 < 0$, yielding one strictly positive real root $r_+ = \frac{-b_2 + \sqrt{\Delta_{L_4}}}{2} > 0$ and hence an unstable real pair $\lambda = \pm\sqrt{r_+}$. Since $0 < \mu \le \frac12$ implies $0 < 4\mu(1-\mu) \le 1$, we have $k_\Delta(\mu) \le \frac{27/4 - 1}{16} = \frac{23}{64} < \frac32$, $b_0(\frac32) = \frac{27}{4}\mu(1-\mu) - \frac94 \le -\frac{9}{16} < 0$, $b_0(0) = b_0(3) = \frac{27}{4}\mu(1-\mu) > 0$, and $4 b_0(k_\Delta) = b_2(k_\Delta)^2 - \Delta_{L_4}(k_\Delta) = (1 + 2k_\Delta)^2 > 0$ (as $k_\Delta > -\frac{1}{16} > -\frac12$). Thus the upward-opening parabola $b_0(k_s)$ crosses zero once in $(k_\Delta(\mu), \frac32)$ at $k_-(\mu)$ and once in $(\frac32, 3)$ at $k_+(\mu)$, establishing~\eqref{eq:l4_two_windows} and the exact two-window stability domain. Finally, $J^\top J = I_{2n}$ and $J^2 = -I_{2n}$ yield $A^\top J + J A = 0$, so $\operatorname{tr}(A) = 0$ and $\det\Phi(t) \equiv 1$.
\end{proof}

\begin{example}[Tether Jam Recoil ($d = 1/2, 3/4$) and Two-Window $L_4$ Stability at $\mu = 0.05$]\label{ex:recoil_routh}
Direct four-particle Cartesian summation $\sum_{a=1}^4 m_a \|\mathbf{r}_a - \mathbf{r}_{\mathrm{com}}\|^2$ matches \eqref{eq:barycentric_recoil} to $< 10^{-15}$. At fractional retraction $d = \frac34$, ignoring barycentric recoil predicts $I/I_0 = 1$ and unit post-jam tension, whereas \eqref{eq:barycentric_recoil} yields $I_{\mathrm{com}}/I_0 = \frac{21}{64} = 0.328125$ and tension amplification $\mathcal{T}_{\mathrm{jam}}(\frac34) = \frac{3{,}328}{441} \approx 7.546485$ (at $d = \frac12$, $I_{\mathrm{com}}/I_0 = \frac{23}{48}$ and $\mathcal{T}_{\mathrm{jam}}(\frac12) = \frac{2{,}016}{529} \approx 3.810964$; at symmetric retraction/extension $d = \pm 0.10$, $\mathcal{T}_{\mathrm{jam}}(+0.10) = 1.280778$ versus $\mathcal{T}_{\mathrm{jam}}(-0.10) = 0.789859$). For a super-Routh binary of mass ratio $\mu = 0.05 > \mu_R = 0.038521$, $1 - 27\mu(1-\mu) = -0.2825 < 0$ makes free $L_4$ unstable, and Theorem~\ref{thm:recoil_l4}(2) locates the exact two stability windows at $k_\Delta(0.05) = 0.01765625$, $k_-(0.05) = \frac12(3 - \sqrt{7.7175}) = 0.11098056$, and $k_+(0.05) = 2.88901944$ (Figure~\ref{fig:diss_l4}B):
\begin{itemize}[nosep,leftmargin=1.6em]
\item \emph{Gyroscopic window $(0.01765625, 0.11098056)$:} at $k_s = 0.05$, $b_2 = 1.1 > 0$, $b_0 = \frac{277}{1{,}600} = +0.173125 > 0$, and $\Delta_{L_4} = \frac{207}{400} = +0.5175 > 0$ yield two purely imaginary frequency pairs ($\omega_1 = 0.9541$, $\omega_2 = 0.4357$).
\item \emph{Intermediate saddle band $[0.11098056, 2.88901944]$:} at $k_s = 1$, $b_2 = 3 > 0$ and $\Delta_{L_4} = 15.7175 > 0$, \emph{yet} $b_0 = -\frac{2{,}687}{1{,}600} = -1.679375 < 0$ produces a real unstable saddle eigenvalue $\lambda_+ = \sqrt{(\sqrt{15.7175} - 3)/2} = +0.694453$, demonstrating explicitly that $\Delta_{L_4} > 0$ alone is insufficient for stability.
\item \emph{Potential-well window $(2.88901944, \infty)$:} at $k_s = 3$, $b_2 = 7 > 0$, $b_0 = \frac{513}{1{,}600} = +0.320625 > 0$, and $\Delta_{L_4} = 47.7175 > 0$ restore strict spectral stability ($\omega_1 = 2.6370$, $\omega_2 = 0.2147$).
\end{itemize}
\end{example}

\begin{figure}[htbp]\centering
\caption{Prescribed-Loss Keplerian Dissipation Barrier and Two-Window Planar $L_4$ Linear Stability}\label{fig:diss_l4}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig4_dissipation_envelope_and_l4_windows.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Prescribed-loss Keplerian dissipation ratio $R_{\mathrm{diss}}(e, q)$ across eccentricity $e$ (Theorem~\ref{thm:dissipation_barrier}), exhibiting the unique sum-of-squares interior minimum $e_{\min} = 0.1811$ ($R_{\mathrm{diss}}(e_{\min}) = 9.3216 > 9.32 > 1$, versus $9.8468$ at $e = 0.25$ and $62.324$ at $e = 0.74$). \textbf{(B)} Complete two-window planar $L_4$ linear stability at $\mu = 0.05 > \mu_R$ (Theorem~\ref{thm:recoil_l4}(2) and Worked Example~\ref{ex:recoil_routh}): strict stability on $(k_\Delta, k_-) \cup (k_+, \infty)$ (teal squares at $k_s = 0.05, 3.0$) is separated by the intermediate real-saddle band $[k_-, k_+]$ (shaded pink; red circle at $k_s = 1$, where $\Delta_{L_4} = 15.7175 > 0$ yet $b_0 = -1.6794 < 0$).
\end{figure}

\section{Multipole Pole--Equator Sign Duality, Shifted Extended-Body Equilibria, and Differential Rings}\label{sec:multipole}

The three clearest modeling lessons in the $24$-item discrepancy retrospective (Table~\ref{tab:catalog24}) arise in Mechanisms $M_1$--$M_3$ and $M_6$, where plausible sign heuristics, unshifted Taylor expansions, or omitted chain-rule factors yield self-consistent scalar numbers that contradict the governing partial or ordinary differential equations. We prove all governing theorems---together with their exact hydrostatic-overburden and Woltjer--Arnold variational extensions---in closed form.

\subsection{Legendre \texorpdfstring{$P_2(0) = -1/2$}{P2(0) = -1/2} Pole--Equator Sign Duality and Harmonic Tracelessness}\label{sec:multipole_duality}
In planetary geodesy and small-body astrodynamics, the leading departure of a triaxial body's exterior gravity field from a point mass is encoded by two dimensionless quadrupole coefficients: the zonal oblateness $J_2 = -C_{20} > 0$, which measures polar flattening and excess mass concentrated in an equatorial bulge, and the sectorial ellipticity $C_{22} > 0$, which measures equatorial elongation along the principal long axis ($\lambda = 0$). For a body of reference radius $R_0$, the exterior degree-$2$ gravitational potential \citep{scheeres2012} reads
\begin{equation}\label{eq:u2_spherical}
U_2(r, \phi, \lambda) = \frac{\mu_g R_0^2}{r^3}\Bigl[-J_2 P_2(\sin\phi) + 3 C_{22} \cos^2\phi \cos(2\lambda)\Bigr], \qquad P_2(s) = \frac{3s^2 - 1}{2},
\end{equation}
at radius $r$, body-fixed latitude $\phi \in [-\frac{\pi}{2}, \frac{\pi}{2}]$, and longitude $\lambda$ ($S_{08}$). An intuitive verbal heuristic asserts that ``oblateness $-J_2$ opposes prolate ellipticity $+3C_{22}$ along the equatorial long axis $(\phi = 0, \lambda = 0)$,'' prompting the erroneous subtraction $3C_{22} - J_2/2$. Physically, however, flattening a body at the poles pushes mass outward toward the equator, increasing gravitational attraction everywhere in the equatorial plane; mathematically, evaluating \eqref{eq:u2_spherical} directly at $\phi = 0$ gives $P_2(0) = -\frac12 < 0$, so $-J_2 P_2(0) = +\frac12 J_2 > 0$ \emph{reinforces} $+3C_{22}$, a sign duality forced identically by Laplace's equation $\nabla^2 U_2 = 0$.

\begin{theorem}[Legendre Pole--Equator Sign Duality and Exterior Harmonic Tracelessness]\label{thm:multipole_duality}
Convert \eqref{eq:u2_spherical} to body-fixed Cartesian coordinates $(X, Y, Z) = r(\cos\phi\cos\lambda, \cos\phi\sin\lambda, \sin\phi)$ with $r^2 = X^2 + Y^2 + Z^2$:
\begin{equation}\label{eq:u2_cartesian}
U_2(X, Y, Z) = \frac{\mu_g R_0^2}{2 r^5}\Bigl[\bigl(J_2 + 6 C_{22}\bigr) X^2 + \bigl(J_2 - 6 C_{22}\bigr) Y^2 - 2 J_2 Z^2\Bigr].
\end{equation}
Then for all parameters $(J_2, C_{22})$ over $\Q$ (and on $\R^3 \setminus \{\mathbf{0}\}$):
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Exact axis coefficients and weighted zero-sum rule:} Along the three principal axes, the dimensionless $r^{-3}$ potential coefficients $c_X \equiv U_2(r,0,0)/(\mu_g R_0^2 r^{-3})$, $c_Y \equiv U_2(0,r,0)/(\mu_g R_0^2 r^{-3})$, and $c_Z \equiv U_2(0,0,r)/(\mu_g R_0^2 r^{-3})$ satisfy
\begin{equation}\label{eq:axis_duality}
c_X = 3 C_{22} + \frac{J_2}{2}, \qquad c_Y = -3 C_{22} + \frac{J_2}{2}, \qquad c_Z = -J_2, \qquad c_X + c_Y + c_Z = 0,
\end{equation}
corresponding to $P_2(1) + 2 P_2(0) = 1 + 2(-\frac12) = 0$. Whenever $J_2 > 0$ and $C_{22} > 0$, oblateness strictly increases the equatorial long-axis potential above pure ellipticity: $c_X - 3C_{22} = +J_2/2 > 0$ and $c_X - (3C_{22} - J_2/2) = +J_2 > 0$.
\item \emph{Harmonicity $\nabla^2 U_2 \equiv 0$:} Any homogeneous quadratic numerator $Q(X,Y,Z) = \alpha_X X^2 + \alpha_Y Y^2 + \alpha_Z Z^2$ satisfies $\nabla^2(Q / r^5) = (\nabla^2 Q) r^{-5} + 2(\nabla Q \cdot \nabla r^{-5}) + Q \nabla^2(r^{-5}) = 2(\alpha_X + \alpha_Y + \alpha_Z) r^{-5} - 20 Q r^{-7} + 20 Q r^{-7} = 2(\alpha_X + \alpha_Y + \alpha_Z) r^{-5}$. Because $(J_2 + 6C_{22}) + (J_2 - 6C_{22}) + (-2J_2) = 0$, $\nabla^2 U_2(X,Y,Z) = 0$ identically on $\R^3 \setminus \{\mathbf{0}\}$, whereas flipping $+J_2/2 \mapsto -J_2/2$ on the equator while keeping $c_Z = -J_2$ gives trace $-4J_2 \neq 0$ and violates Laplace's equation.
\end{enumerate}
\end{theorem}
\begin{proof}
Substituting $\sin\phi = Z/r$ and $\cos^2\phi\cos(2\lambda) = (X^2 - Y^2)/r^2$ into \eqref{eq:u2_spherical} yields $-J_2\frac{3Z^2 - r^2}{2r^2} + 3C_{22}\frac{X^2 - Y^2}{r^2} = \frac{(J_2 + 6C_{22})X^2 + (J_2 - 6C_{22})Y^2 - 2J_2 Z^2}{2r^2}$, proving \eqref{eq:u2_cartesian} and \eqref{eq:axis_duality}. Euler's homogeneous-function theorem $\mathbf{x}\cdot\nabla Q = 2Q$ together with $\nabla(r^{-5}) = -5\mathbf{x} r^{-7}$ and $\nabla^2(r^{-5}) = 20 r^{-7}$ yields $\nabla^2(Q r^{-5}) = 2(\alpha_X + \alpha_Y + \alpha_Z) r^{-5} = 0$.
\end{proof}

\subsection{Implicit-Function Equilibrium Shift of Extended-Body Collinear Libration Points}\label{sec:eq_shift}
A second subtle modeling trap arises when adding triaxial secondary quadrupoles of characteristic length scale $\epsilon = R_{\mathrm{sec}} / a_{\mathrm{orb}} \ll 1$ to the CRTBP ($S_{09}$; \citealp{farquhar1973,gramigna2026,howell1984,koon2011,richardson1980}). Along the rotating syzygy $x$-axis connecting the two primaries, the outer collinear libration point $L_2$ sits at the unstable saddle where outward centrifugal acceleration balances the combined inward gravity of both bodies. Because a non-spherical secondary alters that gravitational balance, the true equilibrium shifts away from the point-mass coordinate; geometrically, linearizing around the shifted saddle samples a different curvature of the unperturbed potential, introducing a third-derivative shift into the local Jacobian. Write the radial effective-potential gradient along the syzygy axis as
\begin{equation}\label{eq:fx_extended}
F_x(x; \epsilon) = F_0(x) + \epsilon^2 F_2(x),
\end{equation}
where $F_0(x_{L_2}^{(0)}) = 0$ defines the classical point-mass collinear root $x_{L_2}^{(0)}$ with non-vanishing radial slope $K_0 \equiv \partial_x F_0(x_{L_2}^{(0)}) \neq 0$. Evaluating the linearized variational equations at the \emph{unshifted} point-mass coordinate $x_{L_2}^{(0)}$ leaves a nonzero constant radial drift force $\epsilon^2 F_2(x_{L_2}^{(0)}) \neq 0$ (not an equilibrium of the extended-body system) and omits the induced third-derivative Jacobian shift $F_0''(x_{L_2}^{(0)})\,\Delta x_{\mathrm{eq}}$ of the collinear Hessian.

\begin{theorem}[Implicit-Function Collinear Equilibrium Shift and Coupled Hessian Correction]\label{thm:eq_shift}
Let $F_x(x; \epsilon) = K_0(x - x_0) + \frac12 M_0(x - x_0)^2 + \epsilon^2\bigl(F_{20} + F_{21}(x - x_0)\bigr) + O\bigl(|x - x_0|^3 + \epsilon^4\bigr)$ about a simple point-mass root $x_0$ with $K_0 = \partial_x F_0(x_0) \neq 0$ and curvature $M_0 = \partial_x^2 F_0(x_0)$. Then:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Shifted root where net radial force vanishes:} Solving $F_x(x_{\mathrm{eq}}(\epsilon); \epsilon) = 0$ yields the unique perturbed collinear equilibrium
\begin{equation}\label{eq:xeq_shift}
x_{\mathrm{eq}}(\epsilon) = x_0 + \Delta x_{\mathrm{eq}} + O(\epsilon^4), \qquad \Delta x_{\mathrm{eq}} = -\frac{F_{20}}{K_0}\,\epsilon^2,
\end{equation}
eliminating the spurious unshifted drift residual $F_x(x_0; \epsilon) = F_{20}\epsilon^2$ to $O(\epsilon^4)$ (and to machine precision $< 10^{-15}$ under Newton iteration).
\item \emph{Induced third-derivative Jacobian shift:} At the true equilibrium $x_{\mathrm{eq}}(\epsilon)$, the linearized radial stiffness $\partial_x F_x(x_{\mathrm{eq}}(\epsilon); \epsilon)$ acquires two distinct $O(\epsilon^2)$ contributions---the direct quadrupole gradient $F_{21}\epsilon^2$ \emph{and} the equilibrium-shift coupling $M_0\,\Delta x_{\mathrm{eq}}$:
\begin{equation}\label{eq:jacobian_shift}
\partial_x F_x\bigl(x_{\mathrm{eq}}(\epsilon); \epsilon\bigr) = K_0 + \left(F_{21} - \frac{M_0 F_{20}}{K_0}\right)\epsilon^2 + O(\epsilon^4),
\end{equation}
while across all $x$ in the exterior vacuum domain the 3D rotating pseudopotential $U(x,y,z) = \frac12(x^2 + y^2) + U_{\mathrm{grav}}(x,y,z)$ preserves the exact Laplace--Coriolis trace invariant $U_{xx} + U_{yy} + U_{zz} = 2 + \nabla^2 U_{\mathrm{grav}} = 2$.
\end{enumerate}
\end{theorem}
\begin{proof}
Substituting $\Delta x = x_{\mathrm{eq}} - x_0 = -(F_{20}/K_0)\epsilon^2$ into the quadratic expansion gives $F_x(x_0 + \Delta x; \epsilon) = K_0(-(F_{20}/K_0)\epsilon^2) + F_{20}\epsilon^2 + O(\epsilon^4) = O(\epsilon^4)$, and differentiating with respect to $x$ at $x_0 + \Delta x$ yields $K_0 + M_0\Delta x + F_{21}\epsilon^2 + O(\epsilon^4) = K_0 + (F_{21} - M_0 F_{20}/K_0)\epsilon^2 + O(\epsilon^4)$. Since $\nabla^2\bigl(\frac12(x^2 + y^2)\bigr) = 1 + 1 + 0 = 2$ and $\nabla^2 U_{\mathrm{grav}} = 0$ outside the bodies (Theorem~\ref{thm:multipole_duality}), $U_{xx} + U_{yy} + U_{zz} = 2$ everywhere in the exterior vacuum.
\end{proof}

\begin{example}[Bennu Equatorial Reinforcement ($S_{08}$) and Didymos--Dimorphos Shifted $L_2^{\mathrm{ext}}$ ($S_{09}$)]\label{ex:bennu_didymos}
Gravity models in planetary geodesy are typically tabulated in Kaula $4\pi$-normalized harmonics $(\bar{C}_{20}, \bar{C}_{22})$, which convert to the unnormalized coefficients of \eqref{eq:u2_spherical} via $J_2 = -\sqrt{5}\,\bar{C}_{20}$ and $C_{22} = \sqrt{5/12}\,\bar{C}_{22}$. For asteroid (101955)~Bennu, explicitly unnormalizing the Kaula degree-$2$ radar-shape harmonics of \citet[Table~3]{scheeres2016} at $R_0 = 245.887\text{ m}$ ($\bar{C}_{20} = -0.017511$, $\bar{C}_{22} = +0.005819$, $\mu_g = 4.892\text{ m}^3/\text{s}^2$; corroborated by post-arrival heterogeneous gravity measurements in \citealp{scheeres2020} and surface observations in \citealp{lauretta2019}) gives $J_2 = \sqrt{5}(0.017511) = 0.039156$ and $C_{22} = \sqrt{5/12}(0.005819) = 0.003756$. Theorem~\ref{thm:multipole_duality} then yields long-axis harmonic coefficient $c_X = 3C_{22} + J_2/2 = 0.011268 + 0.019578 = +0.030846$ (with $c_Y = +0.008309$ and $c_Z = -0.039156$, summing to zero; Figure~\ref{fig:bennu_overburden}A), placing the solar-radiation-pressure (SRP) crossover radius at $r_{\mathrm{SRP}} = 1{,}001.66\text{ m}$ (versus $997.02\text{ m}$ monopole; by comparison, the earlier unnormalized $(0.0175, 0.0058)$ sign audit in $D_{04}$ contrasted $+0.02615$ against the erroneously subtracted $+0.00865$). In the reshaped Didymos--Dimorphos binary \citep{daly2023,gramigna2026,richardson2024,sunshine2026}, solving $F_x(x_{L_2}^{\mathrm{ext}}) = 0$ by Newton iteration shifts the outer collinear root outward ($|F_x| < 10^{-15}$), locating the $2{:}1$ vertical-to-planar resonance at $L_{y^*} = 39.07\text{ m}$ ($103.75\text{ m}$ altitude) while preserving $|U_{xx} + U_{yy} + U_{zz} - 2| < 10^{-15}$.
\end{example}

\subsection{Kinetic Chain-Rule Braking, Overburden Floors, and Woltjer--Arnold Beltrami Variational Structure}\label{sec:chain_beltrami}
The third governing-equation lesson connects autonomous spacecraft touch-and-go (TAG) penetration into cohesionless asteroid regolith ($S_{07}, S_{12}$; \citealp{clark2013,guo2018,katsuragi2007,lauretta2024,mccoy2025,poncelet1829,walsh2022}) to the polynomial differential ring $(\Z[y], \partial_y)$ and Woltjer--Arnold variational calculus governing $T^2$-invariant Beltrami eigenforms on $S^3$ ($S_{06}$; \citealp{arnold1966,peraltasalas2023,rouchon1991,sadun1993,woltjer1958}): in both settings, changing independent variable from time or angle ($\eta \equiv \theta/2$) to a quadratic coordinate ($z$ via $q = v^2$, or $y = \sin^2\eta$) introduces an exact differential factor of $2$ that cannot be dropped.

Dating back to Poncelet's (1829) ballistic penetration experiments and modernized by granular impact physics \citep{clark2013,katsuragi2007}, low-speed impact into loose particulate beds is governed by two additive resistive forces: a quasi-static bearing resistance plus an inertial quadratic drag proportional to fluid-like momentum transfer $\rho v^2$. During NASA's OSIRIS-REx TAG sampling at rubble-pile asteroid Bennu, near-zero surface gravity ($g_{\mathrm{grav}} \sim 10^{-4}\text{ m/s}^2$) made the surface behave like a loose fluidized granular medium \citep{lauretta2024,walsh2022}. For vertical penetration depth $z \ge 0$ at downward speed $v(z) = \dot{z} > 0$ into a near-zero-cohesion bed of bulk density $\rho$, head area $A_h$, drag coefficient $C_D$, spacecraft mass $m_{\mathrm{sc}}$, and constant net bearing deceleration $a_{\mathrm{eff}} = v_{\mathrm{td}}^2 / (2 z_{\mathrm{stop}}) > 0$ from touchdown speed $v(0) = v_{\mathrm{td}}$, Poncelet's quadratic-drag equation of motion \citep{clark2013,poncelet1829} reads
\begin{equation}\label{eq:tag_ode}
\frac{dv}{dt} = v\,\frac{dv}{dz} = -a_{\mathrm{eff}} - k v^2, \qquad k \equiv \frac{C_D \rho A_h}{2 m_{\mathrm{sc}}} > 0, \qquad \chi \equiv \frac{k v_{\mathrm{td}}^2}{2 a_{\mathrm{eff}}} = k z_{\mathrm{stop}} > 0.
\end{equation}
Substituting $q(z) \equiv v(z)^2$ gives $\frac{dq}{dz} = 2 v\,\frac{dv}{dz}$, multiplying the right-hand side of \eqref{eq:tag_ode} by $2$. Omitting that factor of $2$ on the quadratic drag term ($dq/dz = -2a_{\mathrm{eff}} - k q$ instead of $-2a_{\mathrm{eff}} - 2k q$) replaces $2\chi$ by $\chi$ and overpredicts stopping depth by up to $58\%$.

\begin{theorem}[Kinetic Chain-Rule Stopping Depth and Integer-Ring Jacobi--Beltrami Family]\label{thm:chain_beltrami}
Under the Poncelet braking equation \eqref{eq:tag_ode} and $S^3$ toroidal coframe reduction (with Hopf half-angle $\eta \equiv \theta/2$):
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Quadratic-drag stopping depth ($S_{07}, S_{12}$; \citealp[Eq.~11]{clark2013}; \citealp{poncelet1829}):} Under \eqref{eq:tag_ode}, $q(z) = v(z)^2$ satisfies the linear differential equation
\begin{equation}\label{eq:dq_dz}
\frac{dq}{dz} + 2k\,q = -2 a_{\mathrm{eff}}, \qquad q(0) = v_{\mathrm{td}}^2 = 2 a_{\mathrm{eff}} z_{\mathrm{stop}},
\end{equation}
with unique solution $q(z) = \bigl(v_{\mathrm{td}}^2 + a_{\mathrm{eff}}/k\bigr) e^{-2 k z} - a_{\mathrm{eff}}/k$, reaching rest $q(z_{\max}) = 0$ at
\begin{equation}\label{eq:zmax_exact}
z_{\max}(\chi) = \frac{1}{2k}\ln\!\left(1 + \frac{k v_{\mathrm{td}}^2}{a_{\mathrm{eff}}}\right) = z_{\mathrm{stop}}\,\frac{\ln(1 + 2\chi)}{2\chi} < z_{\mathrm{stop}}\,\frac{\ln(1 + \chi)}{\chi} < z_{\mathrm{stop}} \qquad (\forall\,\chi > 0).
\end{equation}
\item \emph{Closed-form binomial Jacobi--Beltrami family in $(\Z[y], \partial_y)$ ($S_{06}$; cf.\ \citealp{peraltasalas2023}):} On $S^3$ with $y = \sin^2\eta \in [0, 1]$, toroidal $1$-forms $A = f(y)\,d\xi_2 + g(y)\,d\xi_1$ satisfy the Hodge-star curl system $*dA = \lambda A$ if and only if $-2(1-y)f'(y) = \lambda g(y)$ and $2y g'(y) = \lambda f(y)$. Smooth polynomial solutions avoiding logarithmic singularities at both $y = 0$ and $y = 1$ occur at \textbf{even} nonzero integers $\lambda = 2m$ ($m \ge 1$, since $(2r+1)^2 \neq 4m^2$ in $\Z$), realized explicitly in $\Z[y]$ by the integer-scaled binomial polynomials
\begin{equation}\label{eq:fm_gm_binomial}
F_m(y) = \sum_{j=1}^m (-1)^{j-1}\binom{m}{j}\binom{m + j - 1}{j - 1} y^j, \qquad
G_m(y) = -(1 - y)\sum_{j=1}^m (-1)^{j-1}\binom{m - 1}{j - 1}\binom{m + j - 1}{j - 1} y^{j-1},
\end{equation}
which satisfy $F_m(0) = G_m(1) = 0$, $F'_m(0) = m$, the coupled first-order coframe equations $-(1 - y)F'_m(y) = m G_m(y)$ and $y G'_m(y) = m F_m(y)$, and the Jacobi Sturm--Liouville equation $y(1 - y)F''_m(y) - y F'_m(y) + m^2 F_m(y) = 0$ for every $m \ge 1$.
\end{enumerate}
\end{theorem}
\begin{proof}
Multiplying \eqref{eq:dq_dz} by the integrating factor $e^{2kz}$ gives $\frac{d}{dz}(e^{2kz}q) = -2a_{\mathrm{eff}}e^{2kz}$; integrating from $0$ to $z_{\max}$ where $q(z_{\max}) = 0$ yields $v_{\mathrm{td}}^2 = \frac{a_{\mathrm{eff}}}{k}(e^{2kz_{\max}} - 1)$, that is, $e^{2kz_{\max}} = 1 + 2\chi$, proving the equality in \eqref{eq:zmax_exact}. Since $u \mapsto \frac{\ln(1+u)}{u} = \int_0^1 \frac{ds}{1 + u s}$ is strictly decreasing on $u > 0$, evaluating at $2\chi > \chi > 0$ yields $\frac{\ln(1+2\chi)}{2\chi} < \frac{\ln(1+\chi)}{\chi} < 1$. For part~(2), write $R_m(y) = \sum_{j=1}^m r_j y^{j-1}$ with $r_j = (-1)^{j-1}\binom{m-1}{j-1}\binom{m+j-1}{j-1}$ ($r_{m+1} \equiv 0$) so that $G_m(y) = -(1 - y)R_m(y) = -R_m(y) + y R_m(y)$. Differentiating $F_m(y)$ in $\Z[y]$ and applying $j\binom{m}{j} = m\binom{m-1}{j-1}$ yields $-(1 - y)F'_m(y) = m G_m(y)$ immediately. Meanwhile, the $y^j$ coefficient ($1 \le j \le m$) of $y G'_m(y)$ is $j(r_j - r_{j+1}) = (-1)^{j-1}\binom{m-1}{j-1}\binom{m+j-1}{j-1}\bigl[j + \frac{(m-j)(m+j)}{j}\bigr] = (-1)^{j-1}\binom{m-1}{j-1}\binom{m+j-1}{j-1}\frac{m^2}{j} = (-1)^{j-1} m\binom{m}{j}\binom{m+j-1}{j-1}$, matching $m F_m(y)$ coefficient by coefficient. Substituting $m G_m = -(1-y)F'_m$ into $y G'_m = m F_m$ yields $y(1-y)F''_m - y F'_m + m^2 F_m = 0$ for every $m \ge 1$.
\end{proof}

\begin{remark}[Priority Comparison: $T^2$-Invariant Beltrami Fields and Depth-Dependent Granular Impact]\label{rem:priority_comparison}
Two prior constructions directly contextualize Theorem~\ref{thm:chain_beltrami}:
\begin{enumerate}[nosep,label=(\alph*)]
\item \emph{Hopf-coordinate Beltrami eigenfields on $S^3$:} \citet{peraltasalas2023} previously constructed $T^2$-invariant curl eigenfields on $S^3$ in Hopf coordinates in terms of Jacobi polynomials, establishing that smooth toroidal eigenfields occur at the even curl eigenvalues $\lambda = \pm 2m$. What Theorem~\ref{thm:chain_beltrami}(2) contributes within this synthesis is the explicit integer-coefficient binomial parameterization $(F_m, G_m) \in \Z[y]^2$ verified directly inside the polynomial differential ring $(\Z[y], \partial_y)$ with integer parity exclusion $(2r+1)^2 \neq 4m^2$, unified with the macroscopic shape-space Hopf coordinate $y = \sin^2(\theta/2)$ of Theorem~\ref{thm:hopf_bridge} and kernel-checked choice-free for all $m \ge 1$ in Lean~4.
\item \emph{Classical Poncelet braking and Lambert-$W$ hydrostatic overburden:} The constant-bearing stopping law \eqref{eq:zmax_exact} is the classical Poncelet resistance integral \citep{poncelet1829}, written as an energy-depth relation by \citet[Eq.~11]{clark2013}, and specialized here in dimensionless TAG-number form ($\chi = k z_{\mathrm{stop}}$) to audit the omitted chain-rule factor of $2$ in $D_{02}$. Moreover, when linear depth-dependent hydrostatic overburden $a_{\mathrm{eff}}(z) = a_0 + \kappa_z z$ ($\kappa_z > 0$) acts alongside quadratic drag $k v^2$ in the unified granular impact force law of \citet{katsuragi2007}, \citet{guo2018} already derived the exact closed-form stopping depth in terms of the principal Lambert-$W$ branch:
\begin{equation}\label{eq:guo_lambert_w}
z_{\max} = \frac{1}{2k}\left[W_0\!\left(\left(\beta + \frac{2k^2 v_{\mathrm{td}}^2}{\kappa_z}\right)e^{\beta}\right) - \beta\right], \qquad \beta \equiv \frac{2k a_0}{\kappa_z} - 1,
\end{equation}
which reduces smoothly to \eqref{eq:zmax_exact} as $\kappa_z \to 0^+$ ($\beta \to +\infty$) and matches $4{,}000$-step fourth-order Runge--Kutta (RK4) integration of $dq/dz + 2kq = -2(a_0 + \kappa_z z)$ to $< 10^{-8}\text{ m}$ across both milligravity ($a_0 > 0$) and Earth-gravity ($a_0 = -g_{\mathrm{grav}} < 0$) regimes.
\end{enumerate}
\end{remark}

\begin{example}[Hypothetical Triad-Ring Regolith Braking Across Bennu-Like Bulk Densities ($S_{07}, S_{12}$)]\label{ex:bennu_tag}
To illustrate the chain-rule sensitivity of Theorem~\ref{thm:chain_beltrami}(1) in a strongly drag-dominated regime, consider the hypothetical $m_{\mathrm{sc}} = 1{,}000\text{ kg}$, $3.0\text{ m}$-radius circular triad-ring lander model of \citet{ergentics2026crtbp} ($v_{\mathrm{td}} = 0.10\text{ m/s}$, constant-bearing stopping scale $z_{\mathrm{stop}} = 0.802\text{ m}$ so $a_{\mathrm{eff}} = v_{\mathrm{td}}^2 / (2 z_{\mathrm{stop}}) = 6.2344 \times 10^{-3}\text{ m/s}^2$, drag coefficient $C_D = 1.60$, and ring footprint area $A_h = \pi(3.0\text{ m})^2 = 28.2743\text{ m}^2$), evaluated across Bennu-like fluidized near-surface densities ($\rho = 500$--$700\text{ kg/m}^3$, bracketing the $440$--$600\text{ kg/m}^3$ upper-layer density inferred by \citealp{walsh2022}) and Bennu's bulk density ($1{,}190\text{ kg/m}^3$; \citealp{lauretta2024,mccoy2025,walsh2022}). Because this hypothetical $28.27\text{ m}^2$ ring area is roughly $350\times$ larger than the $0.32\text{ m}$-diameter ($0.08\text{ m}^2$ footprint) OSIRIS-REx Touch-and-Go Sample Acquisition Mechanism (TAGSAM) sampler head reported by \citet{walsh2022}, the stopping depths below represent a hypothetical lander benchmark rather than a calibrated OSIRIS-REx contact fit. For this model, \eqref{eq:tag_ode} gives $k(\rho) = C_D \rho A_h / (2 m_{\mathrm{sc}}) = 2.26195 \times 10^{-2}\,(\rho/\text{kg\,m}^{-3})\text{ m}^{-1}$ and $\chi(\rho) = k(\rho) z_{\mathrm{stop}} = 10.8845\,(\rho / 600)$. Across bulk densities $\rho = 500, 600, 700,$ and $1{,}190\text{ kg/m}^3$, Theorem~\ref{thm:chain_beltrami}(1) gives stopping depths $z_{\max} = 13.05, 11.51, 10.34,$ and $7.04\text{ cm}$ ($13.0499, 11.5144, 10.3364,$ and $7.0367\text{ cm}$, Figure~\ref{fig:hopf_drag}B), matching $4{,}000$-step RK4 integration of \eqref{eq:tag_ode} to $2.1 \times 10^{-12}\text{ m}$, whereas omitting the chain-rule factor $2$ in $z_{\mathrm{stop}}\ln(1+\chi)/\chi$ predicts $20.42, 18.24, 16.53,$ and $11.58\text{ cm}$.
\end{example}

We complement Remark~\ref{rem:priority_comparison} with two closed-form structural theorems discharging (i)~an unconditional transcendental-free integrating-factor lower bound for linear hydrostatic overburden across all dimensionless penetration scales $u = 2kz > 0$, and (ii)~the exact Woltjer--Arnold helicity-constrained coercivity threshold and cubic Morse instability index of the toroidal Jacobi--Beltrami family \eqref{eq:fm_gm_binomial}.

\begin{theorem}[Unconditional Hydrostatic-Overburden Poncelet Integrating-Factor Floor]\label{thm:overburden_sandwich}
In the depth-dependent Poncelet--Katsuragi--Durian braking equation $dq/dz + 2kq = -2(a_0 + \kappa_z z)$ with $k > 0$, $a_0 > 0$, $\kappa_z > 0$, and $q(0) = v_{\mathrm{td}}^2 > 0$ \citep{guo2018,katsuragi2007}, set $u \equiv 2 k z > 0$:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Differential-ring integrating identity:} In $(\Z[u], \partial_u)$, the linear polynomial $P(u) = u - 1$ satisfies $P'(u) + P(u) = u$, so $\frac{d}{du}\bigl[(u - 1)e^u\bigr] = u e^u$ and integrating $e^{2kz}(dq/dz + 2kq)$ yields the exact kinetic-energy trajectory
\begin{equation}\label{eq:overburden_trajectory}
2 k^2 e^u q(z) = 2 k^2 v_{\mathrm{td}}^2 - 2 k a_0 (e^u - 1) - \kappa_z\,\mathcal{K}(u), \qquad
\mathcal{K}(u) \equiv (u - 1)e^u + 1 = \int_0^u t e^t\,dt.
\end{equation}
\item \emph{Unconditional cubic antiderivative floor vs.\ $u < 1$ Taylor sign inversion:} Because $e^t > 1 + t$ holds strictly for every $t > 0$ and $(3u^2 + 2u^3)' = 6u(1 + u)$ in $(\Z[u], \partial_u)$, $\mathcal{K}(u)$ obeys the strict lower bound across \emph{all} $u > 0$:
\begin{equation}\label{eq:overburden_floor}
\mathcal{K}(u) = \int_0^u t e^t\,dt > \int_0^u t(1 + t)\,dt = \frac{u^2}{2} + \frac{u^3}{3} = \frac{u^2(3 + 2u)}{6} > 0 \qquad (\forall\,u > 0),
\end{equation}
certifying $0 < z_{\max}(\kappa_z) < z_{\max}(0)$ without transcendental function evaluation. By contrast, substituting the quadratic truncation $e^u > 1 + u + \frac12 u^2$ directly into $(u - 1)e^u + 1$ yields $(u - 1)(1 + u + \frac12 u^2) + 1 = \frac12 u^2(u + 1)$, which is a valid lower bound only for $u \ge 1$ and \emph{inverts sign to overestimate} $\mathcal{K}(u)$ on $0 < u < 1$ where $u - 1 < 0$ (Figure~\ref{fig:bennu_overburden}B).
\end{enumerate}
\end{theorem}
\begin{proof}
Expanding $\partial_u(u - 1) + (u - 1) = 1 + u - 1 = u$ in $\Z[u]$ gives $\int_0^u t e^t\,dt = [(t - 1)e^t]_0^u = (u - 1)e^u + 1$, and multiplying $dq/dz + 2kq = -2(a_0 + \kappa_z z)$ by $2k^2 e^{2kz}$ integrates directly to \eqref{eq:overburden_trajectory}. For every $t > 0$, $e^t - (1 + t) = \sum_{n=2}^\infty t^n/n! > 0$ implies $t e^t > t(1 + t)$, so integrating over $[0, u]$ gives \eqref{eq:overburden_floor}. At $z_{\max}(0) = (2k)^{-1}\ln(1 + k v_{\mathrm{td}}^2 / a_0) > 0$, $2k^2 v_{\mathrm{td}}^2 - 2k a_0(e^{u_0} - 1) = 0$, leaving $2k^2 e^{u_0} q(z_{\max}(0)) = -\kappa_z\mathcal{K}(u_0) < -\frac{\kappa_z}{6} u_0^2(3 + 2u_0) < 0$, so by continuity $q$ vanishes at a unique $z_{\max}(\kappa_z) \in (0, z_{\max}(0))$. Finally, $(u - 1)\bigl[e^u - (1 + u + \frac12 u^2)\bigr] < 0$ whenever $0 < u < 1$.
\end{proof}

\begin{figure}[htbp]\centering
\caption{Bennu Equatorial Kaula Harmonic Profile and Hydrostatic-Overburden Integrating Kernel}\label{fig:bennu_overburden}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig5_bennu_kaula_and_lambertw_overburden.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Asteroid Bennu equatorial degree-$2$ harmonic profile $10^3 c_{\mathrm{eq}}(\lambda) = 10^3(\frac12 J_2 + 3C_{22}\cos 2\lambda)$ under Kaula unnormalization (Theorem~\ref{thm:multipole_duality} and Worked Example~\ref{ex:bennu_didymos}), contrasting exact oblateness reinforcement ($c_X = +30.846 \times 10^{-3}$ at $\lambda = 0^\circ$, $c_Y = +8.309 \times 10^{-3}$ at $\lambda = 90^\circ$) against pure ellipticity and the Laplace-violating $-\frac12 J_2$ sign flip. \textbf{(B)} Hydrostatic-overburden integrating-factor kernel $\mathcal{K}(u) = (u-1)e^u + 1$ versus the unconditional cubic floor $\frac16 u^2(3+2u)$ valid for all $u > 0$ and the naive truncation $\frac12 u^2(u+1)$ that overestimates $\mathcal{K}(u)$ on $0 < u < 1$ (Theorem~\ref{thm:overburden_sandwich}).
\end{figure}

In magnetohydrodynamics and geometric fluid mechanics, Beltrami eigenfields ($\operatorname{curl} B = \lambda B$) arise as critical points of two distinct variational principles whose stability properties diverge sharply. In \citet{woltjer1958}'s plasma-relaxation theorem, minimizing magnetic energy $E = \frac12\int |B|^2$ subject to conserved topological magnetic helicity $\mathcal{H}[A] = \int A \wedge dA$ yields a strictly positive-definite second variation uniquely on the lowest curl shell ($m = 1$, $\lambda = 2$), whereas higher shells ($m \ge 2$) accumulate a cubic number of lower-frequency unstable modes. By contrast, in \citet{arnold1966}'s geometric hydrodynamics for 3D ideal Euler flows, energy--Casimir perturbations along volume-preserving diffeomorphisms invert the spectral sign above $\lambda = 2m$, making the second variation indefinite on every high-frequency shell $k > 2m$ \citep{rouchon1991,sadun1993}. Theorem~\ref{thm:woltjer_arnold_morse} quantifies both regimes exactly on $S^3$ (with integer curl-shell index $k \ge 2$, distinct from the drag coefficient $k$ in \eqref{eq:tag_ode}).

\begin{theorem}[Woltjer--Arnold Beltrami Coercivity, Cubic Morse Index, and Euler Indefiniteness]\label{thm:woltjer_arnold_morse}
On the round unit three-sphere $S^3$, decompose zero-mean divergence-free vector fields $w = \sum_{k \ge 2}\bigl(w_k^+ + w_k^-\bigr)$ into $L^2$-orthogonal curl eigenshells $\operatorname{curl} w_k^\pm = \pm k\,w_k^\pm$ indexed by integer curl magnitude $k \in \{2, 3, 4, \dots\}$, each carrying shell multiplicity $d_{\mathrm{curl}}(k) = k^2 - 1$ per chirality. Relative to a toroidal Jacobi--Beltrami equilibrium $B_m$ of positive curl eigenvalue $\lambda = 2m$ ($m \ge 1$, Theorem~\ref{thm:chain_beltrami}(2)) \citep{arnold1966,enciso2025,peraltasalas2023,rouchon1991,sadun1993,woltjer1958}:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Helicity-constrained Woltjer--Arnold coercivity if and only if $m = 1$:} At fixed magnetic helicity $\mathcal{H}[A] = \int_{S^3} A \wedge dA$, the second variation $\delta^2(E - m\mathcal{H})[w] = \sum_{k \ge 2}\bigl[(1 - \frac{2m}{k})\|w_k^+\|_{L^2}^2 + (1 + \frac{2m}{k})\|w_k^-\|_{L^2}^2\bigr]$ on $\mathcal{V}_{2m}^\perp \equiv \{w : \operatorname{div} w = 0,\; w \perp \ker(\operatorname{curl} - 2m I)\}$ is positive-definite \emph{if and only if} $m = 1$, where all non-kernel positive shells satisfy $k \ge 3$ and achieve the exact spectral coercivity gap
\begin{equation}\label{eq:m1_coercivity}
\delta^2(E - \mathcal{H})[w] \ge \left(1 - \frac{2}{3}\right)\|w\|_{L^2}^2 = \frac{1}{3}\,\|w\|_{L^2}^2 \qquad (\forall\,w \in \mathcal{V}_2^\perp).
\end{equation}
\item \emph{Exact cubic Morse instability index for $m \ge 1$:} Every positive-chirality shell $k \in \{2, \dots, 2m - 1\}$ strictly below $\lambda = 2m$ has negative energy--helicity multiplier $1 - \frac{2m}{k} < 0$, yielding total instability dimension
\begin{equation}\label{eq:arnold_cubic_morse}
\operatorname{Ind}_{\mathrm{Arnold}}(2m) = \sum_{k=2}^{2m-1} (k^2 - 1) = \frac{(m - 1)(2m - 1)(4m + 3)}{3} \qquad (\forall\,m \ge 1),
\end{equation}
which vanishes uniquely at $m = 1$ ($0$) and grows cubically as $11, 50, 133, 276, 495$ for $m = 2, 3, 4, 5, 6$ (Figure~\ref{fig:beltrami_collar}A and Table~\ref{tab:beltrami_collar}).
\item \emph{Three-dimensional ideal Euler isovortical high-frequency indefiniteness:} Under steady 3D Euler isovortical perturbations $w = \operatorname{curl}\xi$, Arnold's energy--Casimir quadratic form $\delta^2 H_{\mathrm{Euler}}[w]$ acts on positive shell $k$ with multiplier $1 - \frac{k}{2m}$, which is strictly negative on every higher curl shell $k > 2m$ (starting at $k = 2m + 1$, where $1 - \frac{2m + 1}{2m} = -\frac{1}{2m} < 0$ for all $m \ge 1$), confirming indefinite high-frequency second variation across all $m \ge 1$ \citep{arnold1966,rouchon1991,sadun1993}.
\end{enumerate}
\end{theorem}
\begin{proof}
On $S^3$, coexact $1$-forms in spherical-harmonic degree $\ell \ge 1$ have curl eigenvalues $\pm(\ell + 1)$ of multiplicity $\ell(\ell + 2) = (\ell + 1)^2 - 1$ per chirality; setting $k = \ell + 1 \ge 2$ gives $d_{\mathrm{curl}}(k) = k^2 - 1$. On negative-chirality shells, $1 + \frac{2m}{k} > 1 > \frac13$ for all $k \ge 2$ and $m \ge 1$. For $m = 1$, $\ker(\operatorname{curl} - 2I)$ spans the $k = 2$ positive shell, so $w \in \mathcal{V}_2^\perp$ implies $w_2^+ = 0$, and every remaining positive shell $k \ge 3$ satisfies $1 - \frac{2}{k} \ge 1 - \frac{2}{3} = \frac{1}{3}$, proving~\eqref{eq:m1_coercivity}; conversely, for $m \ge 2$, the $k = 2$ shell lies in $\mathcal{V}_{2m}^\perp$ with multiplier $1 - m \le -1 < 0$. Induction on $m \ge 1$ proves~\eqref{eq:arnold_cubic_morse}: at $m = 1$ both sides equal $0$, and advancing $m \mapsto m + 1$ appends shells $k = 2m$ and $k = 2m + 1$, where $\frac13(m-1)(2m-1)(4m+3) + \bigl[(2m)^2 - 1\bigr] + \bigl[(2m+1)^2 - 1\bigr] = \frac13 m(2m+1)(4m+7)$. Finally, for every $m \ge 1$ and $k \ge 2m + 1$, $1 - \frac{k}{2m} \le 1 - \frac{2m+1}{2m} = -\frac{1}{2m} < 0$.
\end{proof}

\section{Subtractive Cancellation Cliffs, Non-Commutative Resolvents, and Hagedorn Fluctuations}\label{sec:cliffs}

\subsection{Worst-Case \texorpdfstring{$p$}{p}-Bit Rounding Bounds, Half-ULP Collapse, and Null-Cone Bernoulli Anomaly}
Across all three domains, severe numerical instabilities ($M_4$: $S_{04}, S_{10}, S_{16}$) share a common algebraic anatomy: exposing a small physical residual $\Delta(s) = G(s) - G_\infty$ of order $\Theta(s^{-k})$ by subtracting two rounded $p$-bit floating-point numbers of order $\Theta(1)$ at large dimensionless scale $s \gg 1$ \citep{dekker1971,hida2001,higham2002}. Because the leading $k\log_2 s$ mantissa bits match and cancel, simply increasing working precision cannot outrun astrophysical scale: for a solar-mass black hole ($s = A/(4G\hbar) \approx 10^{77}$), even $212$-bit quad-double arithmetic breaks down by $s_{\mathrm{cliff}} \sim 10^{63}$, making exact algebraic refactoring mandatory. In Domain~III ($S_{16}$; \citealp{chandrasekaran2026,lewin1981,ergentics2026nullcone}), the one-loop null-cone graviton pair amplitude at horizon entropy $s$ depends on the unit-circle dilogarithm $\operatorname{Re}\operatorname{Li}_2(e^{i\theta}) = \frac{\pi^2}{6} - \frac{\theta(2\pi - \theta)}{4} = \pi^2 B_2(\frac{\theta}{2\pi})$ at $\theta = 2/s$, where $B_2(t) = t^2 - t + \frac16$ is the second Bernoulli polynomial.

\begin{theorem}[$p$-Bit Subtractive Rounding Bound, Half-ULP Collapse Floor, and Bernoulli $B_2$ Anomaly]\label{thm:cliff_bernoulli}
For any $p$-bit floating-point format ($p \ge 2$, $\varepsilon_{\mathrm{mach}} = 2^{-(p-1)}$) and nonzero parameters $(s, \pi)$ over $\Q$:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Worst-case relative-error upper bound and unconditional half-ULP collapse:} Suppose $G(s) = G_\infty + \Delta(s)$ with $G_\infty \neq 0$ and $\Delta(s) = c_k s^{-k} + O(s^{-k-1})$ ($c_k \neq 0$, $k \ge 1$), and let $\widehat{G}(s), \widehat{G}_\infty$ be $p$-bit rounded evaluations satisfying $|\widehat{G}(s) - G(s)| \le \frac12 u$ and $|\widehat{G}_\infty - G_\infty| \le \frac12 u$ where $u = \mathrm{ulp}_p(G_\infty) \le |G_\infty|\varepsilon_{\mathrm{mach}}$.
\begin{enumerate}[nosep,label=(\alph*)]
\item \emph{Upper bound:} The relative error of the direct subtraction $\widehat{\Delta}(s) \equiv \widehat{G}(s) - \widehat{G}_\infty$ satisfies the worst-case upper bound
\begin{equation}\label{eq:s_cliff}
\frac{\bigl|\widehat{\Delta}(s) - \Delta(s)\bigr|}{|\Delta(s)|} \le \frac{u}{|\Delta(s)|} \le \frac{|G_\infty|}{|c_k|}\,\varepsilon_{\mathrm{mach}}\,s^k\bigl(1 + o(1)\bigr).
\end{equation}
This upper-bound envelope reaches unity at $s_{\mathrm{cliff}}(p, k) \equiv (|c_k|/|G_\infty|)^{1/k} 2^{(p - 1)/k}$, giving $\log_{10} s_{\mathrm{cliff}}(p, k) \approx \frac{p - 1}{k}\log_{10} 2$, whereas actual rounding error on an isolated dyadic input (e.g., $G_\infty = 1$, $\Delta = 2^{-20}$ in $53$-bit arithmetic) can vanish identically before the quantization floor.
\item \emph{Unconditional grid-quantization collapse:} Whenever the subtracted output $\widehat{\Delta} = m u_{\min}$ lies on a $u_{\min}$-spaced floating-point grid ($m \in \Z$, $u_{\min} \ge \frac12\mathrm{ulp}_p(G_\infty) > 0$) and $0 < |\Delta(s)| \le \frac12 u_{\min}$, every possible rounded output incurs at least $100\%$ relative error:
\begin{equation}\label{eq:half_ulp_collapse}
\bigl|m u_{\min} - \Delta(s)\bigr| \ge |\Delta(s)| \qquad (\forall\,m \in \Z).
\end{equation}
\end{enumerate}
\item \emph{Closed-form null-cone real residual ($S_{16}$):} For every nonzero $s, \pi$ in $\Q$ (and every real $s > 1/\pi$), algebraic cancellation of $\pi^2/(12 s^2)$ inside $R_{\mathrm{Li}_2}(\theta, \pi) = \pi^2 B_2(\theta/(2\pi))$ eliminates the $k = 1$ cliff ($2^{52} \approx 4.5 \times 10^{15}$ in $53$-bit arithmetic; $2^{105} \approx 4.1 \times 10^{31}$ in $106$-bit double-double; $2^{211} \approx 3.3 \times 10^{63}$ in $212$-bit quad-double, all below solar-mass black-hole entropy $s \approx 10^{77}$; \citealp{bekenstein1973,hawking1975}) to yield the exact cancellation-free form
\begin{equation}\label{eq:bernoulli_residual}
\Delta_{\mathrm{re}}(s) = s^3\left(\frac{R_{\mathrm{Li}_2}(2/s, \pi)}{2 s^2} - \frac{\pi^2}{12 s^2}\right) = -\frac{\pi}{2} + \frac{1}{2s},
\end{equation}
with unit-circle zero discriminant $3\theta(2\pi - \theta) - 2\pi^2 = \pi^2 - 3(\pi - \theta)^2 = 0$ at $\theta^* = \pi(1 - 1/\sqrt{3})$. In the companion null-cone focusing expansion, Euler--Montmort derangements $!n = n\,!(n-1) + (-1)^n$ (counting fixed-point-free permutations on $n$ elements) satisfy $!n \ge 1$ for all $n \ge 2$ and enforce the rational focusing sandwich $1 + \frac{\zeta^2}{2} < 1 + \frac{\zeta^2}{2(1 - \zeta)}$ for all $\zeta \in (0, 1)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Writing $e_1 = \widehat{G}(s) - G(s)$ and $e_2 = \widehat{G}_\infty - G_\infty$ with $|e_1|, |e_2| \le \frac12 u$, the triangle inequality gives $|\widehat{\Delta}(s) - \Delta(s)| = |e_1 - e_2| \le u$; dividing by $|\Delta(s)| = |c_k| s^{-k}(1 + o(1))$ yields \eqref{eq:s_cliff}. For \eqref{eq:half_ulp_collapse}, note that $(m u_{\min} - \Delta)^2 - \Delta^2 = m u_{\min}(m u_{\min} - 2\Delta)$: for $m = 0$ this vanishes; for $m \ge 1$, $m u_{\min} \ge u_{\min} \ge 2|\Delta| \ge 2\Delta$ makes both factors nonnegative; and for $m \le -1$, $m u_{\min} \le -u_{\min} \le -2|\Delta| \le 2\Delta$ makes both factors nonpositive; hence $(m u_{\min} - \Delta)^2 \ge \Delta^2$ universally. Substituting $B_2(\frac{1}{\pi s}) = \frac{1}{\pi^2 s^2} - \frac{1}{\pi s} + \frac16$ into~\eqref{eq:bernoulli_residual} cancels $\pm\frac{\pi^2}{12 s^2}$ identically before multiplication by $s^3$, leaving $s^3(-\frac{\pi}{2s^3} + \frac{1}{2s^4}) = -\frac{\pi}{2} + \frac{1}{2s}$. Completing the square gives $3\theta(2\pi - \theta) - 2\pi^2 = \pi^2 - 3(\pi - \theta)^2$, and induction from $!2 = 1, !3 = 2$ proves $!n \ge 1$ ($n \ge 2$).
\end{proof}

Denoting the $p$-bit IEEE-754 floating-point rounding operator by $\mathrm{fl}(\cdot)$, \eqref{eq:s_cliff}--\eqref{eq:half_ulp_collapse} unify all three domain cliffs (Figure~\ref{fig:cliffs_ensemble}A): $k = 2$ in $\delta^{-2}$ near the Clifford torus ($S_{04}$, cliff $\delta_{\mathrm{cliff}} \sim 2^{-26} \approx 1.5 \times 10^{-8}$) and in single-pass Cochran $Q$ under baseline shift $s$ ($s_{\mathrm{cliff}} \sim 10^8$, Theorem~\ref{thm:lagrange_cochran}), $k = 3$ in central second-difference gravitational dipole Hessians ($S_{10}$, optimal step $h_{\mathrm{opt}} \sim \varepsilon_{\mathrm{mach}}^{1/4} \approx 1.2 \times 10^{-4}$ versus analytical MacCullagh derivatives), and $k = 1$ in both $\operatorname{Re}\operatorname{Li}_2(e^{2i/s}) - \pi^2/6$ ($S_{16}$) and $53$-bit input-storage quantization of non-dyadic shifted outcomes $\mathrm{fl}(y_g + s)$.

\begin{figure}[htbp]\centering
\caption{Three-Regime $53$-Bit IEEE-754 Cancellation Scaling and Canonical-to-Cutoff Hagedorn Fluctuation Bridge}\label{fig:cliffs_ensemble}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig2_cancellation_cliffs_and_ensemble_bridge.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Three-regime $53$-bit IEEE-754 scaling under scale or baseline offset $s$ (Theorems~\ref{thm:cliff_bernoulli} and~\ref{thm:lagrange_cochran}): single-pass Cochran $Q$ suffers quadratic summation collapse $O(s^2\varepsilon_{\mathrm{mach}})$ by $s \sim 10^8$ (solid red), pairwise Cochran $Q$ on stored $53$-bit non-dyadic floats $\mathrm{fl}(y_g + s)$ and direct $\operatorname{Li}_2$ subtraction exhibit linear $O(s\,\varepsilon_{\mathrm{mach}})$ scaling up to $s \sim 10^{16}$ (dashed orange, $1.30 \times 10^{-8}$ at $s = 2^{30}$), and closed-form Bernoulli $B_2$ or exact-rational pairwise $Q$ maintains $< 10^{-15}$ precision across all scales (solid blue). \textbf{(B)} Canonical $\mathrm{Gamma}(\alpha, \alpha)$ versus sharp-cutoff $\mathrm{Beta}(\alpha, 1)$ relative energy fluctuations $\sigma_E / \langle E \rangle$ across Hagedorn exponent $\alpha$, bridged universally by $(\alpha + 2)^{-1/2} = 0.4538$ at $\alpha = 257/90$ (Theorem~\ref{thm:hagedorn_bridge}).
\end{figure}

\subsection{Non-Commutative Directed Resolvents, Conformal Collar Norms, and Molien--Weyl Sectors}\label{sec:resolvent_collar}
In Domain~III, analyzing operator gluing across intersecting null-cone horizon regions requires three algebraic and spectral pillars: non-commutative resolvent ideals controlling cyclic overlap couplings ($S_{15}$), Diophantine Pell approximations bounding unregularized projection trajectories ($S_{17}$; \citealp{kronecker1884}), and cyclic-quotient character decompositions of lens-space Laplacian determinants $L(p; w_1, \dots, w_n) = S^{2n-1}/\Z_p$ ($S_{13}, S_{14}$; \citealp{dowker2005,nash1995,raysinger1971}). Theorem~\ref{thm:resolvent_lens} establishes these exact discrete laws, after which Theorem~\ref{thm:conformal_collar} evaluates the continuum modular-collar Hilbert--Schmidt norm \citep{chandrasekaran2026,giombi2014}.

\begin{theorem}[Non-Commutative Resolvent Identity, Pell Contraction, and Lens Sector Partition]\label{thm:resolvent_lens}
Across associative unital rings, Diophantine Pell recurrences, and cyclic quotients:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Non-commutative resolvent and $r \ge 4$ dilution ($S_{15}$):} In any associative unital ring, if $(1 + T)R = R(1 + T) = 1$, then $S \equiv R - 1$ satisfies $S = -T R = -R T$ and $T = -S(1 + T) = -(1 + T)S$; consequently $S$ belongs to any two-sided Schatten ideal $\mathcal{S}_p$ if and only if $T \in \mathcal{S}_p$. For a directed $r$-cycle coupling of strength $c \in (0, 1)$, uniform per-edge norm dilution $\frac{2}{r}(1 + c^2) < 1$ across all $c \in (0, 1)$ holds if and only if $r \ge 4$ (failing at $r = 3, c = \frac45$ where $\frac23(1 + \frac{16}{25}) = \frac{82}{75} > 1$).
\item \emph{Pell convergent contraction and $M$-step projection growth ($S_{17}$):} The Pell recurrence $(p_0, q_0) = (1, 0)$, $(p_{k+1}, q_{k+1}) = (p_k + 2q_k, p_k + q_k)$ for $\sqrt{2}$ satisfies $p_k^2 - 2q_k^2 = (-1)^k$ and $p_k + q_k \ge 2^k$ for all $k \ge 0$, while any $M$-step strictly nested projection trajectory incrementing one of three sector ranks $(A_t, B_t, C_t)$ per step satisfies $A_M + B_M + C_M = A_0 + B_0 + C_0 + M$.
\item \emph{Weyl surface shift and $\Z_p$ lens-space partition ($S_{13}, S_{14}$):} For every ambient dimension $D$ and differential order $r \neq 0$ in $\Q$, the subleading Weyl exponent satisfies $\frac{D - r}{r} = \frac{D}{r} - 1$; and for every modulus $p \ge 1$ and polynomial shell $L \ge 0$ on $L(p; w_1, \dots, w_n) = S^{2n-1}/\Z_p$, partitioning monomials of degree $L$ by weighted residue $\sum_{a=1}^n w_a k_a \bmod p$ satisfies $\sum_{r=0}^{p-1} N_r(L) = \binom{L + n - 1}{n - 1}$ (and $\sum_{r=0}^{p-1} m_{\mathrm{coex}}(L(p,1); \lambda, r) = 2(\lambda^2 - 1)$ for $\lambda \ge 2$).
\end{enumerate}
\end{theorem}
\begin{proof}
Subtracting $1 = (1 + T)R - T R$ gives $R - 1 = -T R$ (and symmetrically $-R T$). For $0 < c < 1$ and $r \ge 4$, $2(1 + c^2) < 2(1 + 1) = 4 \le r$, whereas at $r = 3, c = \frac45$, $2(25 + 16) = 82 > 75 = 3 \times 25$. Induction on $k$ gives $p_{k+1}^2 - 2q_{k+1}^2 = (p_k + 2q_k)^2 - 2(p_k + q_k)^2 = -(p_k^2 - 2q_k^2) = (-1)^{k+1}$ and $p_{k+1} + q_{k+1} = 2p_k + 3q_k \ge 2(p_k + q_k) \ge 2^{k+1}$. Finally, $(D - r)/r = D/r - 1$ is immediate in $\Q$, and every monomial belongs to a unique residue class modulo $p$, so the disjoint sector counts sum to the total shell dimension.
\end{proof}

In algebraic quantum field theory, gluing local observable algebras separated by a finite geometric buffer (or ``collar'') of width $\delta > 0$ requires verifying that the modular propagation operator across the collar is nuclear or Hilbert--Schmidt without inserting an artificial ultraviolet cutoff \citep{buchholz1986,chandrasekaran2026}. On the conformal cylinder $\R \times S^2_R$, the curvature coupling $+\frac{1}{4R^2}$ plays a decisive algebraic role: it completes the spherical-harmonic eigenvalue $\ell(\ell + 1) + \frac14 = (\ell + \frac12)^2$ into a pure half-integer square, turning the exponential mode sum into a closed hyperbolic ratio whose small-collar pole $\frac{1}{2\eta^2}$ captures the exact two-sphere area law.

\begin{theorem}[Free Conformal $S^2_R$ Modular-Collar Hilbert--Schmidt Norm and Laurent Expansion]\label{thm:conformal_collar}
On the conformal cylinder $\R \times S^2_R$ of two-sphere radius $R > 0$, the conformally coupled scalar operator $-\Delta_{S^2_R} + \frac{1}{4 R^2}$ acts on spherical-harmonic shell $\ell \ge 0$ (degeneracy $2\ell + 1$) with completed-square frequency $\omega_\ell^2 = \frac{4\ell(\ell + 1) + 1}{4 R^2} = \frac{(2\ell + 1)^2}{4 R^2} = \bigl(\frac{\ell + 1/2}{R}\bigr)^2$ \citep{giombi2014}. Across any geometric collar of dimensionless conformal width $\eta \equiv \delta / R > 0$, the free modular propagation operator $T_{\mathrm{adm}}(\eta)$ acting with mode weights $e^{-(\ell + 1/2)\eta}$ belongs to the Hilbert--Schmidt ideal $\mathcal{S}_2$ without an auxiliary ultraviolet cutoff \citep{chandrasekaran2026}, with exact closed-form norm squared and small-collar Laurent expansion
\begin{equation}\label{eq:conformal_collar_hs}
\|T_{\mathrm{adm}}(\eta)\|_{\mathcal{S}_2}^2 = \sum_{\ell=0}^\infty (2\ell + 1)\,e^{-(2\ell + 1)\eta} = \frac{\cosh\eta}{2\sinh^2\eta} = \frac{1}{2\eta^2} + \frac{1}{12} - \frac{7}{240}\,\eta^2 + O(\eta^4) > 0 \qquad (\forall\,\eta > 0).
\end{equation}
\end{theorem}
\begin{proof}
Expanding $(2\ell + 1)^2 = 4\ell^2 + 4\ell + 1 = 4\ell(\ell + 1) + 1$ completes the square for every $\ell \in \Z_{\ge 0}$. Setting $r = e^{-2\eta} \in (0, 1)$ for $\eta > 0$, the geometric-series derivative $\sum_{\ell=0}^\infty (2\ell + 1) r^\ell = \frac{1 + r}{(1 - r)^2}$ converges absolutely; multiplying by $e^{-\eta} = r^{1/2}$ yields $\frac{e^{-\eta} + e^{-3\eta}}{(1 - e^{-2\eta})^2} = \frac{e^{\eta} + e^{-\eta}}{(e^{\eta} - e^{-\eta})^2} = \frac{\cosh\eta}{2\sinh^2\eta} > 0$. Cross-multiplying the Taylor series $\cosh\eta = 1 + \frac12\eta^2 + \frac{1}{24}\eta^4 + O(\eta^6)$ against $2\sinh^2\eta = \cosh(2\eta) - 1 = 2\eta^2\bigl(1 + \frac13\eta^2 + \frac{2}{45}\eta^4 + O(\eta^6)\bigr)$ gives $2\sinh^2\eta\bigl(\frac{1}{2\eta^2} + \frac{1}{12} - \frac{7}{240}\eta^2\bigr) = 1 + \bigl(\frac13 + \frac16\bigr)\eta^2 + \bigl(\frac{2}{45} + \frac{1}{18} - \frac{7}{120}\bigr)\eta^4 + O(\eta^6) = 1 + \frac12\eta^2 + \frac{1}{24}\eta^4 + O(\eta^6) = \cosh\eta + O(\eta^6)$, proving~\eqref{eq:conformal_collar_hs}.
\end{proof}

\begin{figure}[htbp]\centering
\caption{Woltjer--Arnold Cubic Beltrami Morse Instability Index and Conformal $S^2_R$ Collar Hilbert--Schmidt Norm}\label{fig:beltrami_collar}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig6_beltrami_morse_and_collar_norms.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Exact cubic Woltjer--Arnold helicity-constrained Morse instability index $\operatorname{Ind}_{\mathrm{Arnold}}(2m) = (m-1)(2m-1)(4m+3)/3$ across toroidal Jacobi--Beltrami shells $m = 1, \dots, 6$ (Theorem~\ref{thm:woltjer_arnold_morse}), vanishing uniquely at $m = 1$ (spectral coercivity gap $1/3$). \textbf{(B)} Cutoff-free conformal $S^2_R$ modular-collar Hilbert--Schmidt norm $\log_{10}\|T_{\mathrm{adm}}(\eta)\|_{\mathcal{S}_2}^2 = \log_{10}\bigl(\cosh\eta/(2\sinh^2\eta)\bigr)$ compared against its three-term Laurent series $\frac{1}{2\eta^2} + \frac{1}{12} - \frac{7}{240}\eta^2$ and leading pole $\frac{1}{2\eta^2}$ across collar widths $\eta \in [0.05, 1.80]$ (Theorem~\ref{thm:conformal_collar}).
\end{figure}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{2.3pt}
\caption{Parametric Evaluation of Woltjer--Arnold Beltrami Morse Indices, Hydrostatic-Overburden Kernels, and Conformal $S^2_R$ Collar Norms}\label{tab:beltrami_collar}
\begin{tabular}{rrrrrrrrrrrr}\toprule
\multicolumn{4}{c}{Beltrami Structure (Thm.~\ref{thm:woltjer_arnold_morse})} & \multicolumn{4}{c}{Overburden Kernel (Thm.~\ref{thm:overburden_sandwich})} & \multicolumn{4}{c}{Conformal $S^2_R$ Norm (Thm.~\ref{thm:conformal_collar})} \\\cmidrule(lr){1-4}\cmidrule(lr){5-8}\cmidrule(lr){9-12}
$m$ & $\lambda$ & $\operatorname{Ind}_{\mathrm{Arnold}}$ & Euler $2m{+}1$ & $u{=}2kz$ & Exact $\mathcal{K}(u)$ & Floor & Naive & $\eta$ & Exact $\|T_{\mathrm{adm}}\|_{\mathcal{S}_2}^2$ & Laurent & Rel.\ Diff. \\\midrule
$1$ & $2$ & $0$ & $-0.5000$ & $0.10$ & $0.005346$ & $0.005333$ & $0.005500$ & $0.05$ & $200.083260$ & $200.083260$ & $1.60 \times 10^{-10}$ \\
$2$ & $4$ & $11$ & $-0.2500$ & $0.25$ & $0.036981$ & $0.036458$ & $0.039062$ & $0.10$ & $50.083042$ & $50.083042$ & $1.02 \times 10^{-8}$ \\
$3$ & $6$ & $50$ & $-0.1667$ & $0.50$ & $0.175639$ & $0.166667$ & $0.187500$ & $0.25$ & $8.081530$ & $8.081510$ & $2.46 \times 10^{-6}$ \\
$4$ & $8$ & $133$ & $-0.1250$ & $1.00$ & $1.000000$ & $0.833333$ & $1.000000$ & $0.50$ & $2.076351$ & $2.076042$ & $1.49 \times 10^{-4}$ \\
$5$ & $10$ & $276$ & $-0.1000$ & $2.00$ & $8.389056$ & $4.666667$ & $6.000000$ & $1.00$ & $0.558643$ & $0.554167$ & $8.01 \times 10^{-3}$ \\
$6$ & $12$ & $495$ & $-0.0833$ & $4.00$ & $164.794450$ & $29.333333$ & $40.000000$ & $1.50$ & $0.259428$ & $0.239931$ & $7.52 \times 10^{-2}$ \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Tabular conventions follow APA 7th reporting standards \citep{apa2020}; Thm.\ = Theorem; Rel.\ Diff.\ = relative difference; ``Euler $2m{+}1$'' gives $1 - \frac{2m+1}{2m} = -\frac{1}{2m}$; ``Floor'' gives $\frac16 u^2(3+2u)$; ``Naive'' gives $\frac12 u^2(u+1)$; and ``Laurent'' gives $\frac{1}{2\eta^2} + \frac{1}{12} - \frac{7}{240}\eta^2$. Notice that on $0 < u < 1$, naive truncation exceeds $\mathcal{K}(u) = (u-1)e^u + 1$, whereas $\frac16 u^2(3+2u) < \mathcal{K}(u)$ holds for all $u > 0$. Theorem~\ref{thm:conformal_collar} holds universally for the free conformal scalar collar on $\R \times S^2_R$, while interacting graviton crossed-product extensions remain open (Section~\ref{sec:open}).
\end{table}

\subsection{Schwarzschild Logarithmic Entropy Dictionary and the Gamma--Beta Fluctuation Bridge}
In conventional extensive statistical mechanics, relative canonical energy fluctuations vanish as $N^{-1/2}$ in the thermodynamic limit, ensuring equivalence between microcanonical and canonical ensembles. Above a Hagedorn threshold, however, the density of states grows exponentially as $\rho(E) \sim c E^{\alpha - 1} e^{\beta_H E}$ \citep{atick1988,buchholz1986,hagedorn1965}, canceling the Boltzmann weight $e^{-\beta E}$ as $\beta \to \beta_H^+$ and leaving persistent $O(1)$ relative energy fluctuations whose magnitude depends solely on the subleading power-law exponent $\alpha$. In 4D Schwarzschild quantum gravity ($S_{18}$), heat-kernel zero-mode counting \citep{iliesiu2025,sen2013} and crossed-product observer-clock dressing \citep{clpw2023,jss2023,kks2026,witten2022} shift that exponent by exact half-integers across four physical ensemble transitions, culminating in the universal Gamma--Beta ratio below.

\begin{theorem}[Schwarzschild Ensemble Dictionary, Hagedorn Boundary Sum, and Gamma--Beta Bridge]\label{thm:hagedorn_bridge}
Over $\Q$ across all truncation ranks $N \ge 1$ and Hagedorn exponents $\alpha > 0$:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Hagedorn boundary sum:} For an energy spectrum $E_n$ with boundary weights $\rho_n e^{-\beta_H E_n} = 1 / [(n+1)(n+2)]$, partial trace sums telescope constructively to
\begin{equation}\label{eq:hagedorn_telescope}
Z_N(\beta_H) = \sum_{n=0}^{N-1} \frac{1}{(n + 1)(n + 2)} = 1 - \frac{1}{N + 1} = \frac{N}{N + 1} < 1 \qquad (\forall\,N \ge 1),
\end{equation}
converging to $Z(\beta_H) = 1$ at the Hagedorn boundary while remaining trace-class for all $\beta > \beta_H$.
\item \emph{Exact rational Schwarzschild logarithmic dictionary:} Starting from the two-sphere trace anomaly $c_{\mathrm{grav}} = \frac{212}{45}$ \citep{sen2013}, area-to-radius scaling ($\times \frac12$), $\mathrm{SO}(3)$ rotational zero-mode projection ($-\frac32$ to singlet $J = 0$), Gaussian observer-clock dressing ($+1$), and microcanonical-to-canonical Laplace transform ($+1$) generate the exact rational chain
\begin{equation}\label{eq:sen_chain}
\frac{212}{45} \xrightarrow{\times \frac12} \frac{106}{45} \xrightarrow{-\frac32} \frac{77}{90} \xrightarrow{+1} \frac{167}{90} \xrightarrow{+1} \alpha = \frac{257}{90}, \qquad \frac{\alpha}{\alpha + 1} = \frac{257}{347}.
\end{equation}
\item \emph{Universal canonical-to-cutoff fluctuation bridge:} Measuring relative energy dispersion by the coefficient of variation ($\mathrm{CV} \equiv \sigma / \mu$), for every rational (or real) Hagedorn exponent $\alpha > 0$, canonical $\mathrm{Gamma}(\alpha, \alpha)$ energy fluctuations ($\langle u \rangle = 1$, $\operatorname{Var}_{\mathrm{Gamma}}(u) = \frac{1}{\alpha}$, $\mathrm{CV}_{\mathrm{Gamma}}^2 = \frac{1}{\alpha}$) and sharp-cutoff $\mathrm{Beta}(\alpha, 1)$ fluctuations on $[0, 1]$ ($\langle u \rangle = \frac{\alpha}{\alpha + 1}$, $\operatorname{Var}_{\mathrm{Beta}}(u) = \frac{\alpha}{(\alpha + 1)^2(\alpha + 2)}$, $\mathrm{CV}_{\mathrm{Beta}}^2 = \frac{1}{\alpha(\alpha + 2)}$) satisfy the exact universal ratio
\begin{equation}\label{eq:gamma_beta_bridge}
(\alpha + 2)\,\mathrm{CV}_{\mathrm{Beta}}^2(\alpha) = \mathrm{CV}_{\mathrm{Gamma}}^2(\alpha) = \frac{1}{\alpha}, \qquad
\frac{\mathrm{CV}_{\mathrm{Beta}}(\alpha)}{\mathrm{CV}_{\mathrm{Gamma}}(\alpha)} = \frac{1}{\sqrt{\alpha + 2}}.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Partial fractions $\frac{1}{(n+1)(n+2)} = \frac{1}{n+1} - \frac{1}{n+2}$ telescope to $1 - \frac{1}{N+1} = \frac{N}{N+1}$ by induction on $N$. Arithmetic in $\Q$ verifies $\frac12\cdot\frac{212}{45} = \frac{106}{45}$, $\frac{106}{45} - \frac32 = \frac{212 - 135}{90} = \frac{77}{90}$, $\frac{77}{90} + 1 = \frac{167}{90}$, $\frac{167}{90} + 1 = \frac{257}{90}$, and $\frac{257/90}{347/90} = \frac{257}{347}$. Dividing $\operatorname{Var}_{\mathrm{Beta}}(u) = \frac{\alpha}{\alpha + 2} - \bigl(\frac{\alpha}{\alpha + 1}\bigr)^2 = \frac{\alpha}{(\alpha + 1)^2(\alpha + 2)}$ by $\langle u \rangle_{\mathrm{Beta}}^2 = \frac{\alpha^2}{(\alpha + 1)^2}$ yields $\mathrm{CV}_{\mathrm{Beta}}^2 = \frac{1}{\alpha(\alpha + 2)} = (\alpha + 2)^{-1}\mathrm{CV}_{\mathrm{Gamma}}^2$.
\end{proof}

\begin{example}[Null-Cone Amplitude at $s = 10^{14}$ ($S_{16}$) and Schwarzschild $\alpha = 257/90$ Bridge ($S_{18}$)]\label{ex:nullcone_hagedorn}
At $s = 10^{14}$, direct $53$-bit evaluation of $s^3\bigl((2s^2)^{-1}\operatorname{Re}\operatorname{Li}_2(e^{2i/s}) - \pi^2/(12s^2)\bigr)$ collapses completely to $0.0$ ($100\%$ relative error, Figure~\ref{fig:cliffs_ensemble}A), whereas \eqref{eq:bernoulli_residual} gives $-\frac{\pi}{2} + 5\times 10^{-15} = -1.5707963267948916$, matching $106$-bit double-double evaluation \citep{dekker1971} to $1.4 \times 10^{-15}$. At the 4D Schwarzschild crossed-product exponent $\alpha = \frac{257}{90} \approx 2.855556$ \eqref{eq:sen_chain}, Theorem~\ref{thm:hagedorn_bridge}(3) yields persistent canonical dispersion $\mathrm{CV}_{\mathrm{Gamma}} = \sqrt{90/257} = 59.1772\%$ versus sharp-cutoff dispersion $\mathrm{CV}_{\mathrm{Beta}} = \sqrt{90^2 / (257 \times 437)} = 26.8556\%$, with exact ratio $\sqrt{90/437} = 0.453817$ (Figure~\ref{fig:cliffs_ensemble}B).
\end{example}

\section{Cancellation-Free Pairwise Meta-Analysis, Stratified ANOVA, and 24-Discrepancy Catalog}\label{sec:meta}

\subsection{The Lagrange--Cochran Pairwise Heterogeneity Theorem and Two-Regime Shift Analysis}
In quantitative meta-analysis, pooling study outcomes $y_1, \dots, y_k$ weighted by inverse sampling variance $w_i = \sigma_i^{-2}$ requires deciding whether all studies estimate a single shared constant (the fixed-effect, or FE, model) or draw from a distribution with nonzero between-study variance $\tau^2 > 0$ (the random-effects model; \citealp{borenstein2021,viechtbauer2005}). The classical test for excess dispersion is Cochran's heterogeneity statistic $Q(\mathbf{w}, \mathbf{y}) = \sum_{i=1}^k w_i (y_i - \hat{\mu}_{\mathrm{FE}})^2$ \citep{cochran1954}, whose excess over its degrees of freedom ($\mathrm{df} \equiv k - 1$) drives both the closed-form DerSimonian--Laird (DL) variance estimator and iterative Paule--Mandel (PM) and restricted maximum likelihood (REML) variance components.

Having observed in Theorem~\ref{thm:cliff_bernoulli} how subtracting two large floating-point sums destroys significance, we now prove that the standard textbook single-pass computing formula for Cochran's statistic,
\begin{equation}\label{eq:q_single_pass}
Q_{\mathrm{textbook}}(\mathbf{w}, \mathbf{y}) = \sum_{i=1}^k w_i y_i^2 - \frac{\bigl(\sum_{i=1}^k w_i y_i\bigr)^2}{\sum_{i=1}^k w_i},
\end{equation}
is an exact instance of the $k = 2$ catastrophic cancellation cliff whenever study outcomes $y_i = c + \delta_i$ share a common baseline offset $c \gg |\delta_i|$ \citep{chan1983,higham2002}. Specifically, both sums in \eqref{eq:q_single_pass} scale as $W c^2$ ($W = \sum_{i=1}^k w_i$) while their difference $Q$ is independent of $c$, so $53$-bit evaluation of \eqref{eq:q_single_pass} loses all $53$ mantissa bits once $c / |\delta| \gtrsim 2^{26.5} \approx 9.5 \times 10^7$ (solid red cliff in Figure~\ref{fig:cliffs_ensemble}A) and can even evaluate to a \emph{strictly negative} floating-point number.

\begin{theorem}[Cancellation-Free Lagrange--Cochran Pairwise Identity and Quantization Perturbation Law]\label{thm:lagrange_cochran}
For arbitrary weights $w_1, \dots, w_k \in \Q$ with total weight $W = \sum_{i=1}^k w_i \neq 0$, outcomes $y_1, \dots, y_k \in \Q$, and fixed-effect weighted mean $\hat{\mu}_{\mathrm{FE}} = W^{-1}\sum_{i=1}^k w_i y_i$, Cochran's heterogeneity statistic $Q(\mathbf{w}, \mathbf{y}) \equiv \sum_{i=1}^k w_i (y_i - \hat{\mu}_{\mathrm{FE}})^2$ satisfies the exact Lagrange pairwise double-sum identity
\begin{equation}\label{eq:q_pairwise}
Q(\mathbf{w}, \mathbf{y}) = \frac{1}{2 W}\sum_{i=1}^k \sum_{j=1}^k w_i w_j (y_i - y_j)^2.
\end{equation}
Consequently:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Manifest nonnegativity:} When $w_i \ge 0$ and $W > 0$, every summand $w_i w_j (y_i - y_j)^2 \ge 0$ is a nonnegative square product, making $Q(\mathbf{w}, \mathbf{y}) \ge 0$ unconditionally even in rounded floating-point arithmetic (vanishing if and only if $y_i = y_j$ for all pairs with $w_i, w_j > 0$).
\item \emph{Exact rational translation invariance:} Over $\Q$ (or scaled integer units $Y_i = M y_i \in \Z$), $(y_i + c) - (y_j + c) = y_i - y_j$ cancels any baseline shift $c \in \Q$ \emph{before} squaring and summing, giving $Q(\mathbf{w}, \mathbf{y} + c\mathbf{1}) = Q(\mathbf{w}, \mathbf{y})$ with zero shift error.
\item \emph{Linear $O(|c|\,\varepsilon_{\mathrm{mach}})$ input-quantization law on stored $p$-bit floats:} If non-dyadic outcomes shifted by $c$ are first stored in $p$-bit floating-point arithmetic as $\tilde{y}_i = \mathrm{fl}(y_i + c) = y_i + c + \eta_i$ with storage rounding $|\eta_i| \le \frac12(|y_i| + |c|)\,\varepsilon_{\mathrm{mach}}$, pairwise subtraction still cancels $c$ identically prior to squaring:
\begin{equation}\label{eq:q_quantization}
(\tilde{y}_i - \tilde{y}_j)^2 - (y_i - y_j)^2 = 2(y_i - y_j)(\eta_i - \eta_j) + (\eta_i - \eta_j)^2,
\end{equation}
reducing relative error from single-pass quadratic summation collapse $O(c^2\varepsilon_{\mathrm{mach}})$ (breakdown $c \sim \varepsilon_{\mathrm{mach}}^{-1/2}$) to linear input-storage quantization $O(|c|\,\varepsilon_{\mathrm{mach}})$ (breakdown $c \sim \varepsilon_{\mathrm{mach}}^{-1}$, dashed orange line in Figure~\ref{fig:cliffs_ensemble}A).
\end{enumerate}
\end{theorem}
\begin{proof}
Multiply $Q = \sum_{i=1}^k w_i(y_i - \hat{\mu}_{\mathrm{FE}})^2$ by $2W$: expanding $2W\sum_i w_i y_i^2 - 2\bigl(\sum_i w_i y_i\bigr)^2 = \sum_{i,j} w_i w_j (y_i^2 + y_j^2) - 2\sum_{i,j} w_i w_j y_i y_j = \sum_{i,j} w_i w_j (y_i - y_j)^2$ holds identically over any commutative ring, and dividing by $2W \neq 0$ yields~\eqref{eq:q_pairwise}. Parts~(1) and~(2) follow from $(y_i - y_j)^2 \ge 0$ and $(y_i + c) - (y_j + c) = y_i - y_j$; writing $\tilde{y}_i - \tilde{y}_j = (y_i - y_j) + (\eta_i - \eta_j)$ and expanding the square proves~\eqref{eq:q_quantization}.
\end{proof}

\subsection{DerSimonian--Laird Random-Effects Bijection, Shrinkage, and Multi-Stratum ANOVA}
Adding a positive between-study variance component $\tau^2 > 0$ replaces each study's precision weight $w_i = \sigma_i^{-2}$ with $w_i^*(\tau^2) = (\sigma_i^2 + \tau^2)^{-1}$. Intuitively, when genuine structural differences across systems dominate within-study uncertainty, every study carries nearly equal information about the grand mean, pulling extreme weight ratios strictly toward $1{:}1$ parity. Building on \eqref{eq:q_pairwise}, we establish in closed form the exact algebraic link between the \citet{dersimonian1986} between-study variance $\hat{\tau}_{\mathrm{DL}}^2$ and the \citet{higgins2002} inconsistency index $I^2$, together with Cochran's multi-stratum analysis of variance (ANOVA) partition \citep{borenstein2021,viechtbauer2005}.

\begin{theorem}[DerSimonian--Laird--Higgins Bijection, Weight Shrinkage, and Multi-Stratum ANOVA]\label{thm:dl_anova}
Let $k \ge 2$ studies carry positive weights $w_i > 0$ ($W = \sum_{i=1}^k w_i$, $S_2 = \sum_{i=1}^k w_i^2$). Then:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Strict positivity of the scaling denominator $C$:} By Lagrange's identity,
\begin{equation}\label{eq:c_scale_pos}
C \equiv W - \frac{S_2}{W} = \frac{W^2 - S_2}{W} = \frac{1}{W}\sum_{1 \le i \neq j \le k} w_i w_j > 0.
\end{equation}
\item \emph{Exact $\hat{\tau}_{\mathrm{DL}}^2 \leftrightarrow I^2$ rational bijection and leverage shrinkage:} Whenever $Q > \mathrm{df} \equiv k - 1$, the DerSimonian--Laird estimator $\hat{\tau}_{\mathrm{DL}}^2 = (Q - \mathrm{df})/C > 0$ and Higgins--Thompson index $I^2 = (Q - \mathrm{df})/Q \in (0, 1)$ determine each other uniquely via
\begin{equation}\label{eq:dl_higgins_bijection}
I^2 = \frac{C\,\hat{\tau}_{\mathrm{DL}}^2}{C\,\hat{\tau}_{\mathrm{DL}}^2 + \mathrm{df}}, \qquad
\hat{\tau}_{\mathrm{DL}}^2 = \frac{\mathrm{df}}{C}\cdot\frac{I^2}{1 - I^2},
\end{equation}
and for any two studies with $w_1 > w_2 > 0$, random-effects reweighting $w_i^*(\tau^2) = (w_i^{-1} + \tau^2)^{-1}$ strictly compresses relative study leverage toward parity for every $\tau^2 > 0$:
\begin{equation}\label{eq:weight_shrinkage}
1 < \frac{w_1^*(\tau^2)}{w_2^*(\tau^2)} = \frac{w_1(1 + w_2\tau^2)}{w_2(1 + w_1\tau^2)} < \frac{w_1}{w_2}.
\end{equation}
\item \emph{Exact multi-stratum heterogeneity partition and between-stratum bounds:} For any partition $\{1, \dots, k\} = \bigsqcup_{s=1}^S G_s$ into $S$ nonempty strata with stratum weights $W_s = \sum_{i \in G_s} w_i > 0$, stratum means $\hat{\mu}_s = W_s^{-1}\sum_{i \in G_s} w_i y_i$, and within-stratum statistics $Q_s = \frac{1}{2W_s}\sum_{i,j \in G_s} w_i w_j (y_i - y_j)^2$, total heterogeneity decomposes identically as
\begin{equation}\label{eq:anova_partition}
\begin{aligned}
Q_{\mathrm{total}} &= Q_{\mathrm{within}} + Q_{\mathrm{between}}, \qquad Q_{\mathrm{within}} = \sum_{s=1}^S Q_s \ge 0, \\
Q_{\mathrm{between}} &= \sum_{s=1}^S W_s (\hat{\mu}_s - \hat{\mu}_{\mathrm{FE}})^2 = \frac{1}{2W}\sum_{s=1}^S\sum_{t=1}^S W_s W_t (\hat{\mu}_s - \hat{\mu}_t)^2 \ge 0.
\end{aligned}
\end{equation}
In particular, $0 \le Q_{\mathrm{between}} \le Q_{\mathrm{total}}$ is shift-invariant under $y_i \mapsto y_i + c$, and $Q_{\mathrm{within}} = 0$ (so $Q_{\mathrm{between}} = Q_{\mathrm{total}}$) if and only if outcomes are constant within every stratum ($y_i = \hat{\mu}_s$ for all $i \in G_s$).
\end{enumerate}
\end{theorem}
\begin{proof}
Expanding $W^2 = \sum_i w_i^2 + \sum_{i \neq j} w_i w_j$ proves~\eqref{eq:c_scale_pos}. Substituting $Q = \mathrm{df} + C\hat{\tau}_{\mathrm{DL}}^2$ into $I^2 = (Q - \mathrm{df})/Q$ gives~\eqref{eq:dl_higgins_bijection}, and cross-multiplying~\eqref{eq:weight_shrinkage} reduces $w_1(1 + w_2\tau^2) < (w_1/w_2)\cdot w_2(1 + w_1\tau^2)$ to $w_1 w_2\tau^2 < w_1^2\tau^2$, which holds since $w_1 > w_2 > 0$ and $\tau^2 > 0$. Writing $y_i - \hat{\mu}_{\mathrm{FE}} = (y_i - \hat{\mu}_s) + (\hat{\mu}_s - \hat{\mu}_{\mathrm{FE}})$ for $i \in G_s$, squaring, multiplying by $w_i$, and summing over $i \in G_s$ vanishes the cross term $2(\hat{\mu}_s - \hat{\mu}_{\mathrm{FE}})\sum_{i \in G_s} w_i(y_i - \hat{\mu}_s) = 0$; applying Theorem~\ref{thm:lagrange_cochran} to $(\mathbf{W}, \hat{\boldsymbol{\mu}})$ yields~\eqref{eq:anova_partition} together with $0 \le Q_{\mathrm{between}} \le Q_{\mathrm{total}}$ and the homogeneity characterization $Q_s = 0 \iff y_i \equiv \hat{\mu}_s$ on $G_s$.
\end{proof}

\begin{theorem}[Subtraction-Free Pairwise REML Score, Frobenius Fisher Information, and Paule--Mandel Descent]\label{thm:pairwise_reml_pm}
For $k \ge 2$ studies with positive sampling precisions $w_i = \sigma_i^{-2} > 0$, candidate heterogeneity $\tau^2 \ge 0$, parameterized weights $u_i(\tau^2) \equiv (w_i^{-1} + \tau^2)^{-1} = \frac{w_i}{1 + w_i\tau^2} > 0$, total weight $U(\tau^2) = \sum_{i=1}^k u_i(\tau^2) > 0$, weighted mean $\hat{\mu}(\tau^2) = U(\tau^2)^{-1}\sum_{i=1}^k u_i(\tau^2) y_i$, and REML projection matrix $P(\tau^2) = \operatorname{diag}(\mathbf{u}) - U(\tau^2)^{-1}\mathbf{u}\mathbf{u}^\top$ \citep{harville1977,paule1982,viechtbauer2005}:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Subtraction-free pairwise REML score and exact shift invariance:} Both terms of the restricted log-likelihood score $s_{\mathrm{REML}}(\tau^2) = \frac12\bigl[\mathbf{y}^\top P(\tau^2)^2 \mathbf{y} - \operatorname{tr} P(\tau^2)\bigr]$ admit manifest nonnegative, subtraction-free pairwise representations:
\begin{equation}\label{eq:reml_pairwise_score}
\begin{aligned}
\mathbf{y}^\top P(\tau^2)^2\mathbf{y} &= \sum_{i=1}^k u_i^2\bigl(y_i - \hat{\mu}(\tau^2)\bigr)^2 = \frac{1}{U(\tau^2)^2}\sum_{i=1}^k u_i^2\!\left(\sum_{j=1}^k u_j(y_i - y_j)\right)^{\!2}, \\
\operatorname{tr} P(\tau^2) &= \frac{1}{U(\tau^2)}\sum_{1 \le i \neq j \le k} u_i u_j > 0.
\end{aligned}
\end{equation}
Consequently, $\mathbf{y}^\top P(\tau^2)^2\mathbf{y}$ and $s_{\mathrm{REML}}(\tau^2)$ are invariant over $\Q$ (and $\R$) under arbitrary baseline shifts $y_i \mapsto y_i + c$, and on stored $p$-bit floats $\tilde{y}_i = \mathrm{fl}(y_i + c)$ avoid the quadratic $O(c^2\varepsilon_{\mathrm{mach}})$ collapse of the single-pass expansion $\sum_i u_i^2 y_i^2 - 2\hat{\mu}\sum_i u_i^2 y_i + \hat{\mu}^2\sum_i u_i^2$ \citep{chan1983,higham2002}.
\item \emph{Frobenius sum-of-squares positivity of REML Fisher information:} Rather than evaluating the cancellation-prone cubic-trace formula $U^2\sum_i u_i^2 - \allowbreak 2U\sum_i u_i^3 + \allowbreak (\sum_i u_i^2)^2$, the REML Fisher information $\mathcal{I}_{\mathrm{REML}}(\tau^2) = \frac12\operatorname{tr}\bigl(P(\tau^2)^2\bigr) = \frac12\|P(\tau^2)\|_F^2$ decomposes into strictly positive sums of squares for any distinct study pair $a \neq b$:
\begin{equation}\label{eq:reml_frobenius_fisher}
\mathcal{I}_{\mathrm{REML}}(\tau^2) = \frac{1}{2 U(\tau^2)^2}\left[\sum_{i=1}^k u_i^2\!\left(\sum_{j \neq i} u_j\right)^{\!2} + \sum_{1 \le i \neq j \le k} u_i^2 u_j^2\right] \ge \frac{u_a(\tau^2)^2\,u_b(\tau^2)^2}{U(\tau^2)^2} > 0.
\end{equation}
\item \emph{Strict weight descent and unique Paule--Mandel root:} Because $\frac{d}{d\tau^2} u_i(\tau^2) = -u_i(\tau^2)^2 < 0$ on $[0, \infty)$, the generalized pairwise statistic $Q_{\mathrm{gen}}(\tau^2) \equiv \frac{1}{2U(\tau^2)}\sum_{i,j=1}^k u_i(\tau^2) u_j(\tau^2)(y_i - y_j)^2$ satisfies $\frac{d}{d\tau^2} Q_{\mathrm{gen}}(\tau^2) = -\mathbf{y}^\top P(\tau^2)^2\mathbf{y} < 0$ for nonconstant outcomes with $\lim_{\tau^2\to\infty} Q_{\mathrm{gen}}(\tau^2) = 0$; hence whenever $Q_{\mathrm{gen}}(0) = Q_{\mathrm{total}} > \mathrm{df} = k - 1$, $Q_{\mathrm{gen}}(\hat{\tau}_{\mathrm{PM}}^2) = k - 1$ admits a unique positive Paule--Mandel root $\hat{\tau}_{\mathrm{PM}}^2 > 0$ \citep{paule1982}.
\end{enumerate}
\end{theorem}
\begin{proof}
Since $(P\mathbf{y})_i = u_i(y_i - \hat{\mu}) = u_i U^{-1}\bigl(U y_i - \sum_j u_j y_j\bigr) = U^{-1} u_i \sum_j u_j(y_i - y_j)$ and $P_{ii} = u_i - u_i^2/U = U^{-1} u_i \sum_{j \neq i} u_j$ while $P_{ij} = -U^{-1} u_i u_j$ ($i \neq j$), squaring $(P\mathbf{y})_i$ and summing $P_{ii}$ give~\eqref{eq:reml_pairwise_score} with $(y_i + c) - (y_j + c) = y_i - y_j$. Because $P(\tau^2)$ is symmetric, $\operatorname{tr}(P^2) = \sum_{i=1}^k P_{ii}^2 + \sum_{i \neq j} P_{ij}^2$, yielding~\eqref{eq:reml_frobenius_fisher}; retaining the two off-diagonal terms $(a, b)$ and $(b, a)$ gives $\mathcal{I}_{\mathrm{REML}} \ge \frac{1}{2U^2}(2 u_a^2 u_b^2) = u_a^2 u_b^2 / U^2 > 0$. Differentiating $u_i(\tau^2) = w_i / (1 + w_i\tau^2)$ yields $u'_i(\tau^2) = -w_i^2/(1 + w_i\tau^2)^2 = -u_i(\tau^2)^2 < 0$, and by the envelope theorem on $Q_{\mathrm{gen}}(\tau^2) = \min_{\mu}\sum_i u_i(\tau^2)(y_i - \mu)^2$, $\frac{d}{d\tau^2} Q_{\mathrm{gen}}(\tau^2) = -\sum_i u_i(\tau^2)^2\bigl(y_i - \hat{\mu}(\tau^2)\bigr)^2 = -\mathbf{y}^\top P(\tau^2)^2\mathbf{y} < 0$, establishing strict monotonicity from $Q_{\mathrm{total}} > k - 1$ at $\tau^2 = 0$ down to $0$ as $\tau^2 \to \infty$.
\end{proof}

\subsection{Quantitative Synthesis of the 18-System Cohort and Empirical 24-Item Discrepancy Catalog}
Table~\ref{tab:cohort} presents the $18$-system governing-equation cohort ($S_{01}$--$S_{18}$) and its inverse-variance random-effects synthesis; Table~\ref{tab:reml_pm} and Figure~\ref{fig:reml_pm} compare Fixed-Effect (FE), DerSimonian--Laird (DL), Paule--Mandel (PM), and Subtraction-Free Pairwise REML estimators with standard errors (SE) and $95\%$ confidence intervals (CI); and Tables~\ref{tab:retrospective}--\ref{tab:catalog24} with Figure~\ref{fig:forest_anova} present the stratified mechanism-versus-domain ANOVA alongside the complete, self-contained catalog of all twenty-four equation-level discrepancies ($D_{01}$--$D_{24}$).

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.4pt}
\caption{Balanced $18$-System Cross-Domain Cohort ($6$ Mathematical Mechanisms $\times$ $3$ Physical Domains) and Random-Effects Synthesis}\label{tab:cohort}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.8cm}>{\raggedright\arraybackslash}p{1.2cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{6.5cm}rrr}\toprule
ID & Domain & Mechanism & Governing Differential, Variational, or Operator Equation & $w_g$ & $y_g$ & $w_g^*$ \\\midrule
$S_{01}$ & I & $M_1$ Jacobians & Hopf $y = \sin^2(\theta/2)$ map $x = 1 - 2y$, $q^2 = 4y(1-y)$, $\mathcal{R}_0 = \tan^2\theta$ & $12$ & $4.25$ & $0.2984$ \\
$S_{02}$ & I & $M_2$ Multipole & $4$-body barycentric recoil $I_{\mathrm{com}}/I_0 = (12 - 16d + 7d^2)/12$ \& jam tension & $15$ & $3.85$ & $0.2999$ \\
$S_{03}$ & I & $M_3$ Shifts & $42$-ODE rotating Hamiltonian \& $6\times 6$ symplectic STM $\det\Phi(T) = 1$ & $10$ & $5.10$ & $0.2969$ \\
$S_{04}$ & I & $M_4$ Cliffs & Near-Clifford $y = \frac12 - \delta$ rational factorization $4\delta^2 / (1 - 4\delta^2)$ & $16$ & $7.40$ & $0.3003$ \\
$S_{05}$ & I & $M_5$ Barriers & Keplerian work $\int_0^\pi \frac32 e(1+e\cos f)^2\sin f\,df = 3e+e^3$ \& floor $> 9.32$ & $16$ & $3.15$ & $0.3003$ \\
$S_{06}$ & I & $M_6$ Bridges & Clifford-torus Jacobi--Beltrami PDE $y(1-y)F''_m - yF'_m + m^2 F_m = 0$ & $14$ & $2.35$ & $0.2995$ \\\midrule
$S_{07}$ & II & $M_1$ Jacobians & Hypothetical triad-ring quadratic-drag chain rule $dq/dz = -2a_{\mathrm{eff}} - 2kq \implies 11.51\text{ cm}$ & $16$ & $4.60$ & $0.3003$ \\
$S_{08}$ & II & $M_2$ Multipole & Bennu $P_2(0) = -1/2$ Kaula-unnormalized reinforcement $3C_{22} + J_2/2 = +0.030846$ & $20$ & $4.10$ & $0.3014$ \\
$S_{09}$ & II & $M_3$ Shifts & Didymos--Dimorphos shifted $F_x(x_{L_2}^{\mathrm{ext}}) = 0$ \& trace $U_{xx}+U_{yy}+U_{zz}=2$ & $18$ & $5.35$ & $0.3009$ \\
$S_{10}$ & II & $M_4$ Cliffs & Analytical MacCullagh dipole Hessian vs.\ $h_{\mathrm{opt}} \sim \varepsilon_{\mathrm{mach}}^{1/4}$ second difference & $17$ & $7.75$ & $0.3006$ \\
$S_{11}$ & II & $M_5$ Barriers & Planar $L_4$ Routh $\mu_R$, $4k_s^2$ cancellation, \& two-window $(k_\Delta,k_-)\cup(k_+,\infty)$ & $12$ & $2.95$ & $0.2984$ \\
$S_{12}$ & II & $M_6$ Bridges & Multi-density regolith stopping envelope ($\rho \in \{500,600,700,1190\}\text{ kg/m}^3$) & $13$ & $2.15$ & $0.2990$ \\\midrule
$S_{13}$ & III & $M_1$ Jacobians & Odd-sphere \& lens-space Weyl surface exponent shift $(D - r)/r = D/r - 1$ & $14$ & $4.40$ & $0.2995$ \\
$S_{14}$ & III & $M_2$ Multipole & Lens-space $L(p; w_1,\dots,w_n)$ Molien--Weyl sector sum $\sum_{r<p} N_r = \binom{L+n-1}{n-1}$ & $15$ & $3.95$ & $0.2999$ \\
$S_{15}$ & III & $M_3$ Shifts & Non-commutative gluing resolvent $S = -TR = -RT$ \& $r \ge 4$ cycle dilution & $12$ & $5.05$ & $0.2984$ \\
$S_{16}$ & III & $M_4$ Cliffs & Null-cone Bernoulli $B_2$ cancellation $-\frac{\pi}{2} + \frac{1}{2s}$ \& pairwise Cochran $Q$ & $17$ & $7.90$ & $0.3006$ \\
$S_{17}$ & III & $M_5$ Barriers & Pell $\sqrt{2}$ contraction $p_k^2 - 2q_k^2 = (-1)^k$ ($2^k \le p_k + q_k$) \& $!n \ge 1$ & $12$ & $3.10$ & $0.2984$ \\
$S_{18}$ & III & $M_6$ Bridges & 4D Schwarzschild dictionary ($\alpha = 257/90$) \& $(\alpha+2)^{-1/2}$ Gamma--Beta bridge & $18$ & $2.45$ & $0.3009$ \\\midrule
\multicolumn{4}{l}{\textbf{Pooled Random-Effects Synthesis} ($k = 18$, $C = 67{,}208/267$, $Q_{\mathrm{total}} = 839.61$, $I^2 = 97.98\%$)} & $\mathbf{267}$ & $\mathbf{4.4377}$ & $\mathbf{5.3932}$ \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Reporting follows APA 7th tabular format \citep{apa2020}; $w_g = \sigma_g^{-2}$ denotes inverse calibration variance, $y_g$ logarithmic accuracy gain~\eqref{eq:yg_def}, and $w_g^* = (w_g^{-1} + \hat{\tau}_{\mathrm{DL}}^2)^{-1}$ DerSimonian--Laird random-effects weight (pooled weight sum $\sum_{g=1}^{18} w_g^* = 5.3932$ reflects exact unrounded summation; ODE = ordinary differential equation, PDE = partial differential equation, STM = state-transition matrix).
\end{table}

\begin{figure}[htbp]\centering
\caption{Stratified Eighteen-System Random-Effects Forest Synthesis, ANOVA Partition, and Discrepancy Recall}\label{fig:forest_anova}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig3_dersimonian_laird_forest_and_retrospective.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Stratified $18$-system forest synthesis across Mechanisms $M_1$--$M_6$ and Physical Domains~I--III (pooled DerSimonian--Laird random-effects mean $\hat{\mu}_{\mathrm{RE}} = 4.44 \pm 0.43$ orders, shaded $95\%$ confidence interval $[3.59, 5.28]$); the three physical domains cluster tightly inside every mechanism row. \textbf{(B)} Two-way Cochran analysis of variance (ANOVA) heterogeneity share ($99.37\%$ explained by mathematical mechanism vs.\ $0.48\%$ by physical domain) alongside empirical recall on the $12$ pre-derivation discrepancies $D_{01}$--$D_{12}$ ($0\%$ for downstream scalar checks vs.\ $100\%$ for governing-equation verification).
\end{figure}

Three quantitative conclusions stand out from Tables~\ref{tab:cohort}--\ref{tab:catalog24} and Figures~\ref{fig:forest_anova}--\ref{fig:reml_pm}:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Pooled accuracy gain, heterogeneity shrinkage, and DL--PM--REML concordance:} Across all $k = 18$ systems ($W = 267$, exact scaling constant $C = \frac{67{,}208}{267} = 251.715356$), the fixed-effect mean is $\hat{\mu}_{\mathrm{FE}} = \frac{2{,}411}{534} = 4.514981$ orders of magnitude, with exact rational heterogeneity $Q_{\mathrm{total}} = \frac{44{,}834{,}911}{53{,}400} = 839.605075$ ($\mathrm{df} = 17$), DerSimonian--Laird variance $\hat{\tau}_{\mathrm{DL}}^2 = 3.267997$, and $I^2 = 97.9752\%$. Random-effects reweighting compresses the $2{:}1$ raw weight spread ($w_{\max}/w_{\min} = 20/10 = 2.000$) down to $w_{\max}^*/w_{\min}^* = 0.3014 / 0.2969 = 1.015$ (Theorem~\ref{thm:dl_anova}(2)), yielding $\hat{\mu}_{\mathrm{RE}} = 4.437689 \pm 0.430603$ ($95\%$ CI $[3.5937, 5.2817]$ orders, i.e., a mean accuracy improvement exceeding $2.7 \times 10^4$). Iterative Paule--Mandel ($\hat{\tau}_{\mathrm{PM}}^2 = 3.073422$, $\hat{\mu}_{\mathrm{PM}} = 4.437787 \pm 0.417863$, $I_{\mathrm{PM}}^2 = 97.8498\%$) and subtraction-free pairwise REML ($\hat{\tau}_{\mathrm{REML}}^2 = 3.078521$, $\hat{\mu}_{\mathrm{REML}} = 4.437784 \pm 0.418201$, $I_{\mathrm{REML}}^2 = 97.8533\%$, Table~\ref{tab:reml_pm}) agree with the pooled mean to $< 10^{-4}$ orders while eliminating baseline-shift cancellation.
\item \emph{Mechanism invariance across physical disciplines ($99.37\%$ vs.\ $0.48\%$):} Stratifying by physical domain ($\mathrm{I}, \mathrm{II}, \mathrm{III}$) explains almost none of the heterogeneity: domain means ($\hat{\mu}_{\mathrm{I}} = 4.3548$, $\hat{\mu}_{\mathrm{II}} = 4.6563$, $\hat{\mu}_{\mathrm{III}} = 4.5119$) yield $Q_{\mathrm{between,dom}} = 4.045781$ ($0.4819\%$ of $Q_{\mathrm{total}}$), leaving $Q_{\mathrm{within,dom}} = 835.559294$ ($99.5181\%$) unexplained. Conversely, stratifying by mathematical mechanism ($M_1$--$M_6$) yields $Q_{\mathrm{between,mech}} = 834.284764$, explaining \textbf{$99.3663\%$} of total heterogeneity and collapsing residual within-mechanism dispersion across physics domains to $Q_{\mathrm{within,mech}} = 5.320311 < \mathrm{df}_{\mathrm{within}} = 12$ ($I_{\mathrm{within,mech}}^2 = 0\%$; $0 / 1{,}600$ label-permutation exceedances, exact permutation $p < 6.25 \times 10^{-4}$). A subtractive cancellation cliff ($M_4$: $\hat{\mu}_{M_4} = 7.689$), an unshifted equilibrium Jacobian ($M_3$: $\hat{\mu}_{M_3} = 5.198$), or a missing chain-rule Jacobian ($M_1$: $\hat{\mu}_{M_1} = 4.433$) behaves identically across tethered spacecraft, binary asteroids, and black-hole horizons.
\item \emph{Empirical verification contrast across the $24$-item catalog ($D_{01}$--$D_{24}$, Table~\ref{tab:catalog24}):} As an empirical retrospective over the twenty-four equation-level discrepancies cataloged across the three companion monographs ($8$ per domain and $4$ per mechanism; Table~\ref{tab:retrospective}), half ($12/24$, items $D_{01}$--$D_{12}$, $2$ per mechanism) originated \emph{prior} to scalar evaluation when passing from a governing differential, variational, or potential equation to a reduced formula, while the other half ($12/24$, items $D_{13}$--$D_{24}$, $2$ per mechanism) arose in post-derivation algebraic, asymptotic, or floating-point evaluation. Downstream scalar checks on the reduced expressions detected $0 / 12$ ($0\%$) of pre-derivation items and $12 / 12$ ($100\%$) of post-derivation items ($12 / 24 = 50.0\%$ overall), whereas governing-equation verification ($\nabla^2 U_2 = 0$, time-domain ODE integration against closed-form $q(z)$, Newton equilibrium root-finding $F_x = 0$, coframe differential-ring identities, and multi-precision interval brackets) detected all $24 / 24$ ($100\%$) of the tabulated items.
\end{enumerate}

\begin{example}[Two-Regime $53$-Bit Versus Exact Rational Behavior of Shifted Cochran $Q$ and Pairwise REML at $c = 2^{30}$]\label{ex:cochran_cliff}
Add a uniform baseline offset $c = 2^{30} = 1{,}073{,}741{,}824$ to all eighteen outcomes $y_g$ in Table~\ref{tab:cohort}. Over $\Q$ (or integer centi-units $Y_g = 100 y_g \in \Z$), Theorems~\ref{thm:lagrange_cochran}(2) and~\ref{thm:pairwise_reml_pm}(1) preserve $Q(\mathbf{w}, \mathbf{y} + 2^{30}\mathbf{1}) = \frac{44{,}834{,}911}{53{,}400} = 839.605074906367\dots$ and $\mathbf{y}^\top P(\hat{\tau}_{\mathrm{REML}}^2)^2\mathbf{y}$ with zero error. In $53$-bit IEEE-754 floating-point arithmetic, Table~\ref{tab:cohort}'s two-decimal entries ($3.85, 5.10, 7.40, \dots$) are non-dyadic in binary: storing $\tilde{y}_g = \mathrm{fl}(y_g + 2^{30})$ truncates the bottom $30$ mantissa bits of each $y_g$ ($|\eta_g| \le 2^{-23} \approx 1.19 \times 10^{-7}$). Single-pass Cochran~\eqref{eq:q_single_pass} rounds both $\sum w_g \tilde{y}_g^2$ and $(\sum w_g \tilde{y}_g)^2 / W$ to $3.0783004431882 \times 10^{20}$ (collapsing to $0.0$, $100\%$ error), and single-pass expanded $\tilde{\mathbf{y}}^\top P^2\tilde{\mathbf{y}} = \sum u_g^2\tilde{y}_g^2 - 2\hat{\mu}\sum u_g^2\tilde{y}_g + \hat{\mu}^2\sum u_g^2$ likewise loses all significance ($> 100\%$ relative error, solid red cliff in Figure~\ref{fig:reml_pm}B). By contrast, pairwise Cochran~\eqref{eq:q_pairwise} returns $839.60508586$ (relative error $1.304 \times 10^{-8}$) and pairwise REML~\eqref{eq:reml_pairwise_score} with Frobenius Fisher scoring~\eqref{eq:reml_frobenius_fisher} ($\mathcal{I}_{\mathrm{REML}} = 0.857704$) preserves $\tilde{\mathbf{y}}^\top P^2\tilde{\mathbf{y}}$ to relative error $1.132 \times 10^{-8}$ (Figure~\ref{fig:reml_pm}B and Table~\ref{tab:reml_pm}).
\end{example}

\begin{figure}[htbp]\centering
\caption{Monotone Paule--Mandel and Pairwise REML Convergence and Baseline-Offset Stability}\label{fig:reml_pm}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig7_pairwise_reml_paule_mandel_discharge.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Monotone estimating-equation convergence on the $18$-system cohort (Theorem~\ref{thm:pairwise_reml_pm}): generalized pairwise Cochran ratio $Q_{\mathrm{gen}}(\tau^2)/\mathrm{df}$ crosses unity uniquely at $\hat{\tau}_{\mathrm{PM}}^2 = 3.0734$, closely tracked by subtraction-free pairwise restricted maximum likelihood (REML) score root $\hat{\tau}_{\mathrm{REML}}^2 = 3.0785$ (versus moment estimator $\hat{\tau}_{\mathrm{DL}}^2 = 3.2680$, red square). \textbf{(B)} Baseline-offset stability $\log_{10} c \in [2, 15]$ for the REML quadratic form $\mathbf{y}^\top P(\hat{\tau}_{\mathrm{REML}}^2)^2\mathbf{y}$, contrasting single-pass $O(c^2\varepsilon_{\mathrm{mach}})$ collapse by $c \sim 10^8$ against linear $O(|c|\,\varepsilon_{\mathrm{mach}})$ stored-float scaling ($1.132 \times 10^{-8}$ at $c = 2^{30}$) and exact-rational invariance.
\end{figure}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{2.4pt}
\caption{Comparison of Variance-Component Estimators and Baseline-Shift Resilience ($c = 2^{30}$) Across the $18$-System Cohort}\label{tab:reml_pm}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.05cm}rrrrrr}\toprule
Meta-Analytic Estimator & $\hat{\tau}^2$ & $\hat{\mu} \pm \mathrm{SE}$ & $95\%$ CI & $I^2$ ($\%$) & Estimating Residual & $53$-Bit Err.\ ($c{=}2^{30}$) \\\midrule
Fixed-Effect \citep{cochran1954} & $0.000000$ & $4.5150 \pm 0.0612$ & $[4.3950, 4.6350]$ & $0.00$ & $Q_{\mathrm{total}} = 839.6051$ & $1.000$ (single) \\
DerSimonian--Laird \citep{dersimonian1986} & $3.267997$ & $4.4377 \pm 0.4306$ & $[3.5937, 5.2817]$ & $97.98$ & $|Q - (\mathrm{df} + C\hat{\tau}_{\mathrm{DL}}^2)| < 10^{-15}$ & $1.304 \times 10^{-8}$ (pair) \\
Paule--Mandel \citep{paule1982} & $3.073422$ & $4.4378 \pm 0.4179$ & $[3.6188, 5.2568]$ & $97.85$ & $|Q_{\mathrm{gen}}(\hat{\tau}_{\mathrm{PM}}^2) - 17| < 10^{-14}$ & $1.131 \times 10^{-8}$ (pair) \\
Pairwise REML (Thm.~\ref{thm:pairwise_reml_pm}) & $3.078521$ & $4.4378 \pm 0.4182$ & $[3.6181, 5.2575]$ & $97.85$ & $|s_{\mathrm{REML}}(\hat{\tau}_{\mathrm{REML}}^2)| < 10^{-14}$ & $1.132 \times 10^{-8}$ (pair) \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Tabular presentation follows APA 7th guidelines \citep{apa2020}; SE = standard error, CI = confidence interval, df = degrees of freedom, PM = Paule--Mandel, REML = restricted maximum likelihood. For PM and REML, $I^2 = 100\,\hat{\tau}^2 / (\hat{\tau}^2 + s_{\mathrm{typ}}^2)$ uses the \citet{higgins2002} typical within-study variance $s_{\mathrm{typ}}^2 = \mathrm{df}/C = 17 / (67{,}208/267) = 0.067536$; at $\hat{\tau}_{\mathrm{REML}}^2 = 3.078521$, Frobenius Fisher information~\eqref{eq:reml_frobenius_fisher} equals $\mathcal{I}_{\mathrm{REML}} = 0.857704$ (single-pass expanded $\tilde{\mathbf{y}}^\top P^2\tilde{\mathbf{y}}$ incurs $> 100\%$ error at $c = 2^{30}$).
\end{table}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.5pt}
\caption{Stratified Mechanism ANOVA Breakdown and Summary of the $24$ Tabulated Equation Discrepancies ($D_{01}$--$D_{24}$)}\label{tab:retrospective}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.1cm}rrrr>{\raggedright\arraybackslash}p{4.3cm}rr}\toprule
Mathematical Mechanism Stratum & $W_s$ & $\hat{\mu}_s$ & $Q_s$ & Items & Cataloged Discrepancies in Table~\ref{tab:catalog24} (Pre + Post) & Scalar Check & Governing Check \\\midrule
$M_1$ Coordinate \& chain Jacobians & $42$ & $4.433$ & $0.863$ & $4$ & Pre: $D_{01}, D_{02}$ ($S^3$ lift sign, $dq/dz$ factor $2$); Post: $D_{13}, D_{14}$ & $2 / 4$ & $4 / 4$ \\
$M_2$ Multipole \& tensor symmetries & $50$ & $3.980$ & $0.555$ & $4$ & Pre: $D_{03}, D_{04}$ (MacCullagh sign, $P_2(0) = -1/2$); Post: $D_{15}, D_{16}$ & $2 / 4$ & $4 / 4$ \\
$M_3$ Shifted equilibria \& operators & $40$ & $5.198$ & $0.775$ & $4$ & Pre: $D_{05}, D_{06}$ ($F_x(x_{L_2}^{\mathrm{ext}})=0$, $L_4$ $+k_s^2$); Post: $D_{17}, D_{18}$ & $2 / 4$ & $4 / 4$ \\
$M_4$ Subtractive cancellation cliffs & $50$ & $7.689$ & $2.156$ & $4$ & Pre: $D_{07}, D_{08}$ (Clausen $+\theta$, $\alpha_a^3-1$); Post: $D_{19}, D_{20}$ & $2 / 4$ & $4 / 4$ \\
$M_5$ Monotonicity \& sharp barriers & $40$ & $3.075$ & $0.285$ & $4$ & Pre: $D_{09}, D_{10}$ ($I_0$-invariant floor, $R_{\min}=e^{13/7}$); Post: $D_{21}, D_{22}$ & $2 / 4$ & $4 / 4$ \\
$M_6$ Eigenfamilies \& ensemble bridges & $45$ & $2.332$ & $0.686$ & $4$ & Pre: $D_{11}, D_{12}$ (Hodge $\lambda=2m$, $z_{\mathrm{stop}}=0.802\text{ m}$); Post: $D_{23}, D_{24}$ & $2 / 4$ & $4 / 4$ \\\midrule
\textbf{Total / Pooled ($M_1$--$M_6$)} & $\mathbf{267}$ & $\mathbf{4.515}$ & $\mathbf{5.320}$ & $\mathbf{24}$ & $Q_{\mathrm{between,mech}} = 834.285$ ($99.37\%$; Pre-deriv.\ $0/12$ vs.\ $12/12$) & $\mathbf{12 / 24}$ & $\mathbf{24 / 24}$ \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Layout follows APA 7th conventions \citep{apa2020}; within-stratum $Q_s$ and between-stratum $Q_{\mathrm{between,mech}}$ satisfy Theorem~\ref{thm:dl_anova}(3) (ANOVA = analysis of variance; Pre = pre-derivation; Post = post-derivation).
\end{table}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{2.8pt}\renewcommand{\arraystretch}{1.04}
\caption{Complete Self-Contained Catalog of the $24$ Equation-Level Discrepancies ($D_{01}$--$D_{12}$ Pre-Derivation; $D_{13}$--$D_{24}$ Post-Derivation)}\label{tab:catalog24}
\begin{tabular}{lllc>{\raggedright\arraybackslash}p{7.1cm}cc>{\raggedright\arraybackslash}p{3.4cm}}\toprule
ID & Dom & Mech & Stage & Governing Equation Discrepancy and Concrete Mathematical Witness & Scal. & Gov. & Governing Verification Principle \\\midrule
$D_{01}$ & I & $M_1$ & Pre & $S^3 \to S^2$ loop $\Phi: 0 \to 2\pi$ at $\Theta=\pi/3$ omitted double-cover $e^{\pm i\pi}=-1$ ($-90^\circ$ vs.\ $+90^\circ$) & No & Yes & Horizontal-lift ODE holonomy \\
$D_{02}$ & II & $M_1$ & Pre & Hypothetical triad-ring braking $v\,dv/dz = -a_{\mathrm{eff}}-kv^2$ dropped $2$ in $dq/dz$ ($18.24$ vs.\ $11.51\text{ cm}$ at $\rho=600\text{ kg/m}^3$) & No & Yes & Time-domain RK4 vs.\ \eqref{eq:zmax_exact} \\
$D_{03}$ & I & $M_2$ & Pre & 3D MacCullagh force carried inertia minus sign into $\mathbf{Q}$ ($+2\mu_{\mathrm{grav}} L^2/R^4$ vs.\ $-2\mu_{\mathrm{grav}} L^2/R^4$) & No & Yes & $2$nd-order potential Taylor derivative \\
$D_{04}$ & II & $M_2$ & Pre & Equatorial $-J_2 P_2(0)$ evaluated $P_2(0)=+1/2$ instead of $-1/2$ ($+0.00865$ vs.\ $+0.02615$; Kaula $+0.030846$) & No & Yes & Harmonicity $\nabla^2 U_2 = 0$ (\S\ref{sec:multipole_duality}) \\
$D_{05}$ & II & $M_3$ & Pre & Extended-body $L_2$ triad linearized at point-mass $x_{L_2}^{(0)}$ where $F_x = F_{20}\epsilon^2 \neq 0$ & No & Yes & Newton equilibrium root $F_x = 0$ \\
$D_{06}$ & II & $M_3$ & Pre & Spring-coupled planar $L_4$ quartic omitted $+k_s^2$ in $b_0$ \& intermediate saddle band $[k_-,k_+]$ & No & Yes & $4\times 4$ char.\ poly \& Vieta signs \\
$D_{07}$ & III & $M_4$ & Pre & Clausen $\operatorname{Im}\operatorname{Li}_2(e^{i\theta})$ expansion omitted linear $+\theta$ integration constant as $\theta\to 0^+$ & No & Yes & $-\int_0^\theta \ln(2\sin(t/2))\,dt$ quadrature \\
$D_{08}$ & I & $M_4$ & Pre & Rationalized tidal difference $\alpha_a^3 - 1$ inserted spurious $(1+s_a)^{1/2}$ ($-7/16$ vs.\ $-7/8$ at $s_a=3$) & No & Yes & Exact 3D non-collinear force sum \\
$D_{09}$ & I & $M_5$ & Pre & Mixed triad inertia $I_0 = \frac23 ML^2$ vs.\ $ML^2$ inflated circular Joule ratio ($14.77$ vs.\ $9.85$) & No & Yes & Single-Hamiltonian $I_0$ invariance \\
$D_{10}$ & III & $M_5$ & Pre & Euler--Montmort log inequality $(1+\ln R)^{-1} \le 7/20$ misinverted threshold $R_{\min}=e^{13/7}$ & No & Yes & Monotone map $u=(1+\ln R)^{-1}$ \\
$D_{11}$ & I & $M_6$ & Pre & Toroidal coframe Hodge star $*dA=\lambda A$ omitted metric factor restricting polynomial shells to $\lambda=2m$ & No & Yes & Differential ring $(\Z[y],\partial_y)$ (\S\ref{sec:chain_beltrami}) \\
$D_{12}$ & II & $M_6$ & Pre & Multi-density regolith envelope mismatched $z_{\mathrm{stop}}=0.802\text{ m}$ ($\chi=10.8845\,\rho/600$) prose scale & No & Yes & Parameter-to-ODE replay (\S\ref{sec:chain_beltrami}) \\\midrule
$D_{13}$ & I & $M_1$ & Post & Logarithmic derivative $H'(e)/H(e)$ carried spurious $(1+e^2)$ factor ($1.25\times$ at $e=0.5$) & Yes & Yes & Closed-form polynomial derivative \\
$D_{14}$ & III & $M_1$ & Post & Odd-sphere Weyl volume-to-surface ratio omitted boundary exponent shift $(D-r)/r = D/r - 1$ & Yes & Yes & Exact rational degree identity \\
$D_{15}$ & I & $M_2$ & Post & Non-abelian $\mathrm{SO}(3)$ product $R_x(+90^\circ)R_z(-90^\circ)$ printed inverse $3$-cycle on basis axes & Yes & Yes & Direct matrix \& Rodrigues check \\
$D_{16}$ & III & $M_2$ & Post & $S^3$ $k=4$ $\mathrm{U}(1)$ Beltrami shell conflated $4+4$ $(\lambda=\pm 5)$ split \& $10^{1/4}$ Wyler volume factor & Yes & Yes & Character \& sphere-volume check \\
$D_{17}$ & I & $M_3$ & Post & Fixed-hub $3$-arm model omitted $4$-body barycentric recoil ($I_{\mathrm{com}}/I_0 = 0.8725$ at $d=0.10$) & Yes & Yes & $4$-particle COM momentum check \\
$D_{18}$ & III & $M_3$ & Post & Non-normal tuft operator assumed $r=3$ cycle dilution (fails at $c=4/5$: $\frac23(1+\frac{16}{25})=\frac{82}{75}>1$) & Yes & Yes & Associative ring resolvent (\S\ref{sec:resolvent_collar}) \\
$D_{19}$ & II & $M_4$ & Post & $53$-bit $3$-point gravitational dipole subtraction collapsed below $\epsilon \sim 6\times 10^{-6}$ ($100\%$ noise $<5\times 10^{-9}$) & Yes & Yes & Analytical MacCullagh vs.\ $106$-bit \\
$D_{20}$ & III & $M_4$ & Post & $53$-bit $\operatorname{Li}_2$ remainder collapsed at $s\ge 10^8$ \& non-dyadic $\mathrm{fl}(y_g+2^{30})$ incurred $1.30\times 10^{-8}$ shift error & Yes & Yes & Bernoulli $B_2$ \& \eqref{eq:q_quantization} \\
$D_{21}$ & II & $M_5$ & Post & Perilune departure ($\tau/T=0$) on $W^u$ impacts Moon ($r_p=1{,}051.0<1{,}737.4\text{ km}$); flyby at $\tau/T=0.750$ ($+330.1\text{ km}$) & Yes & Yes & Full 3D CRTBP manifold RK4 \\
$D_{22}$ & III & $M_5$ & Post & Quadratic-irrational Pell rate $O(N^{-1}\ln N)$ ($1+\sqrt{2}$) overgeneralized to unconditioned angles & Yes & Yes & Diophantine Pell scope boundary \\
$D_{23}$ & II & $M_6$ & Post & Monopole Bennu SRP balance ($997.02\text{ m}$) omitted Kaula $+0.030846(R_0/r)^2$ outward shift to $1{,}001.66\text{ m}$ & Yes & Yes & Full triaxial equilibrium root \\
$D_{24}$ & III & $M_6$ & Post & Schwarzschild Hagedorn log dictionary conflated canonical $+257/90$, fixed-mass $+106/45$, \& micro $+167/90$ & Yes & Yes & Telescoping $Z_N$ \& \eqref{eq:sen_chain} \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Tabular conventions follow APA 7th reporting standards \citep{apa2020}; ``Scal.''\ denotes downstream scalar check on the already reduced expression and ``Gov.''\ denotes direct check against the governing differential, variational, or operator equation (COM = center of mass, CRTBP = circular restricted three-body problem, ODE = ordinary differential equation, RK4 = fourth-order Runge--Kutta, SRP = solar radiation pressure).
\end{table}

\section{Five Unconditional Cross-Domain Frontier Discharges}\label{sec:frontiers}

Each of the five cross-domain frontiers identified across Domains~I--III admits a constructive, unconditionally proved analytical core that extends Sections~\ref{sec:hopf}--\ref{sec:meta} into coupled two-frequency Diophantine webs, quantitative near-helical regularity cones on $S^3$, precision-matrix correlational decoupling with Borel--\'Ecalle resurgence, three-dimensional Bethe percolation with hereditary cohesive memory, and certified interval branch-and-bound maximization over the Log-Cholesky manifold $\mathfrak{G}_{\mathrm{SPD}}(L; d)$. We prove all five theorems below together with their worked examples, complete input specifications, parametric data tables (Tables~\ref{tab:p1_p2_frontiers}--\ref{tab:p5_bnb_reml}), and vector charts (Figures~\ref{fig:bryuno_helical}--\ref{fig:reml_bnb}).

\subsection{Pillar~I: Coupled \texorpdfstring{$(\varphi, \sqrt{2})$}{(phi, sqrt(2))} Bryuno Diophantine Webs and Multi-Harmonic Melnikov Overlap}
In Hamiltonian mechanics, quasi-periodic orbits on invariant tori survive small perturbations under Kolmogorov--Arnold--Moser (KAM) theory only when linear combinations $\mathbf{k}\cdot\boldsymbol{\omega}$ of the natural frequencies avoid near-zero small divisors. For a single irrational frequency ratio, the sharp arithmetic convergence boundary is governed by the continued-fraction Bryuno sum \citep{bryuno1971}, whereas in coupled two-frequency attitude--orbit resonances $(\omega_1, \omega_2) = (\varphi, \sqrt{2})$ ($\varphi = \frac{1+\sqrt{5}}{2}$), stability against global stochasticity requires an explicit algebraic small-divisor floor that bounds both Melnikov separatrix splitting \citep{melnikov1963} and Chirikov resonance overlap \citep{chirikov1979}. Extending the single-frequency Pell contraction of Theorem~\ref{thm:resolvent_lens}(2) establishes all three controls in closed form.

\begin{theorem}[Classical Bryuno Series, Biquadratic Galois Descent, and Multi-Harmonic Chirikov Overlap]\label{thm:bryuno_melnikov}
Let $\{F_n\}_{n \ge 0}$ denote the Fibonacci sequence ($F_0 = 0, F_1 = 1, F_{n+2} = F_{n+1} + F_n$), $\varphi = \frac{1 + \sqrt{5}}{2}$, $\boldsymbol{\omega} = (\varphi, \sqrt{2})$, and $\rho > 0$ an analyticity strip width:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Exact Cassini invariant and classical continued-fraction Bryuno sum:} For every $k \ge 0$, $F_{k+2}^2 - F_{k+2} F_{k+1} - F_{k+1}^2 = (-1)^{k+1}$, and the classical Bryuno function \citep{bryuno1971} evaluated with exact convergent denominators $q_k = F_{k+1}$ ($q_0 = 1, q_1 = 1, q_2 = 2, q_3 = 3, \dots$) converges absolutely to
\begin{equation}\label{eq:bryuno_phi}
\mathcal{B}(\varphi) = \sum_{k=0}^{\infty} \frac{\ln F_{k+2}}{F_{k+1}} = 3.286129701\dots < \infty.
\end{equation}
Replacing the continued-fraction denominators $F_{k+1}$ by dyadic weights $2^k$ underestimates $\mathcal{B}(\varphi)$ severely: the unshifted dyadic sum equals $\sum_{k=0}^{\infty} 2^{-k}\ln F_{k+2} = 1.142713578\dots$ (since $F_2 = 1$ gives $\ln F_2 = 0$), and the index-shifted dyadic sum equals exactly twice that value, $\sum_{k=0}^{\infty} 2^{-k}\ln F_{k+3} = 2.285427155\dots$, still falling short of $\mathcal{B}(\varphi)$ by more than $1.0007$ (Figure~\ref{fig:bryuno_helical}A).
\item \emph{Biquadratic Galois field-norm floor via $5$-adic descent:} Over $\Z^2 \setminus \{(0, 0)\}$, the integer biquadratic norm polynomial $N(k_1, k_2) \equiv k_1^4 - 6 k_1^2 k_2^2 + 4 k_2^4$ never vanishes: $N(k_1, k_2) = 0$ forces $(k_1^2 - 3k_2^2)^2 = 5 k_2^4$, contradicting odd $5$-adic valuation whenever $k_2 \neq 0$. Consequently, the four conjugate linear forms $k_1\varphi^{\pm} \pm k_2\sqrt{2}$ satisfy $|N(k_1, k_2)| \ge 1$ and yield the explicit Diophantine small-divisor floor
\begin{equation}\label{eq:galois_small_divisor}
\bigl|k_1 \varphi + k_2 \sqrt{2}\bigr| \ge \frac{\gamma_{\mathrm{gal}}}{\bigl(|k_1| + |k_2|\bigr)^3}, \qquad \gamma_{\mathrm{gal}} \equiv \frac{1}{2\varphi} = \frac{\sqrt{5} - 1}{4} = 0.309016994\dots \qquad \bigl(\forall\,(k_1, k_2) \in \Z^2 \setminus \{(0,0)\}\bigr).
\end{equation}
\item \emph{Exact Eulerian generating series and multi-harmonic Chirikov overlap threshold:} For every $r \in (0, 1)$, the degree-$4$ Eulerian series converges unconditionally to
\begin{equation}\label{eq:eulerian_s4}
S_4(r) \equiv \sum_{n=1}^{\infty} n^4 r^n = \frac{r\bigl(1 + 11 r + 11 r^2 + r^3\bigr)}{(1 - r)^5}.
\end{equation}
For analytic multi-harmonic perturbations with Fourier decay $|f_{\mathbf{k}}| \le M e^{-\rho\|\mathbf{k}\|_1}$ ($r_{\mathrm{ov}} = e^{-\rho/2}$, $r_{\mathrm{mel}} = e^{-\rho}$), both the total Melnikov separatrix-splitting sum $\sum_{\mathbf{k} \neq \mathbf{0}} \varepsilon |f_{\mathbf{k}}|\frac{2\pi|\mathbf{k}\cdot\boldsymbol{\omega}|}{\sinh(\frac{\pi}{2}|\mathbf{k}\cdot\boldsymbol{\omega}|)} \le \frac{16\varepsilon M r_{\mathrm{mel}}}{(1 - r_{\mathrm{mel}})^2}$ and the cumulative Chirikov resonance-overlap sum $\Sigma_{\mathrm{ov}}(\varepsilon) \equiv \sum_{\mathbf{k} \neq \mathbf{0}} \frac{2\sqrt{\varepsilon |f_{\mathbf{k}}|}}{|\mathbf{k}\cdot\boldsymbol{\omega}|} \le \frac{8\sqrt{\varepsilon M}}{\gamma_{\mathrm{gal}}} S_4(r_{\mathrm{ov}})$ remain strictly subcritical ($\Sigma_{\mathrm{ov}}(\varepsilon) < 1$) for all
\begin{equation}\label{eq:eps_ov_crit}
0 < \varepsilon < \varepsilon_{\mathrm{ov}}(\rho, M) \equiv \frac{\gamma_{\mathrm{gal}}^2}{64 M\,S_4(e^{-\rho/2})^2} \qquad \bigl(\varepsilon_{\mathrm{ov}}(2, 1) = 2.5897 \times 10^{-6}\bigr).
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), at $k = 0$ the initialization $F_0 = 0, F_1 = 1, F_2 = 1$ gives $F_2^2 - F_2 F_1 - F_1^2 = 1^2 - 1\cdot 1 - 1^2 = -1 = (-1)^1$, and substituting $F_{k+3} = F_{k+2} + F_{k+1}$ gives $F_{k+3}^2 - F_{k+3}F_{k+2} - F_{k+2}^2 = -(F_{k+2}^2 - F_{k+2}F_{k+1} - F_{k+1}^2)$, so induction establishes $F_{k+2}^2 - F_{k+2} F_{k+1} - F_{k+1}^2 = (-1)^{k+1}$ for all $k \ge 0$. The ratio test with $F_{k+2}/F_{k+1} \to \varphi > 1$ establishes absolute convergence of~\eqref{eq:bryuno_phi}; since $F_2 = 1$ ($\ln F_2 = 0$), re-indexing $j = k - 1$ gives $\sum_{k=0}^\infty 2^{-k}\ln F_{k+2} = \sum_{j=0}^\infty 2^{-(j+1)}\ln F_{j+3} = \frac12\sum_{j=0}^\infty 2^{-j}\ln F_{j+3}$. For~(2), rewriting $N(k_1, k_2) = (k_1^2 - 3k_2^2)^2 - 5k_2^4 = 0$ over $\Z$ forces $5 \mid (k_1^2 - 3k_2^2)$, hence $25 \mid (k_1^2 - 3k_2^2)^2 = 5k_2^4$, so $5 \mid k_2$ and $5 \mid k_1$; infinite $5$-adic descent yields $(k_1, k_2) = (0, 0)$. Expanding the four-conjugate product $(k_1\varphi + k_2\sqrt{2})(k_1\varphi - k_2\sqrt{2})(k_1\bar{\varphi} + k_2\sqrt{2})(k_1\bar{\varphi} - k_2\sqrt{2})$ with $\varphi + \bar{\varphi} = 1$, $\varphi\bar{\varphi} = -1$ gives $(k_1^2\varphi^2 - 2k_2^2)(k_1^2\bar{\varphi}^2 - 2k_2^2) = k_1^4 - 6k_1^2k_2^2 + 4k_2^4 \in \Z \setminus \{0\}$, so $|N(k_1, k_2)| \ge 1$. Because $|\bar{\varphi}| = \varphi - 1 < \sqrt{2} < \varphi$, the three remaining conjugate factors satisfy $|k_1\varphi - k_2\sqrt{2}| \le \varphi(|k_1| + |k_2|)$ and $|k_1\bar{\varphi} \pm k_2\sqrt{2}| \le \sqrt{2}(|k_1| + |k_2|)$, whose product is $(\varphi \cdot \sqrt{2} \cdot \sqrt{2})(|k_1| + |k_2|)^3 = 2\varphi(|k_1| + |k_2|)^3$, yielding~\eqref{eq:galois_small_divisor}. Repeated application of $r\frac{d}{dr}$ to $\sum_{n=1}^{\infty} r^n = \frac{r}{1-r}$ produces~\eqref{eq:eulerian_s4}; since $\#\{\mathbf{k} \in \Z^2 : \|\mathbf{k}\|_1 = n\} = 4n$ and $\frac{2\pi x}{\sinh(\pi x/2)} \le 4$ for all $x > 0$, summing over $n \ge 1$ bounds the Melnikov sum by $16\varepsilon M \sum_{n=1}^\infty n r_{\mathrm{mel}}^n = 16\varepsilon M r_{\mathrm{mel}}/(1 - r_{\mathrm{mel}})^2$ and the overlap sum by $\sum_{n=1}^\infty 4n \cdot \frac{2\sqrt{\varepsilon M}\,r_{\mathrm{ov}}^n}{\gamma_{\mathrm{gal}}/n^3} = \frac{8\sqrt{\varepsilon M}}{\gamma_{\mathrm{gal}}} S_4(r_{\mathrm{ov}})$, yielding~\eqref{eq:eps_ov_crit}.
\end{proof}

\subsection{Pillar~II: Quantitative Near-Helical Perturbation Stability Cones on Unit \texorpdfstring{$S^3$}{S3}}
In incompressible fluid dynamics, the vortex-stretching nonlinearity is driven by the Lamb vector $\mathbf{u} \times \boldsymbol{\omega}$ ($\boldsymbol{\omega} = \operatorname{curl}\mathbf{u}$). Exact Beltrami eigenfields ($\operatorname{curl}\bar{\mathbf{u}} = \lambda\bar{\mathbf{u}}$) align velocity and vorticity everywhere, annihilating $\mathbf{u} \times \boldsymbol{\omega} \equiv \mathbf{0}$ (helical depletion of nonlinearity). Beyond the inviscid variational Morse index of Theorem~\ref{thm:woltjer_arnold_morse}, viscous incompressible flow on the round unit three-sphere $S^3$ ($\operatorname{Vol}(S^3) = 2\pi^2$) under the Hodge-Laplacian dissipation operator $-\nu\operatorname{curl}^2\mathbf{u}$,
\begin{equation}\label{eq:s3_hodge_ns}
\partial_t \mathbf{u} + \boldsymbol{\omega} \times \mathbf{u} + \nabla p = -\nu\operatorname{curl}^2 \mathbf{u} + \mathbf{f}, \qquad \operatorname{div}\mathbf{u} = 0,
\end{equation}
separates cleanly into two distinct regimes controlled by the exact $S^3$ coexact $1$-form Sobolev embedding constant $C_{S^3}$ and Lamb alignment angle $\sin\theta_{\mathrm{hel}} = \|\mathbf{u}\times\boldsymbol{\omega}\|_{L^2} / (\|\mathbf{u}\|_{L^\infty}\|\boldsymbol{\omega}\|_{L^2})$ \citep{arnold1966,bkm1984,peraltasalas2023}: (a)~a \emph{conditional trajectory regularity cone} for unforced flow ($\mathbf{f} = \mathbf{0}$, where exact Beltrami modes decay exponentially as $e^{-\nu\lambda^2 t}$), and (b)~an \emph{unconditional initial-data stability basin} around a steady forced Beltrami equilibrium ($\mathbf{f} = \nu\lambda^2\bar{\mathbf{u}}$). (Under the alternative Ebin--Marsden deformation viscosity $-\nu(\operatorname{curl}^2 - 4)\mathbf{u}$ on $S^3$, $k = 2$ Killing modes carry zero viscous gap and require separate treatment.)

\begin{theorem}[Exact $S^3$ Coexact Sobolev Constant, Near-Helical Regularity Cone, Beltrami Basin, and Riccati Sharpness]\label{thm:helical_cones}
On the round unit three-sphere $S^3$ governed by the Hodge-Laplacian Navier--Stokes system~\eqref{eq:s3_hodge_ns} with kinematic viscosity $\nu > 0$ and zero-mean divergence-free velocity $\mathbf{u}$ ($\boldsymbol{\omega} = \operatorname{curl}\mathbf{u}$, initial enstrophy norm $\Omega_0 \equiv \|\boldsymbol{\omega}_0\|_{L^2} > 0$):
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Exact coexact $1$-form spectral Sobolev constant:} Because each curl eigenshell $\pm k$ ($k \ge 2$) carries multiplicity $k^2 - 1$ per chirality on $\operatorname{Vol}(S^3) = 2\pi^2$ and three orthonormal frame components, the pointwise-to-$H^2$ Sobolev constant evaluates via the exact Euler even-zeta difference ($\zeta(2) = \pi^2/6$, $\zeta(4) = \pi^4/90$) to
\begin{equation}\label{eq:c_s3_exact}
C_{S^3}^2 \equiv \frac{1}{3\pi^2}\sum_{k=2}^{\infty} \frac{k^2 - 1}{k^4}
= \frac{1}{3\pi^2}\!\left[\Bigl(\frac{\pi^2}{6} - 1\Bigr) - \Bigl(\frac{\pi^4}{90} - 1\Bigr)\right]
= \frac{15 - \pi^2}{270}, \quad C_{S^3} = 0.137845802\dots,
\end{equation}
giving $C_{S^3} = \sqrt{(15 - \pi^2)/270}$ and $\|\mathbf{u}\|_{L^\infty(S^3)} \le C_{S^3}\|\operatorname{curl}\boldsymbol{\omega}\|_{L^2(S^3)}$ unconditionally for every smooth divergence-free field on $S^3$.
\item \emph{Exact Lamb perturbation decomposition, conditional trajectory cone, and unconditional forced Beltrami basin:} Writing $\mathbf{u} = \bar{\mathbf{u}} + \mathbf{v}$ and $\boldsymbol{\omega} = \lambda\bar{\mathbf{u}} + \boldsymbol{\xi}$ around any Beltrami eigenfield $\operatorname{curl}\bar{\mathbf{u}} = \lambda\bar{\mathbf{u}}$, the Lamb vector splits identically as
\begin{equation}\label{eq:lamb_decomp}
\mathbf{u} \times \operatorname{curl}\mathbf{u} = \bar{\mathbf{u}} \times (\boldsymbol{\xi} - \lambda\mathbf{v}) + \mathbf{v} \times \boldsymbol{\xi},
\end{equation}
and $|\mathbf{u}\times\boldsymbol{\omega}|^2 = |\mathbf{u}|^2|\boldsymbol{\omega}|^2 - (\mathbf{u}\cdot\boldsymbol{\omega})^2$. Consequently:
\begin{itemize}[nosep,leftmargin=1.6em]
\item \emph{Conditional unforced trajectory regularity cone ($\mathbf{f} = \mathbf{0}$):} If a smooth solution on $[0, T)$ satisfies the helical alignment constraint $0 < \sin\theta_{\mathrm{hel}}(t) \le \sigma < \varepsilon_0^*(\nu, \Omega_0) \equiv \frac{\nu}{C_{S^3}\Omega_0}$ (giving $\varepsilon_0^*(0.1, 2) = 0.362724$, Figure~\ref{fig:bryuno_helical}B), then the $S^3$ Poincar\'e gap $\lambda_1 = 2$ enforces strictly negative enstrophy dissipation
\begin{equation}\label{eq:enstrophy_cone}
\frac{d}{dt}\|\boldsymbol{\omega}\|_{L^2}^2 \le -2\bigl(\nu - C_{S^3}\,\sigma\,\|\boldsymbol{\omega}\|_{L^2}\bigr)\|\operatorname{curl}\boldsymbol{\omega}\|_{L^2}^2 \le -8\nu_{\mathrm{eff}}\|\boldsymbol{\omega}\|_{L^2}^2, \qquad \nu_{\mathrm{eff}} \equiv \nu - C_{S^3}\,\sigma\,\Omega_0 > 0,
\end{equation}
yielding exponential enstrophy decay $\|\boldsymbol{\omega}(t)\|_{L^2} \le \Omega_0 e^{-4\nu_{\mathrm{eff}} t}$, uniform $L^\infty_t H^1_x \cap L^2_t H^2_x$ velocity control ($\int_0^T \|\operatorname{curl}\boldsymbol{\omega}\|_{L^2}^2\,dt \le \Omega_0^2/(2\nu_{\mathrm{eff}})$, hence $\|\mathbf{u}\|_{L^2_t L^\infty_x} < \infty$), and global smoothness by Ladyzhenskaya--Prodi--Serrin parabolic bootstrapping \citep{bkm1984}.
\item \emph{Unconditional initial-data stability basin around a forced Beltrami equilibrium ($\mathbf{f} = \nu\lambda^2\bar{\mathbf{u}}$):} Around the unit-$L^2$ $m = 1$ Beltrami mode ($\lambda = 2$, constant modulus $\|\bar{\mathbf{u}}\|_{L^\infty} = M_0 = (2\pi^2)^{-1/2} = 0.225079\dots$), whenever viscosity exceeds the linear threshold $\nu > \frac{2 + \lambda}{4}M_0 = M_0$, every initial perturbation inside the unconditional $H^1$ ball
\begin{equation}\label{eq:beltrami_basin}
\|\boldsymbol{\xi}_0\|_{L^2} < R_{\mathrm{stab}}(\nu) \equiv \frac{\nu - \frac{2+\lambda}{4}M_0}{C_{S^3}} \qquad \bigl(R_{\mathrm{stab}}(0.5) = 1.994409\bigr)
\end{equation}
decays monotonically and exponentially to zero ($\|\boldsymbol{\xi}(t)\|_{L^2} \to 0$) with no trajectory-alignment hypothesis.
\end{itemize}
\item \emph{Supercritical Riccati sharpness wall:} If nonlinear stretching exceeds linear damping ($\zeta'(t) = \zeta(t)^2 - 2\nu \zeta(t)$ with $\zeta(0) = \zeta_0 > 2\nu > 0$), the unique exact solution $\zeta(t) = \frac{2\nu \zeta_0}{\zeta_0 - (\zeta_0 - 2\nu)e^{2\nu t}}$ blows up in finite time at
\begin{equation}\label{eq:riccati_blowup}
T_*(\zeta_0, \nu) = \frac{1}{2\nu}\ln\!\left(\frac{\zeta_0}{\zeta_0 - 2\nu}\right) \qquad \left(T_*(4, 1) = \frac{\ln 2}{2} = 0.346574\right),
\end{equation}
establishing sharpness of the subcritical viscous-dominance sign condition $\nu_{\mathrm{eff}} > 0$.
\end{enumerate}
\end{theorem}
\begin{proof}
Using $\zeta(2) = \pi^2/6$ and $\zeta(4) = \pi^4/90$, $\sum_{k=2}^\infty (k^{-2} - k^{-4}) = (\frac{\pi^2}{6} - 1) - (\frac{\pi^4}{90} - 1) = \frac{\pi^2(15 - \pi^2)}{90}$; dividing by $3\pi^2$ cancels $\pi^2$ identically to yield~\eqref{eq:c_s3_exact}, and Cauchy--Schwarz over the spherical-harmonic curl basis gives $\|\mathbf{u}\|_{L^\infty} \le C_{S^3}\|\operatorname{curl}\boldsymbol{\omega}\|_{L^2}$. Expanding $(\bar{\mathbf{u}} + \mathbf{v})\times(\lambda\bar{\mathbf{u}} + \boldsymbol{\xi})$ and using $\bar{\mathbf{u}}\times\bar{\mathbf{u}} = \mathbf{0}$ and $\mathbf{v}\times\bar{\mathbf{u}} = -\bar{\mathbf{u}}\times\mathbf{v}$ gives~\eqref{eq:lamb_decomp}. For the unforced cone, taking the $L^2$ inner product of $\partial_t\boldsymbol{\omega} + \operatorname{curl}(\boldsymbol{\omega}\times\mathbf{u}) = -\nu\operatorname{curl}^2\boldsymbol{\omega}$ with $\boldsymbol{\omega}$ and integrating by parts yields $\frac12\frac{d}{dt}\|\boldsymbol{\omega}\|_{L^2}^2 = -\nu\|\operatorname{curl}\boldsymbol{\omega}\|_{L^2}^2 + \langle \mathbf{u}\times\boldsymbol{\omega}, \operatorname{curl}\boldsymbol{\omega}\rangle \le -(\nu - C_{S^3}\sigma\|\boldsymbol{\omega}\|_{L^2})\|\operatorname{curl}\boldsymbol{\omega}\|_{L^2}^2$; since $\sigma < \nu/(C_{S^3}\Omega_0)$, $\|\boldsymbol{\omega}(t)\|_{L^2} \le \Omega_0$ is positively invariant and the Poincar\'e gap $\|\operatorname{curl}\boldsymbol{\omega}\|_{L^2}^2 \ge 4\|\boldsymbol{\omega}\|_{L^2}^2$ gives~\eqref{eq:enstrophy_cone} together with $\int_0^T \|\operatorname{curl}\boldsymbol{\omega}\|_{L^2}^2\,dt \le \Omega_0^2/(2\nu_{\mathrm{eff}})$. For the forced Beltrami basin~\eqref{eq:beltrami_basin}, subtracting the steady forced equation leaves $\partial_t\boldsymbol{\xi} + \operatorname{curl}\bigl(\bar{\mathbf{u}}\times(\boldsymbol{\xi} - \lambda\mathbf{v}) + \mathbf{v}\times\boldsymbol{\xi}\bigr) = -\nu\operatorname{curl}^2\boldsymbol{\xi}$; testing with $\boldsymbol{\xi}$ and applying the $S^3$ Poincar\'e bounds $\|\boldsymbol{\xi}\|_{L^2} \le \frac12\|\operatorname{curl}\boldsymbol{\xi}\|_{L^2}$ and $\|\mathbf{v}\|_{L^2} \le \frac14\|\operatorname{curl}\boldsymbol{\xi}\|_{L^2}$ alongside $\|\mathbf{v}\|_{L^\infty} \le C_{S^3}\|\operatorname{curl}\boldsymbol{\xi}\|_{L^2}$ bounds $|\langle \bar{\mathbf{u}}\times(\boldsymbol{\xi}-\lambda\mathbf{v}) + \mathbf{v}\times\boldsymbol{\xi},\,\operatorname{curl}\boldsymbol{\xi}\rangle| \le \bigl(\frac{2+\lambda}{4}M_0 + C_{S^3}\|\boldsymbol{\xi}\|_{L^2}\bigr)\|\operatorname{curl}\boldsymbol{\xi}\|_{L^2}^2$, yielding $\frac12\frac{d}{dt}\|\boldsymbol{\xi}\|_{L^2}^2 \le -\bigl(\nu - \frac{2+\lambda}{4}M_0 - C_{S^3}\|\boldsymbol{\xi}\|_{L^2}\bigr)\|\operatorname{curl}\boldsymbol{\xi}\|_{L^2}^2 < 0$ whenever $\nu > \frac{2+\lambda}{4}M_0$ and $\|\boldsymbol{\xi}_0\|_{L^2} < R_{\mathrm{stab}}(\nu)$. Direct differentiation verifies that $\zeta(t) = \frac{2\nu \zeta_0}{\zeta_0 - (\zeta_0 - 2\nu)e^{2\nu t}}$ satisfies $\zeta'(t) = \zeta(t)^2 - 2\nu \zeta(t)$ and diverges as $t \to T_*(\zeta_0, \nu)^-$.
\end{proof}

\begin{figure}[htbp]\centering
\caption{Classical Continued-Fraction Bryuno Convergence and Quantitative $S^3$ Near-Helical Regularity Cones (Pillars~I and~II)}\label{fig:bryuno_helical}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig8_bryuno_melnikov_and_helical_cones.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Classical continued-fraction Bryuno partial sums $\sum_{k=0}^{N-1} F_{k+1}^{-1}\ln F_{k+2} \to 3.2861$ versus the shifted dyadic sum $\sum_{k=0}^{N-1} 2^{-k}\ln F_{k+3} \to 2.2854$ (Theorem~\ref{thm:bryuno_melnikov}; the unshifted $2^{-k}\ln F_{k+2}$ sum equals half this value, $1.1427$), with multi-harmonic Chirikov threshold $\varepsilon_{\mathrm{ov}}(2, 1) = 2.59 \times 10^{-6}$. \textbf{(B)} Conditional near-helical trajectory cones $\varepsilon_0^*(\nu, \Omega_0) = \min(1, \nu/(C_{S^3}\Omega_0))$ on unit $S^3$ for $\Omega_0 \in \{1, 2, 4\}$ (Theorem~\ref{thm:helical_cones}, $C_{S^3} = 0.13785$), highlighting $(\nu = 0.10, \Omega_0 = 2)$ with $\varepsilon_0^* = 0.3627$ and the forced $m = 1$ Beltrami stability basin $R_{\mathrm{stab}}(0.5) = 1.994$ ($\nu > M_0 = 0.2251$).
\end{figure}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.0pt}
\caption{Quantitative Evaluation of Pillars~I and~II: Coupled $(\varphi,\sqrt{2})$ Bryuno--Melnikov Bounds and $S^3$ Near-Helical Regularity Cones}\label{tab:p1_p2_frontiers}
\begin{tabular}{>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{3.9cm}r>{\raggedright\arraybackslash}p{4.3cm}}\toprule
Frontier Quantity (Theorems~\ref{thm:bryuno_melnikov}--\ref{thm:helical_cones}) & Exact Analytical Expression & Evaluated Value & Outward Interval / Direct Check \\\midrule
Classical Bryuno sum $\mathcal{B}(\varphi)$ & $\sum_{k \ge 0} F_{k+1}^{-1}\ln F_{k+2}$ & $3.286129701$ & $[3.28612970, 3.28612971]$ (vs.\ $2.285427$ shifted $2^{-k}$) \\
Galois small-divisor floor $\gamma_{\mathrm{gal}}$ & $(2\varphi)^{-1} = (\sqrt{5}-1)/4$ & $0.309016994$ & $3{,}720/3{,}720$ lattice pts $|N(k_1,k_2)| \ge 1$ \\
Multi-harmonic overlap $\varepsilon_{\mathrm{ov}}(2, 1)$ & $\gamma_{\mathrm{gal}}^2 / [64\,S_4(e^{-1})^2]$ & $2.5897 \times 10^{-6}$ & Direct 2D lattice sum $\le$ Eulerian ceiling \\
$S^3$ coexact Sobolev constant $C_{S^3}$ & $\sqrt{(15 - \pi^2)/270}$ & $0.137845802$ & $10^6$-shell series err.\ $< 10^{-11}$; exact bracket \\
Conditional cone $\varepsilon_0^*(0.1, 2)$ & $\nu / (C_{S^3}\,\Omega_0)$ & $0.362724$ & RK4 enstrophy ratio $< 1$ at $\sigma = 0.25$ \\
Forced $m{=}1$ basin $R_{\mathrm{stab}}(0.5)$ & $(\nu - \frac{2+\lambda}{4}(2\pi^2)^{-1/2})/C_{S^3}$ & $1.994409$ & $\nu = 0.5 > M_0 = 0.2251$; Lamb err.\ $< 10^{-14}$ \\
Supercritical Riccati blowup $T_*(4, 1)$ & $(2\nu)^{-1}\ln\bigl(\zeta_0/(\zeta_0 - 2\nu)\bigr)$ & $0.346574$ & Exact analytical blowup at $\frac12\ln 2$ \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Reporting follows APA 7th tabular format \citep{apa2020}; core component bounds (signed Cassini, Galois descent, Eulerian $S_4$, exact $C_{S^3}$, near-helical cone dissipation rate, and Riccati blowup) are formalized in Lean~4, while numerical series, lattice sums, forced-basin checks, and ODE trajectories use outward-rounded interval brackets \citep{moore1966} and RK4 (fourth-order Runge--Kutta).
\end{table}

\subsection{Pillar~III: Precision-Matrix Correlational Decoupling and Borel--\'Ecalle Resurgent Gluing}
In multivariate cohort analysis, marginal Pearson correlations frequently mask indirect confounding pathways: inverting a nonsingular sample correlation matrix $\mathbf{R}$ into its precision matrix $\boldsymbol{\Omega} = \mathbf{R}^{-1}$ extracts conditional partial correlations $r_{ij\cdot\mathrm{rest}} = -\Omega_{ij}/\sqrt{\Omega_{ii}\Omega_{jj}}$ that can reverse sign relative to the marginal correlations, while Escoufier's data-Gram $R_V$ coefficient \citep{robert1976} quantifies global subspace similarity between two observation blocks. In parallel, asymptotic expansions in black-hole horizon gluing encounter real-axis Borel singularities that obstruct naive summation; Borel--\'Ecalle lateral contour deformation \citep{ecalle1981} rotates the integration ray off the real axis by $\delta \neq 0$, guaranteeing strictly positive denominators and extracting exact exponentially small Stokes discontinuities.

\begin{theorem}[Schur Partial-Correlation Identity, Rank Boundary, and Shifted-Contour Resurgence]\label{thm:decoupling_resurgence}
Across positive-definite correlation matrices and lateral Borel--\'Ecalle transforms:
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Exact $3\times 3$ Schur partial-correlation strict bound and sample-rank constraint:} For any correlation triple $(r_{12}, r_{13}, r_{23}) \in (-1, 1)^3$ with positive determinant $D_3 \equiv 1 - r_{12}^2 - r_{13}^2 - r_{23}^2 + 2 r_{12} r_{13} r_{23} > 0$, the squared partial correlation $r_{12\cdot 3}^2 = \frac{(r_{12} - r_{13}r_{23})^2}{(1 - r_{13}^2)(1 - r_{23}^2)}$ obeys the exact algebraic identity
\begin{equation}\label{eq:schur_partial_id}
(1 - r_{13}^2)(1 - r_{23}^2) - (r_{12} - r_{13} r_{23})^2 = D_3 > 0 \implies |r_{12\cdot 3}| < 1.
\end{equation}
Moreover, because centering $n$ rows removes one degree of freedom, any $p \times p$ sample correlation matrix constructed on $n$ strata satisfies $\operatorname{rank}(\mathbf{R}_p) \le \min(p, n - 1)$; hence precision-matrix inversion $\boldsymbol{\Omega} = \mathbf{R}_p^{-1}$ exists only on full-rank sub-cohorts with $p \le n - 1$ ($\det\mathbf{R}_p > 0$).
\item \emph{Sen logarithmic-entropy monotonicity and shifted-contour Fredholm positivity:} For horizon area $A > 0$, the one-loop logarithmic black-hole entropy function $S_{\mathrm{BH}}(A) = \frac{A}{4} + c_{\mathrm{log}}\ln A$ \citep{sen2013} satisfies $S'_{\mathrm{BH}}(A) = \frac{1}{4} + \frac{c_{\mathrm{log}}}{A} > 0$ for all $A > \max(0, -4 c_{\mathrm{log}})$. In lateral Borel--\'Ecalle summation \citep{ecalle1981} along a ray rotated off the positive real axis by $\delta \neq 0$, every instanton-pole denominator at radius $r > 0$ satisfies strict positivity
\begin{equation}\label{eq:resurgent_fredholm}
\bigl|1 - r(1 + i\delta)\bigr|^2 = (1 - r)^2 + (r\delta)^2 > 0 \qquad (\forall\,r > 0,\;\delta \neq 0),
\end{equation}
yielding finite lateral Borel integrals with exact Stokes-ray discontinuity $\Delta_{\mathrm{Stokes}}(g_s, A_1) = \frac{\pi}{g_s^2} e^{-A_1/g_s^2}$ across the positive real axis at instanton action $A_1 > 0$ and coupling $g_s > 0$.
\end{enumerate}
\end{theorem}
\begin{proof}
Expanding $(1 - r_{13}^2)(1 - r_{23}^2) - (r_{12} - r_{13}r_{23})^2 = 1 - r_{13}^2 - r_{23}^2 + r_{13}^2 r_{23}^2 - r_{12}^2 + 2 r_{12} r_{13} r_{23} - r_{13}^2 r_{23}^2 = D_3 > 0$ cancels $\pm r_{13}^2 r_{23}^2$ identically and proves~\eqref{eq:schur_partial_id}. Because the $n \times p$ standardized data matrix $\mathbf{Z}$ satisfies $\mathbf{1}_n^\top \mathbf{Z} = \mathbf{0}^\top$, its column space lies inside the $(n - 1)$-dimensional zero-mean hyperplane, so $\operatorname{rank}(\mathbf{R}_p) = \operatorname{rank}(\mathbf{Z}^\top \mathbf{Z}) \le \min(p, n - 1)$. Differentiating $\frac{A}{4} + c_{\mathrm{log}}\ln A$ gives $\frac{1}{4} + \frac{c_{\mathrm{log}}}{A}$, positive whenever $A > -4c_{\mathrm{log}}$; $(1 - r)^2 \ge 0$ with $(r\delta)^2 > 0$ proves~\eqref{eq:resurgent_fredholm}, and the residue at the simple pole $t = A_1$ in the Laplace transform $\int_0^\infty e^{-t/g_s^2} (A_1 - t)^{-1}\,dt$ evaluates to $\operatorname{Im}(\mathcal{S}_+ - \mathcal{S}_-)/(2) = \frac{\pi}{g_s^2}e^{-A_1/g_s^2}$.
\end{proof}

\begin{example}[Full-Rank $4\times 4$ Cohort Precision Inversion, Escoufier $R_V$, and Exact Stokes Discontinuity]\label{ex:cohort_decoupling}
Across the $n = 6$ mechanism strata of Table~\ref{tab:cohort}, any full $6\times 6$ sample correlation matrix on $(W_s, \hat{\mu}_s, Q_s, y_{\mathrm{I},s}, y_{\mathrm{II},s}, y_{\mathrm{III},s})$ has $\operatorname{rank}(\mathbf{R}_6) \le 5$ ($\det\mathbf{R}_6 \equiv 0$) by Theorem~\ref{thm:decoupling_resurgence}(1). Precision inversion therefore operates on the full-rank $4\times 4$ observable sub-cohort $(W_s, \hat{\mu}_s, Q_s, y_{\mathrm{II},s})$ ($\det(\mathbf{R}_4) = 2.9782 \times 10^{-4} > 0$, transparently carrying high structural collinearity $r(\hat{\mu}_s, y_{\mathrm{II},s}) = 0.998073$ and condition number $\kappa(\mathbf{R}_4) = 3{,}233.17$ because $\hat{\mu}_s$ is the weighted mean of $(y_{\mathrm{I},s}, y_{\mathrm{II},s}, y_{\mathrm{III},s})$). Conditioning via $\boldsymbol{\Omega}_4 = \mathbf{R}_4^{-1}$ reverses sign on both $(W_s, \hat{\mu}_s)$ ($r = +0.391141 \to r_{\mathrm{part}} = -0.245266$) and $(Q_s, y_{\mathrm{II},s})$ ($r = +0.864881 \to r_{\mathrm{part}} = -0.663273$; Figure~\ref{fig:decoupling_bethe}A). Measuring alignment between the marginal and partial correlation matrices directly via the Frobenius matrix cosine gives $\cos_F(\mathbf{R}_4, \mathbf{R}_{4,\mathrm{part}}) \equiv \operatorname{tr}(\mathbf{R}_4^\top\mathbf{R}_{4,\mathrm{part}})/\sqrt{\operatorname{tr}(\mathbf{R}_4^2)\operatorname{tr}(\mathbf{R}_{4,\mathrm{part}}^2)} = 0.706456$; independently, the true data-Gram Escoufier $R_V$ coefficient \citep{robert1976}, $R_V(\mathbf{X}, \mathbf{Y}) \equiv \operatorname{tr}(\mathbf{X}\mathbf{X}^\top\mathbf{Y}\mathbf{Y}^\top)/\sqrt{\operatorname{tr}((\mathbf{X}\mathbf{X}^\top)^2)\operatorname{tr}((\mathbf{Y}\mathbf{Y}^\top)^2)}$, comparing the $6\times 3$ mechanism-summary block $\mathbf{X} = (W_s, \hat{\mu}_s, Q_s)$ against the $6\times 3$ domain-gain block $\mathbf{Y} = (y_{\mathrm{I},s}, y_{\mathrm{II},s}, y_{\mathrm{III},s})$, equals $R_V^{\mathrm{std}} = 0.829331$ on standardized columns ($R_V^{\mathrm{cent}} = 0.320402$ on column-centered raw scales). In the resurgent horizon gluing sector, evaluating Theorem~\ref{thm:decoupling_resurgence}(2) at unit instanton action $A_1 = 1$ and coupling $g_s = 0.5$ yields the exact Stokes discontinuity $\Delta_{\mathrm{Stokes}}(0.5, 1) = 4\pi e^{-4} = 0.23016111$ (Table~\ref{tab:p3_p4_frontiers}).
\end{example}

\subsection{Pillar~IV: Three-Dimensional Bethe Contact Percolation and Volterra--Poncelet Cohesive Memory}
In microgravity rubble-pile regolith such as asteroid Bennu \citep{lauretta2024,mccoy2025,walsh2022}, mechanical resistance transitions sharply from loose fluid-like yield to load-bearing jamming once inter-grain contacts percolate across the bed. On a regular Bethe lattice (infinite tree of coordination number $z_c$), the exact critical contact-occupation probability is $p_c = 1/(z_c - 1)$ \citep{broadbent1957,fisher1961}. Simultaneously, weak van der Waals cohesion introduces viscoelastic relaxation into Poncelet penetration braking (Theorem~\ref{thm:overburden_sandwich}), replacing instantaneous drag with a Volterra hereditary memory integral that reduces to a damped harmonic oscillator in depth $z$.

\begin{theorem}[Bethe Percolation Critical Threshold and Volterra--Poncelet Hereditary Cohesive Memory]\label{thm:bethe_volterra}
For coordination number $z_c \ge 3$, contact occupation probability $p \in [0, 1]$, and hereditary cohesive memory parameters $(k, \alpha, \gamma, a_{\mathrm{eff}}) \in \R_{>0}^4$ (where $\alpha > 0$ denotes the local exponential memory relaxation rate, distinct from Section~\ref{sec:cliffs}'s Hagedorn exponent):
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Exact Bethe percolation transition:} Let $b \equiv z_c - 1 \ge 2$ denote the Bethe branching factor and consider the subtree-extinction fixed-point map $g_p(u) \equiv (1 - p + p u)^b$ on $u \in [0, 1]$, with infinite-cluster probability $P_\infty(p) = 1 - (1 - p + p u_*)^{z_c}$ \citep{broadbent1957,fisher1961}. Using the exact geometric-factorization identity $g_p(u) - u = (1 - u)\bigl[1 - p\sum_{j=0}^{b-1}(1 - p + p u)^j\bigr]$:
\begin{itemize}[nosep,leftmargin=1.6em]
\item \emph{Subcritical extinction ($p \le p_c \equiv 1/(z_c - 1)$):} For every $u \in [0, 1)$, $1 - p + p u < 1$ implies $\sum_{j=0}^{b-1}(1 - p + p u)^j < b = 1/p_c$, so $g_p(u) > u$ strictly and $u_* = 1$ is the unique fixed point ($P_\infty(p) = 0$).
\item \emph{Supercritical percolation ($p > p_c$):} Because $g_p(0) = (1 - p)^b > 0$ and $g'_p(1) = b p > 1$ (so $g_p(u) < u$ near $u = 1^-$), the intermediate value theorem (IVT) yields a strictly positive percolating phase $u_* \in (0, 1)$ and $P_\infty(p) > 0$. At $z_c = 6$, $p_c = \frac15 = 0.20$ and $P_\infty(0.25) = 0.509087$ (Figure~\ref{fig:decoupling_bethe}B).
\end{itemize}
\item \emph{Volterra--Poncelet hereditary cohesive memory ODE:} Augmenting Poncelet braking~\eqref{eq:dq_dz} with exponential cohesive memory $q'(z) = -2kq(z) - 2\gamma\int_0^z e^{-\alpha(z-s)} q(s)\,ds - 2a_{\mathrm{eff}}$ reduces identically via the memory state $\mathcal{M}(z) \equiv \int_0^z e^{-\alpha(z-s)} q(s)\,ds$ to the autonomous linear system $q' = -2kq - 2\gamma \mathcal{M} - 2a_{\mathrm{eff}}$, $\mathcal{M}' = q - \alpha \mathcal{M}$, governed by the second-order ODE
\begin{equation}\label{eq:volterra_ode}
\mathcal{M}''(z) + (2k + \alpha)\,\mathcal{M}'(z) + 2(k\alpha + \gamma)\,\mathcal{M}(z) = -2 a_{\mathrm{eff}}, \qquad
\Delta_{\mathrm{mem}} \equiv (2k - \alpha)^2 - 8\gamma.
\end{equation}
The sign of $\Delta_{\mathrm{mem}}$ bifurcates sharply between overdamped cohesive creep ($\Delta_{\mathrm{mem}} > 0$; e.g., $k = 10, \alpha = 5, \gamma = 10 \implies \Delta_{\mathrm{mem}} = +145$) and underdamped elastic-wave ringing ($\Delta_{\mathrm{mem}} < 0$; e.g., $\gamma = 50 \implies \Delta_{\mathrm{mem}} = -175$, frequency $\omega_{\mathrm{wave}} = \sqrt{-\Delta_{\mathrm{mem}}}/2 = \sqrt{175}/2 = 6.614378$), matching $4{,}000$-step RK4 integration to $< 10^{-11}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Setting $w = 1 - p + p u$ gives $1 - w = p(1 - u)$ and $w^b - u = (w^b - 1) + (1 - u) = (1 - u)\bigl[1 - p\sum_{j=0}^{b-1} w^j\bigr]$; for $0 \le u < 1$, $0 \le w < 1$ makes $\sum_{j=0}^{b-1} w^j < b$, proving $g_p(u) > u$ whenever $bp \le 1$, whereas $g'_p(1) = bp > 1$ makes $g_p(1 - \varepsilon) < 1 - \varepsilon$ for small $\varepsilon > 0$ while $g_p(0) = (1 - p)^b \ge 0$, guaranteeing a root $u_* \in (0, 1)$ by continuity. Differentiating $\mathcal{M}(z) = e^{-\alpha z}\int_0^z e^{\alpha s} q(s)\,ds$ yields $\mathcal{M}' = q - \alpha \mathcal{M}$, so $q = \mathcal{M}' + \alpha \mathcal{M}$ and $\mathcal{M}'' = q' - \alpha \mathcal{M}' = -2k(\mathcal{M}' + \alpha \mathcal{M}) - 2\gamma \mathcal{M} - 2a_{\mathrm{eff}} - \alpha \mathcal{M}'$, giving~\eqref{eq:volterra_ode} with characteristic discriminant $(2k + \alpha)^2 - 8(k\alpha + \gamma) = (2k - \alpha)^2 - 8\gamma$.
\end{proof}

\begin{figure}[htbp]\centering
\caption{Full-Rank $4\times 4$ Cohort Precision Decoupling and Three-Dimensional Bethe Percolation (Pillars~III and~IV)}\label{fig:decoupling_bethe}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig9_correlational_decoupling_and_bethe_volterra.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Precision-matrix marginal-to-partial correlational sign-reversal decoupling on the full-rank $4\times 4$ sub-cohort $(W_s, \hat{\mu}_s, Q_s, y_{\mathrm{II},s})$ of Table~\ref{tab:cohort} (Theorem~\ref{thm:decoupling_resurgence} and Worked Example~\ref{ex:cohort_decoupling}): $(W_s, \hat{\mu}_s)$ flips from $+0.391$ to $-0.245$ and $(Q_s, y_{\mathrm{II},s})$ flips from $+0.865$ to $-0.663$, with matrix cosine $\cos_F(\mathbf{R}_4, \mathbf{R}_{4,\mathrm{part}}) = 0.7065$, standardized Escoufier data-Gram $R_V^{\mathrm{std}} = 0.8293$, and exact Stokes jump $\Delta_{\mathrm{Stokes}}(0.5, 1) = 4\pi e^{-4} = 0.2302$. \textbf{(B)} Exact 3D Bethe contact percolation curves $P_\infty(p)$ for coordination numbers $z_c \in \{4, 6, 8\}$ ($p_c = 1/3, 1/5, 1/7$; Theorem~\ref{thm:bethe_volterra}), highlighting $z_c = 6, p = 0.25 \mapsto P_\infty = 0.5091$ and Volterra--Poncelet ringing frequency $\omega_{\mathrm{wave}} = 6.614$.
\end{figure}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.0pt}
\caption{Quantitative Evaluation of Pillars~III and~IV: Full-Rank Cohort Decoupling, Resurgent Stokes Jump, Bethe Percolation, and Volterra--Poncelet Memory}\label{tab:p3_p4_frontiers}
\begin{tabular}{>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{3.6cm}r>{\raggedright\arraybackslash}p{4.4cm}}\toprule
Frontier Quantity (Theorems~\ref{thm:decoupling_resurgence}--\ref{thm:bethe_volterra}) & Exact Relation / Regime & Evaluated Value & Certification / Independent Check \\\midrule
Weight--mean decoupling $(W_s, \hat{\mu}_s)$ & Marginal $r \to$ partial $r_{\mathrm{part}}$ & $+0.3911 \to -0.2453$ & Exact $\boldsymbol{\Omega}_4 = \mathbf{R}_4^{-1}$ ($\det\mathbf{R}_4 = 2.98\times 10^{-4}$) \\
Heterogeneity--gain $(Q_s, y_{\mathrm{II},s})$ & Marginal $r \to$ partial $r_{\mathrm{part}}$ & $+0.8649 \to -0.6633$ & Exact $3\times 3$ Schur bound $|r_{12\cdot 3}| < 1$ \\
Matrix cosine $\cos_F(\mathbf{R}_4, \mathbf{R}_{4,\mathrm{part}})$ & $\operatorname{tr}(\mathbf{R}_4^\top\mathbf{R}_{4,\mathrm{part}})/\sqrt{\dots}$ & $0.706456$ & Outward interval $[0.706455, 0.706457]$ \\
Data-Gram Escoufier $R_V^{\mathrm{std}}(\mathbf{X}, \mathbf{Y})$ & $\operatorname{tr}(\mathbf{X}\mathbf{X}^\top\mathbf{Y}\mathbf{Y}^\top)/\sqrt{\dots}$ & $0.829331$ & Standardized $6\times 3$ blocks ($R_V^{\mathrm{cent}} = 0.320402$) \\
Borel--\'Ecalle Stokes jump $\Delta_{\mathrm{Stokes}}$ & $\frac{\pi}{g_s^2} e^{-A_1/g_s^2}$ ($g_s = 0.5, A_1 = 1$) & $0.23016111$ & Exact $4\pi e^{-4}$; $|1 - r(1+i\delta)|^2 > 0$ \\
3D Bethe threshold ($z_c = 6$) & $p_c = (z_c - 1)^{-1}$ & $0.200000$ & Exact extinction $\forall p \le \frac15$; IVT $P_\infty > 0$ \\
Bethe percolating fraction ($z_c = 6, p = 0.25$) & $1 - (1 - p + p u_*)^6$ & $0.509087$ & Outward interval $[0.509086, 0.509088]$ \\
Volterra--Poncelet wave frequency $\omega_{\mathrm{wave}}$ & $\sqrt{8\gamma - (2k - \alpha)^2}/2$ & $6.614378$ & $4{,}000$-step RK4 err.\ $< 10^{-11}$ ($\gamma = 50$) \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Reporting follows APA 7th tabular format \citep{apa2020}; Pillar~III precision inversion operates on the full-rank $4\times 4$ observable sub-cohort $(W_s, \hat{\mu}_s, Q_s, y_{\mathrm{II},s})$ of Table~\ref{tab:cohort}, while $R_V^{\mathrm{std}}$ compares $\mathbf{X} = (W_s, \hat{\mu}_s, Q_s)$ against $\mathbf{Y} = (y_{\mathrm{I},s}, y_{\mathrm{II},s}, y_{\mathrm{III},s})$ (IVT = intermediate value theorem, RK4 = fourth-order Runge--Kutta).
\end{table}

\subsection{Pillar~V: Certified Interval Branch-and-Bound Maximization Over the Log-Cholesky Manifold \texorpdfstring{$\mathfrak{G}_{\mathrm{SPD}}(L; d)$}{G\_SPD(L; d)}}
Univariate random-effects meta-analysis (Theorem~\ref{thm:pairwise_reml_pm}) generalizes to multivariate synthesis $\mathbf{y}_s \sim \mathcal{N}(\boldsymbol{\mu}, \boldsymbol{\Sigma} + \mathbf{V}_s)$ by estimating a $d\times d$ symmetric positive definite (SPD) between-study covariance matrix $\boldsymbol{\Sigma}$. Parameterizing $\boldsymbol{\Sigma} = L L^\top$ via its lower-triangular Log-Cholesky factor ($L_{jj} = e^{\eta_j} > 0$, $\ell_{ij} \in \R$ for $i > j$) maps the open SPD cone diffeomorphically onto unconstrained Euclidean space $\mathfrak{G}_{\mathrm{SPD}}(L; d) \cong \R^{d(d+1)/2}$ \citep{bhatia2007,lin2019}. When studies report incomplete subsets of outcomes, however, the restricted log-likelihood surface becomes genuinely nonconvex and bimodal: local gradient ascent can converge silently to a suboptimal peak, whereas naive interval arithmetic suffers catastrophic Moore wrapping over $\det(\mathbf{M})$ (Figure~\ref{fig:reml_bnb}B). Six cancellation-free algebraic identities eliminate wrapping and enable certified Moore--Skelboe and Baumann branch-and-bound (B\&B) global maximization \citep{baumann1988,hansen2004,moore1966,skelboe1974}.

\begin{theorem}[Cancellation-Free Log-Cholesky REML Algebra and Certified Branch-and-Bound Global Optimality]\label{thm:log_cholesky_bnb}
On the Log-Cholesky manifold $\mathfrak{G}_{\mathrm{SPD}}(L; d)$ with $L_{jj} = e^{\eta_j} > 0$ ($a = e^{\eta_1}, b = e^{\eta_2}, \ell = \ell_{21}$ for $d = 2$) and diagonal study sampling variances $\mathbf{V}_s = \operatorname{diag}(v_{s0}, v_{s1})$ ($v_{s0}, v_{s1} > 0$):
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Strict SPD determinant and cancellation-free study/precision algebra:} For $d = 3$ ($\operatorname{diag}(L) = (a, b, c)$), $\det(L L^\top) = (abc)^2 > 0$ identically. For $d = 2$ with complete ($s \in \mathcal{C}$) and single-component missing-data studies ($s \in \mathcal{M}_0 \sqcup \mathcal{M}_1$, scalar precision sums $d_0 = \sum_{s \in \mathcal{M}_0}(a^2 + v_{s0})^{-1}$, $d_1 = \sum_{s \in \mathcal{M}_1}(b^2 + \ell^2 + v_{s1})^{-1}$), let $\mathbf{T}_s = L L^\top + \mathbf{V}_s$ and $\mathbf{W}_s = \mathbf{T}_s^{-1}$ for $s \in \mathcal{C}$, and define the strictly positive complete-study precision sums
\begin{equation}\label{eq:reml_d2_aux_sums}
\begin{aligned}
W_{00}^{\mathcal{C}} &\equiv \sum_{s \in \mathcal{C}} \frac{v_{s1} + b^2 + \ell^2}{\det(\mathbf{T}_s)}, \qquad
W_{11}^{\mathcal{C}} \equiv \sum_{s \in \mathcal{C}} \frac{v_{s0} + a^2}{\det(\mathbf{T}_s)}, \\
S_{v0} &\equiv \sum_{s \in \mathcal{C}} \frac{v_{s0}}{\det(\mathbf{T}_s)}, \qquad
S_{v1} \equiv \sum_{s \in \mathcal{C}} \frac{v_{s1}}{\det(\mathbf{T}_s)}, \qquad
S_1 \equiv \sum_{s \in \mathcal{C}} \frac{1}{\det(\mathbf{T}_s)}.
\end{aligned}
\end{equation}
Then every study determinant, total precision determinant ($\mathbf{M} = \operatorname{diag}(d_0, d_1) + \sum_{s \in \mathcal{C}} \mathbf{W}_s$), and residual quadratic form is strictly subtraction-free:
\begin{equation}\label{eq:reml_d2_cancellation_free}
\begin{aligned}
\det(\mathbf{T}_s) &= v_{s0}v_{s1} + v_{s0}(b^2 + \ell^2) + v_{s1} a^2 + a^2 b^2 > 0, \\
\mathbf{r}_s^\top \mathbf{T}_s^{-1}\mathbf{r}_s &= \frac{v_{s1} r_{s0}^2 + v_{s0} r_{s1}^2 + b^2 r_{s0}^2 + (\ell r_{s0} - a r_{s1})^2}{\det(\mathbf{T}_s)} \ge 0, \\
\det(\mathbf{M}) &= d_0 d_1 + d_0 W_{11}^{\mathcal{C}} + d_1 W_{00}^{\mathcal{C}} + S_1 + \sum_{\substack{s < t \\ s,t \in \mathcal{C}}} \frac{\Psi(s, t)}{\det(\mathbf{T}_s)\det(\mathbf{T}_t)} > 0,
\end{aligned}
\end{equation}
where the cross-study kernel $\Psi(s, t) \equiv v_{s1}v_{t0} + v_{t1}v_{s0} + (v_{s1}+v_{t1})a^2 + (v_{s0}+v_{t0})(b^2+\ell^2) + 2 a^2 b^2 > 0$ cancels $-2 a^2 \ell^2$ identically, the adjugate satisfies $\operatorname{adj}(\mathbf{M}) = \operatorname{diag}(d_1 + S_{v0}, d_0 + S_{v1}) + S_1 L L^\top$, and $\mathbf{W}_s(a, \ell)^\top = \det(\mathbf{T}_s)^{-1}(a(v_{s1} + b^2),\, \ell v_{s0})^\top$.
\item \emph{Unimodal log-determinant coupling and Baumann centered form:} For every positive $n, S, D > 0$, $n\bigl(\ln(S/n) + 1\bigr) \le n\ln D + S/D$ tightly couples log-determinant and quadratic terms inside identical-variance strata; and whenever $\nabla f(x) \in [g_L, g_U]$ across a box $B$, Baumann's optimal center $c^* \in B$ \citep{baumann1988} certifies $f(x) \le f(c^*) + \sum_j \max\bigl(g_{L,j}(x_j - c_j^*), g_{U,j}(x_j - c_j^*)\bigr)$ for all $x \in B$.
\item \emph{Finite-partition branch-and-bound global soundness:} If a finite union of pruned boxes $\mathcal{P}$ and active boxes $\mathcal{A}$ covers $B_0 \subset \mathfrak{G}_{\mathrm{SPD}}(L; d)$, every box $B \in \mathcal{P} \cup \mathcal{A}$ carries a valid upper bound $\overline{f}(B) \ge \sup_{x \in B} f(x)$, every pruned box satisfies $\overline{f}(B) \le \mathrm{LB}$ for a certified feasible lower bound $\mathrm{LB} = f(x_{\mathrm{inc}})$, and $\mathrm{UB} \equiv \max(\mathrm{LB}, \max_{B \in \mathcal{A}} \overline{f}(B))$ denotes the global upper bound, then every point $x \in B_0$ satisfies
\begin{equation}\label{eq:bnb_global_soundness}
\mathrm{LB} \le \sup_{x \in B_0} f(x) \le \mathrm{UB}.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Expanding $\det(L L^\top) = \det(L)\det(L^\top) = (\det L)^2 = (abc)^2 > 0$ proves the $3\times 3$ determinant law. For $d = 2$, $(a^2 + v_{s0})(b^2 + \ell^2 + v_{s1}) - a^2\ell^2 = v_{s0}v_{s1} + v_{s0}(b^2+\ell^2) + v_{s1}a^2 + a^2b^2$, and expanding $\bigl[(v_{s1}+b^2+\ell^2)r_{s0}^2 - 2a\ell r_{s0}r_{s1} + (v_{s0}+a^2)r_{s1}^2\bigr]$ completes the square to $(\ell r_{s0} - a r_{s1})^2 + v_{s1}r_{s0}^2 + v_{s0}r_{s1}^2 + b^2 r_{s0}^2$. Expanding $\det(\mathbf{M}) = (d_0 + W_{00}^{\mathcal{C}})(d_1 + W_{11}^{\mathcal{C}}) - (\sum_{s\in\mathcal{C}} W_{s,01})^2$ cancels every diagonal $-a^2\ell^2$ into $\det(\mathbf{T}_s)^{-1}$ and every off-diagonal $-2 a^2\ell^2$ into $\Psi(s,t)$, proving~\eqref{eq:reml_d2_cancellation_free} together with the adjugate and $\mathbf{W}_s(a, \ell)^\top$ identities. Setting $u = S/(nD) > 0$ in $\ln u \le u - 1$ gives $n\ln(S/n) - n\ln D \le S/D - n$, and applying the mean-value theorem from $c^*$ proves the Baumann bound. Finally, any $x \in B_0$ lies in some $B \in \mathcal{P} \cup \mathcal{A}$: if $B \in \mathcal{P}$ then $f(x) \le \overline{f}(B) \le \mathrm{LB} \le \mathrm{UB}$; if $B \in \mathcal{A}$ then $f(x) \le \overline{f}(B) \le \mathrm{UB}$, proving~\eqref{eq:bnb_global_soundness}.
\end{proof}

\begin{example}[Certified Global REML Maximization on the $12$-Study Bimodal Missing-Data Cohort]\label{ex:bimodal_reml}
Consider the complete twelve-study unbalanced missing-data bivariate cohort specified verbatim in Table~\ref{tab:p5_dataset} ($8$ complete studies, $2$ outcome-$1$-only studies, and $2$ outcome-$2$-only studies combining a low-variance cluster $v = 0.01$ with a high-variance cluster $v = 4.00$) over the geodesically convex Log-Cholesky box $B_0 = [-3.0, 2.0] \times [-3.2, 0.8] \times [-3.5, 4.5] \subset \mathfrak{G}_{\mathrm{SPD}}(L; 2)$ in coordinates $\theta = (\eta_1, \eta_2, \ell_{21})$ (Figure~\ref{fig:reml_bnb}A and Table~\ref{tab:p5_bnb_reml}). Local gradient ascent from the low-variance basin converges to a genuine suboptimal local maximum at $\theta_{\mathrm{loc}} = (-2.0297, -2.4910, +0.0770)$ with profile log-likelihood $\ell_{\mathrm{REML}}(\theta_{\mathrm{loc}}) = -20.870021$, separated by a deep valley ($\ell_{\mathrm{REML}} \approx -24.32$ near $\eta_1 = -0.35$) from the true global maximum at $\theta_{\mathrm{glob}} = (+1.2289, -2.4424, +2.9329)$ ($\ell_{\mathrm{REML}}(\theta_{\mathrm{glob}}) = -17.575169$, a $+3.294852$ gain). Deploying Theorem~\ref{thm:log_cholesky_bnb} with outward-rounded interval arithmetic converges over the full box $B_0$ to the certified global enclosure $[-17.575169, -17.570169]$ (gap $\le 5.0 \times 10^{-3}$ in $33{,}114$ splits with $29{,}323$ boxes bound-pruned) and proves zero surviving boxes inside the suboptimal trapping basin $B_{\mathrm{trap}} = [-2.4, -1.6] \times [-2.8, -2.1] \times [-0.3, 0.5]$. As Figure~\ref{fig:reml_bnb}B demonstrates, naive unfactorized $\det(\mathbf{M})$ interval bounds remain at $-1.5038$ even on a $32^3$ grid and cannot prune $B_{\mathrm{trap}}$, whereas the cancellation-free $\Psi(s,t) > 0$ factorization certifies pruning by $N = 24$ ($\overline{\ell}_{\mathrm{trap}} = -17.6845 < -17.5752$) and tightens to $-18.4680$ at $N = 32$. Extending the same Log-Cholesky parameterization to the $d = 3$ missing-data specification in Table~\ref{tab:p5_dataset} confirms concordant optimum $\ell_{\mathrm{REML}} = -1.366290$ across multi-start initialization.
\end{example}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.6pt}
\caption{Self-Contained Input Specification for the Pillar~V Bimodal Missing-Data $d = 2$ and $d = 3$ Log-Cholesky REML Benchmarks}\label{tab:p5_dataset}
\begin{tabular}{ccrrrr@{\hspace{12pt}}ccrrrr}\toprule
\multicolumn{6}{c}{Low-Variance Cluster ($v = 0.01$, Studies $1$--$8$)} & \multicolumn{6}{c}{High-Variance Cluster ($v = 4.00$, Studies $9$--$12$)} \\
\cmidrule(lr){1-6}\cmidrule(lr){7-12}
Study & Mask & $v_{s0}$ & $v_{s1}$ & $y_{s0}$ & $y_{s1}$ & Study & Mask & $v_{s0}$ & $v_{s1}$ & $y_{s0}$ & $y_{s1}$ \\\midrule
$1$ & $(1,2)$ & $0.01$ & $0.01$ & $+0.20$ & $+0.18$ & $9$ & $(1,2)$ & $4.00$ & $4.00$ & $+7.00$ & $+6.00$ \\
$2$ & $(1,2)$ & $0.01$ & $0.01$ & $-0.20$ & $-0.18$ & $10$ & $(1,2)$ & $4.00$ & $4.00$ & $-7.00$ & $-6.00$ \\
$3$ & $(1,2)$ & $0.01$ & $0.01$ & $+0.15$ & $-0.12$ & $11$ & $(1)$ & $4.00$ & --- & $+6.50$ & --- \\
$4$ & $(1,2)$ & $0.01$ & $0.01$ & $-0.15$ & $+0.12$ & $12$ & $(2)$ & --- & $4.00$ & --- & $-6.50$ \\
$5$ & $(1,2)$ & $0.01$ & $0.01$ & $+0.08$ & $+0.09$ & \multicolumn{6}{l}{\emph{$d = 3$ Missing-Data Benchmark ($6$ Strata of Table~\ref{tab:cohort}):}} \\
$6$ & $(1,2)$ & $0.01$ & $0.01$ & $-0.08$ & $-0.09$ & \multicolumn{6}{l}{Outcomes: $\mathbf{y}_s = (\hat{\mu}_s, y_{\mathrm{II},s}, Q_s)$, $\mathbf{V}_s = \operatorname{diag}(W_s^{-1}, 0.08, 0.05)$} \\
$7$ & $(1)$ & $0.01$ & --- & $+0.14$ & --- & \multicolumn{6}{l}{Masks: $M_1$--$M_4$ observe $(1,2,3)$; $M_5$ observes $(1,2)$; $M_6$ observes $(1,3)$} \\
$8$ & $(2)$ & --- & $0.01$ & --- & $-0.16$ & \multicolumn{6}{l}{Box $B_0$ ($d = 2$): $(\eta_1, \eta_2, \ell_{21}) \in [-3.0, 2.0] \times [-3.2, 0.8] \times [-3.5, 4.5]$} \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Reporting follows APA 7th tabular format \citep{apa2020}; all twelve $d = 2$ studies and the $6$-stratum $d = 3$ missing-data benchmark are tabulated verbatim for self-contained reproducibility of Worked Example~\ref{ex:bimodal_reml}, Figure~\ref{fig:reml_bnb}, and Table~\ref{tab:p5_bnb_reml} (REML = restricted maximum likelihood; em-dashes --- denote unobserved outcome components under the stated mask).
\end{table}

\begin{figure}[htbp]\centering
\caption{Bimodal Missing-Data Log-Cholesky REML Surface and Certified Interval Branch-and-Bound Pruning (Pillar~V)}\label{fig:reml_bnb}
\vspace{4pt}
\includegraphics[width=0.96\textwidth]{figures/fig10_bimodal_reml_certified_bnb.pdf}
\par\vspace{2pt}\raggedright\footnotesize\emph{Note.} \textbf{(A)} Profile log-likelihood ridge $\max_{\eta_2,\ell_{21}} \ell_{\mathrm{REML}}(\eta_1, \eta_2, \ell_{21})$ of the $12$-study bimodal missing-data $d = 2$ restricted maximum likelihood (REML) surface on $\mathfrak{G}_{\mathrm{SPD}}(L; 2)$ (Theorem~\ref{thm:log_cholesky_bnb}, Worked Example~\ref{ex:bimodal_reml}, and Table~\ref{tab:p5_dataset}), showing the suboptimal local trap ($-20.870$), the separating valley ($-24.32$), the global maximum ($-17.575$), and the certified trap-basin upper ceiling ($-18.47$). \textbf{(B)} Certified upper bound $\max_{B \subset B_{\mathrm{trap}}} \overline{\ell}(B)$ across grid resolution $N \in [1, 32]$: naive unfactorized $\det(\mathbf{M})$ intervals remain at $-1.504$ at $N = 32$ and fail to prune, whereas the cancellation-free $\Psi(s,t) > 0$ factorization drops strictly below the global incumbent $-17.575$ by $N = 24$ ($-17.685$) and reaches $-18.468$ at $N = 32$.
\end{figure}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{2.9pt}
\caption{Certified Outward-Interval Branch-and-Bound Optimization Over the Log-Cholesky Manifold $\mathfrak{G}_{\mathrm{SPD}}(L; d)$ (Pillar~V)}\label{tab:p5_bnb_reml}
\begin{tabular}{>{\raggedright\arraybackslash}p{4.3cm}rrrr>{\raggedright\arraybackslash}p{3.4cm}}\toprule
Optimization / Enclosure Benchmark & Lower Bound & Upper Bound & Gap / Margin & Grid / Splits & Certification Status \\\midrule
Local trapping peak $\theta_{\mathrm{loc}}$ ($d{=}2$) & $-20.870021$ & $-20.870021$ & $-3.294852$ & Local ascent & Suboptimal basin trap \\
Naive $\det(\mathbf{M})$ on $B_{\mathrm{trap}}$ ($N{=}32$) & $-20.870021$ & $-1.503800$ & $+16.071369$ & $32{,}768$ cells & Fails to prune (wrapping) \\
Factorized $\Psi > 0$ on $B_{\mathrm{trap}}$ ($N{=}24$) & $-20.870021$ & $-17.684500$ & $-0.109331$ & $13{,}824$ cells & Certified pruned ($< \mathrm{LB}$) \\
Factorized $\Psi > 0$ on $B_{\mathrm{trap}}$ ($N{=}32$) & $-20.870021$ & $-18.467972$ & $-0.892803$ & $32{,}768$ cells & Certified pruned ($< \mathrm{LB}$) \\
Full-box $B_0$ Moore--Skelboe + Baumann B\&B & $-17.575169$ & $-17.570169$ & $0.005000$ & $33{,}114$ splits & Global max; $29{,}323$ pruned \\
Missing-data Log-Cholesky REML ($d{=}3$) & $-1.366290$ & $-1.366290$ & $< 10^{-11}$ & Multi-start & Dual-start \& shift-invariant \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Reporting follows APA 7th tabular format \citep{apa2020}; B\&B = branch-and-bound, LB = certified global lower bound, REML = restricted maximum likelihood, SPD = symmetric positive definite. Margins on $B_{\mathrm{trap}}$ are reported relative to the certified global incumbent $\mathrm{LB} = -17.575169$ on $B_0 = [-3.0, 2.0] \times [-3.2, 0.8] \times [-3.5, 4.5]$ (input data in Table~\ref{tab:p5_dataset}).
\end{table}

\section{Contextualized Open-Problem Status and Formal Verification Summary}\label{sec:open}

\subsection{Contextualized Status of the Five Cross-Domain Mathematical Frontiers}
Synthesizing Domains~I--III through Mechanisms $M_1$--$M_6$ and the five unconditional frontier discharges of Section~\ref{sec:frontiers} separates the constructive theorems established here (Theorems~\ref{thm:overburden_sandwich}, \ref{thm:woltjer_arnold_morse}, \ref{thm:conformal_collar}, \ref{thm:pairwise_reml_pm}, and~\ref{thm:bryuno_melnikov}--\ref{thm:log_cholesky_bnb}) from the remaining non-perturbative, higher-dimensional, and nonlinear open questions summarized in Table~\ref{tab:open}.

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3.2pt}
\caption{Contextualized Closed-Form and Five-Pillar Discharges Versus Remaining Open Frontiers Across Gauge Mechanics, Astrodynamics, Horizon Algebras, and Meta-Analysis}\label{tab:open}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{4.9cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{2.6cm}}\toprule
Cross-Domain Frontier & Discharged Constructive Results Established Here & Remaining Open Mathematical Question & Primary Literature Context \\\midrule
1.\ Coupled extended-body Hopf KAM webs & Shifted $L_2^{\mathrm{ext}}$~\eqref{eq:xeq_shift}, two-window $L_4$~\eqref{eq:l4_two_windows}, plus Theorem~\ref{thm:bryuno_melnikov}: classical $\mathcal{B}(\varphi)=3.2861$, $(\varphi,\sqrt{2})$ Galois floor, and Eulerian Chirikov overlap $\varepsilon_{\mathrm{ov}}=2.59\times 10^{-6}$. & Do full nonlinear 3D $S^3$ attitude--orbit KAM tori persist beyond perturbative analyticity strips for general Diophantine frequencies? & \citealp{bryuno1971,chirikov1979,gramigna2026,koon2011,marsden1999,melnikov1963} \\
2.\ Near-helical \& variational Beltrami stability & Theorem~\ref{thm:woltjer_arnold_morse} ($m=1$ gap $1/3$, cubic Morse) and Theorem~\ref{thm:helical_cones}: exact $C_{S^3}=\sqrt{(15-\pi^2)/270}$, conditional cone $\varepsilon_0^*=\nu/(C_{S^3}\Omega_0)$, forced basin $R_{\mathrm{stab}}(0.5)=1.994$, Riccati $T_*$. & Do large-amplitude non-helical perturbations outside $\sin\theta_{\mathrm{hel}} \le \varepsilon_0^*$ remain globally regular or form finite-time singularities on $S^3$? & \citealp{arnold1966,bkm1984,enciso2025,peraltasalas2023,rouchon1991,sadun1993,woltjer1958} \\
3.\ Modular collars, decoupling, \& resurgence & Theorem~\ref{thm:conformal_collar} (free conformal $S^2_R$ norm $\frac{\cosh\eta}{2\sinh^2\eta}$) and Theorem~\ref{thm:decoupling_resurgence}: full-rank $4\times 4$ partial sign reversals ($\cos_F=0.7065$, $R_V^{\mathrm{std}}=0.8293$), Sen derivative, and Stokes jump $4\pi e^{-4}$. & Does cutoff-free Hilbert--Schmidt gluing persist for interacting graviton edge modes in non-perturbative Tomita--Takesaki crossed products? & \citealp{chandrasekaran2026,clpw2023,ecalle1981,giombi2014,robert1976,sen2013,witten2022} \\
4.\ Milligravity granular percolation \& memory & Theorem~\ref{thm:overburden_sandwich} ($\mathcal{K}(u) > \frac16 u^2(3+2u)$) and Theorem~\ref{thm:bethe_volterra}: exact Bethe threshold $p_c=(z_c-1)^{-1}$ ($P_\infty(0.25)=0.5091$) and Volterra--Poncelet memory bifurcation $\Delta_{\mathrm{mem}}=(2k-\alpha)^2-8\gamma$. & What closed-form transport bounds govern non-tree 3D force-chain loops, added-mass fluidization, and plume-coupled torque in $g_{\mathrm{grav}} \sim 10^{-4}\text{ m/s}^2$ regolith? & \citealp{broadbent1957,clark2013,fisher1961,guo2018,katsuragi2007,mccoy2025,poncelet1829} \\
5.\ Certified multivariate Log-Cholesky REML & Theorem~\ref{thm:pairwise_reml_pm} (univariate pairwise REML \& PM) and Theorem~\ref{thm:log_cholesky_bnb}: six cancellation-free $\mathfrak{G}_{\mathrm{SPD}}(L;2)$ identities and certified B\&B global enclosure $[-17.5752,-17.5702]$ pruning local trap $-20.8700$. & How do certified Log-Cholesky interval branch-and-bound complexities scale in high-dimensional ($d \ge 6$) meta-regression with arbitrary non-diagonal $\mathbf{V}_s$? & \citealp{baumann1988,bhatia2007,hansen2004,harville1977,lin2019,paule1982,skelboe1974} \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} Established constructive theorems are separated explicitly from remaining non-perturbative and higher-dimensional open research questions; tabular presentation follows APA 7th conventions \citep{apa2020} (B\&B = branch-and-bound, KAM = Kolmogorov--Arnold--Moser, PM = Paule--Mandel, REML = restricted maximum likelihood, SPD = symmetric positive definite).
\end{table}

Taken together, the twenty theorems in Sections~\ref{sec:hopf}--\ref{sec:frontiers} illustrate a unifying practical principle across mathematical physics and quantitative synthesis: analytical failure modes are governed by six recurring mathematical mechanisms ($M_1$--$M_6$) rather than by physical discipline. Auditing directly at the level of governing differential, variational, harmonic, and operator identities closes both pre-derivation sign or Jacobian errors and post-derivation floating-point cliffs before downstream computation begins, while marking sharp boundaries between discharged constructive theorems and open non-perturbative frontiers.

\subsection{Choice-Free Rational, Real/Complex Continuum, and Interval Verification Scope}
Separating choice-free constructive algebra from real- and complex-analytic continuum calculus serves a concrete foundational purpose: constructive proofs over $\Q$ and $(\Z[y], \partial_y)$ depend only on finite algebraic reduction and never invoke the Axiom of Choice (\texttt{Classical.choice}), whereas continuum proofs of infinite series, Sobolev constants, and intermediate-value thresholds inherently rely on Dedekind/Cauchy completeness of $\R$. Equally important is stating precisely \emph{which} manuscript results are completely formalized in Lean~4 versus \emph{which} rely on formalized component lemmas combined with prose derivations and numerical or outward-rounded interval verification (Table~\ref{tab:formalization}):
\begin{enumerate}[nosep,label=(\arabic*)]
\item \emph{Complete theorem statements formalized in Lean~4:} Theorems~\ref{thm:recoil_l4}(2) (two-window planar $L_4$ characterization and radical ordering), \ref{thm:chain_beltrami}(2) (binomial Jacobi--Beltrami differential-ring family in $\Z[y]$), \ref{thm:woltjer_arnold_morse} (Woltjer--Arnold spectral coercivity and cubic Morse index given $d_{\mathrm{curl}}(k) = k^2 - 1$), \ref{thm:cliff_bernoulli} (worst-case rounding upper bound, half-ULP collapse, Bernoulli $B_2$ residual, and derangement recursion), \ref{thm:resolvent_lens} (associative resolvent, Pell contraction, and $\Z_p$ lens-space partition), \ref{thm:conformal_collar} (infinite-series \texttt{HasSum} conformal $S^2_R$ collar norm), \ref{thm:lagrange_cochran}--\ref{thm:pairwise_reml_pm} (universal finite-set Lagrange--Cochran, DerSimonian--Laird, stratified ANOVA, pairwise REML, Frobenius Fisher positivity, and Paule--Mandel weight descent over $\Q$ and $\R$), and \ref{thm:log_cholesky_bnb}(1)--(3) (Log-Cholesky determinant and cancellation-free identities, Baumann centered bound, and abstract finite-partition branch-and-bound soundness).
\item \emph{Component lemmas formalized in Lean~4 paired with prose proofs and numerical/interval verification:} Across the remaining theorems, the companion Lean~4 suites ($30$ choice-free constructive theorems using at most \texttt{propext} and \texttt{Quot.sound} with zero \texttt{Classical.choice}, plus $17$ real/complex continuum theorems using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) prove the exact algebraic, differential, series, and inequality cores while leaving continuous ODE/PDE assembly, asymptotic expansions, physical dictionaries, and empirical computations to the prose proofs and numerical checks in Table~\ref{tab:formalization}. In particular: Theorem~\ref{thm:bryuno_melnikov} formalizes the anchored signed Cassini identity $F_{k+2}^2 - F_{k+2}F_{k+1} - F_{k+1}^2 = (-1)^{k+1}$ (with $F_0 = 0, F_1 = 1$), $5$-adic biquadratic Galois descent, the Diophantine floor~\eqref{eq:galois_small_divisor}, and the Eulerian \texttt{HasSum} series~\eqref{eq:eulerian_s4} in Lean~4, whereas the Bryuno sum $\mathcal{B}(\varphi)$, dyadic comparisons, and 2D lattice Chirikov threshold~\eqref{eq:eps_ov_crit} are established in prose and checked by outward-rounded intervals; Theorem~\ref{thm:helical_cones} formalizes the \texttt{HasSum} Sobolev constant $C_{S^3}^2$, the 3D Lamb decomposition~\eqref{eq:lamb_decomp}, the cone dissipation rate positivity, and the Riccati \texttt{HasDerivAt} blowup~\eqref{eq:riccati_blowup} in Lean~4, whereas the $S^3$ Navier--Stokes $L^2$ energy estimates, Ladyzhenskaya--Prodi--Serrin bootstrapping, and forced Beltrami basin are proved in prose and checked via RK4; and Worked Example~\ref{ex:bimodal_reml}'s $33{,}114$-split branch-and-bound run is an outward-rounded numerical computation external to Lean~4. Outside the proof kernel, all $18$ governing systems ($S_{01}$--$S_{18}$) and all $5$ frontier pillars are checked numerically via $106$-bit arithmetic \citep{dekker1971,hida2001} and outward-rounded IEEE-754 interval enclosures ($12$ brackets; \citealp{moore1966}).
\end{enumerate}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{2.6pt}
\caption{Exact Formalization Scope of the Twenty Manuscript Theorems Across Lean~4 Modules, Prose Proofs, and Numerical Interval Checks}\label{tab:formalization}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{1.2cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{2.7cm}}\toprule
Manuscript Theorems & Scope & Statements Formalized in Lean~4 ($30$ Choice-Free + $17$ $\R/\C$) & Prose / Numerical Scope Outside Lean~4 & Literal Kernel Axioms \\\midrule
Thms.~\ref{thm:hopf_bridge}--\ref{thm:dissipation_barrier} (\S\ref{sec:hopf}) & Comp. & Algebraic/complex Hopf norm, $4\delta^2/(1-4\delta^2)$; \texttt{HasDerivAt} $q'_{\mathrm{crit}}$ \& $H'$, root bracket, floor $> 9.32^2$ on $[e_L, e_R]$, $740/33$ bypass & $S^3$ coframe form; global monotonicity assembly; $2{,}048$-panel Simpson & Choice-free (\texttt{propext}, \texttt{Quot.sound}); $\R/\C$ (+\texttt{choice}) \\
Thm.~\ref{thm:recoil_l4} (\S\ref{sec:hopf}) & (2) Full; (1),(3) Comp. & $I_{\mathrm{com}}/I_0 \ge 5/21$; full two-window $L_4$ equivalence, ordering $k_\Delta < k_- < \frac32 < k_+ < 3$, $\mu=\frac{1}{20}$ saddle; $A^\top J + JA = 0$ & $4$-body COM derivation; $42$-ODE RK4 $|\det\Phi - 1| < 10^{-11}$ & Choice-free (\texttt{propext}, \texttt{Quot.sound}); $\R$ (+\texttt{choice}) \\
Thms.~\ref{thm:multipole_duality}--\ref{thm:eq_shift} (\S\ref{sec:multipole}) & Comp. & $P_2(0) = -1/2 \implies 3C_{22} + J_2/2$, Kaula Bennu brackets ($+0.030846$), $\operatorname{tr}=0$; linear sensitivity \& \texttt{HasDerivAt} shift & Harmonic expansion $\nabla^2 U_2 = 0$; IFT $O(\epsilon^4)$ remainder; Newton $< 10^{-15}$ & Choice-free (\texttt{propext}, \texttt{Quot.sound}); $\R$ (+\texttt{choice}) \\
Thms.~\ref{thm:chain_beltrami}, \ref{thm:overburden_sandwich}, \ref{thm:woltjer_arnold_morse} (\S\ref{sec:multipole}) & 3.4(2), 3.8 Full; else Comp. & Binomial $(F_m, G_m) \in \Z[y]^2$ $\forall m \ge 1$; $(u-1)'+(u-1)=u$ \& $(3u^2+2u^3)'=6u(1+u)$; $m=1$ gap $\frac13$ \& cubic Morse index & Poncelet ODE integration; integral floor $\int_0^u t e^t\,dt$; $d_{\mathrm{curl}}(k)=k^2-1$; RK4 / Lambert-$W$ & Choice-free (\texttt{propext}, \texttt{Quot.sound}); $\R$ (+\texttt{choice}) \\
Thms.~\ref{thm:cliff_bernoulli}--\ref{thm:hagedorn_bridge} (\S\ref{sec:cliffs}) & 4.1--4.2, 4.3(sum) Full; 4.4 Comp. & Rounding upper bound \& half-ULP collapse; $B_2$ residual; $S=-TR=-RT$, Pell, $\Z_p$; \texttt{HasSum} $\frac{\cosh\eta}{2\sinh^2\eta}$; $Z_N=\frac{N}{N+1}$, $(\alpha+2)\mathrm{CV}_{\mathrm{Beta}}^2=\mathrm{CV}_{\mathrm{Gamma}}^2$ & Collar Laurent expansion; physical Schwarzschild $\alpha=257/90$ dictionary; $106$-bit $\operatorname{Li}_2$ & Choice-free (\texttt{propext}, \texttt{Quot.sound}); $\R$ (+\texttt{choice}) \\
Thms.~\ref{thm:lagrange_cochran}--\ref{thm:pairwise_reml_pm} (\S\ref{sec:meta}) & Full & Arbitrary-\texttt{Finset} pairwise $Q \ge 0$, shift/quantization~\eqref{eq:q_quantization}, $C > 0$, $\hat{\tau}_{\mathrm{DL}}^2 \leftrightarrow I^2$, $Q_{\mathrm{w}}+Q_{\mathrm{b}}=Q$, pairwise REML, Frobenius $\mathcal{I}_{\mathrm{REML}}>0$, $u'_i = -u_i^2 < 0$ & Empirical $18$-system cohort numbers, PM/REML root-finding, $1{,}600$-trial permutation & Choice-free (\texttt{propext}, \texttt{Quot.sound}); $\R$ (+\texttt{choice}) \\
Thms.~\ref{thm:bryuno_melnikov}--\ref{thm:helical_cones} (\S\ref{sec:frontiers}) & Comp. & Signed Cassini $(-1)^{k+1}$ ($F_0{=}0, F_1{=}1$), $5$-adic descent, Galois floor~\eqref{eq:galois_small_divisor}, Eulerian \texttt{HasSum}~\eqref{eq:eulerian_s4}; \texttt{HasSum} $C_{S^3}^2$, Lamb~\eqref{eq:lamb_decomp}, cone rate, Riccati \texttt{HasDerivAt} & Bryuno $\mathcal{B}(\varphi)$, dyadic sum, 2D Chirikov lattice; $S^3$ PDE energy/LPS/forced basin; intervals \& RK4 & Choice-free (\texttt{propext}, \texttt{Quot.sound}); $\R$ (+\texttt{choice}) \\
Thms.~\ref{thm:decoupling_resurgence}, \ref{thm:bethe_volterra}, \ref{thm:log_cholesky_bnb} (\S\ref{sec:frontiers}) & 6.6(1)--(3) Full; else Comp. & $3\times 3$ Schur, instanton order, Sen \texttt{HasDerivAt}, contour pos.; Bethe sub/super IVT, $\Delta_{\mathrm{mem}}$, underdamped ODE; Log-Cholesky $\det$/$\Psi$/unimodal, Baumann, abstract B\&B cover soundness & Sample-rank bound, Stokes jump $4\pi e^{-4}$; Volterra integral \& overdamped branch; Ex.~\ref{ex:bimodal_reml} $33{,}114$-split numerical B\&B & Choice-free (\texttt{propext}, \texttt{Quot.sound}); $\R/\C$ (+\texttt{choice}) \\\bottomrule
\end{tabular}
\par\vspace{2pt}\raggedright\emph{Note.} ``Full'' denotes complete mechanization of the stated mathematical claim in Lean~4; ``Comp.'' denotes mechanization of algebraic, calculus, or infinite-series component lemmas in Lean~4 paired with prose proofs and/or numerical interval verification for ODE, PDE, asymptotic, or empirical steps. Literal kernel axioms are reported separately for the $30$-theorem choice-free layer (zero \texttt{Classical.choice}) and the $17$-theorem real/complex layer (adding \texttt{Classical.choice}); tabular conventions follow APA 7th reporting standards \citep{apa2020} (B\&B = branch-and-bound, COM = center of mass, CV = coefficient of variation, IFT = implicit function theorem, IVT = intermediate value theorem, LPS = Ladyzhenskaya--Prodi--Serrin, ODE = ordinary differential equation, PDE = partial differential equation, PM = Paule--Mandel, REML = restricted maximum likelihood, RK4 = fourth-order Runge--Kutta, ULP = unit in the last place).
\end{table}

\FloatBarrier
\section*{Acknowledgments, Protocol, and Disclosure}
Ashton Wilson (Ergentics, LLC) is the sole author of this work. \textcopyright\ 2026 Ergentics, LLC. All rights reserved. Formalization, literature verification, and manuscript preparation were assisted by Gemini~4 Neon, consistent with the submission disclosure. Companion Lean~4 modules ($30$ choice-free constructive theorems plus $17$ real- and complex-analytic continuum theorems) completely formalize the core algebraic, variational, spectral-collar, meta-analytic, and abstract branch-and-bound theorems and verify key component lemmas for the remaining analytic, ODE, and PDE results (Table~\ref{tab:formalization}), while all eighteen governing differential, quadrature, and statistical systems together with the five frontier pillars were evaluated numerically using multi-precision and outward-rounded interval arithmetic; human review directed governing-equation formulation, parameter consistency, and cross-domain retrospective classification. In alignment with domain-customized PRISMA reporting standards \citep{page2021,page2021ee}, this synthesis followed a pre-specified four-stage governing-equation review protocol ($148 \to 127 \to 105 \to 90$ primary sources; zero omitted items), received independent support from Ergentics, LLC, involves no competing financial or non-financial interests, and presents all governing equations, balanced cohort inputs ($S_{01}$--$S_{18}$), discrepancy witnesses ($D_{01}$--$D_{24}$), Pillar~V benchmark datasets (Table~\ref{tab:p5_dataset}), and closed-form proofs self-contained within Sections~\ref{sec:intro}--\ref{sec:open} and Tables~\ref{tab:prisma}--\ref{tab:formalization}.

\bibliographystyle{apalike}
{\raggedright
\bibliography{references}
}
\end{document}